\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,graphicx,tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
 \newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{quotedbase}[theorem]{Theorem}
\newenvironment{quoted}[1][]{\def\PFqnote{#1}\ifx\PFqnote\empty\def\PFqnote{quoted}\else
  \def\PFqnote{#1; quoted}\fi\begin{quotedbase}[\PFqnote]}{\end{quotedbase}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\usepackage{leannote}
\newcommand*\leanrepourl{}
\newcommand*\leancommit{}
\makeatletter
\newcommand\leanref[3]{\ifx\leanrepourl\@empty\leandecl{#3}\else
  \href{\leanrepourl/blob/\leancommit/#1\#L#2}{\leandecl{#3}}\fi}
\makeatother
\newcommand{\leanrepo}{\url{https://github.com/macgregor-sudo/entangled-quantum-loops}}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\dist}{dist}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Oct}{\mathbb O}
\newcommand{\unit}{\mathbf 1}
\newcommand{\inn}[2]{\langle #1,#2\rangle}
\newcommand{\om}{\loopdiff}
 \newcommand{\routegrade}[3]{\mathchoice
    {\begingroup
     \setbox0=\hbox{\scalebox{1.70}{$\displaystyle\Omega$}}\mathop{\vcenter{\hbox{\copy0}}}\limits^{\scriptstyle #1}_{\vbox{\kern-.03em\hbox to .56\wd0{\hbox to 0pt{\hss$\scriptstyle #2$\hss}\hfil
         \hbox to 0pt{\hss$\scriptstyle #3$\hss}}}}\endgroup}{\mathop{\Omega^{[#1]}_{#2\,#3}}}{\mathop{\Omega^{[#1]}_{#2\,#3}}}{\mathop{\Omega^{[#1]}_{#2\,#3}}}}

 \usetikzlibrary{calc,arrows.meta}
\definecolor{pfaccent}{gray}{0}
\tikzset{
  pf/.style={line cap=round,line join=round,font=\small,>={Latex[length=4.6pt,width=3.6pt]}},
  pf edge/.style={line width=0.8pt},
  pf thin/.style={line width=0.4pt},
  pf sight/.style={line width=0.4pt,black!45},
  pf move/.style={pfaccent,line width=1.15pt,->,shorten >=2.6pt,shorten <=2.6pt},
  pf ray/.style={pfaccent,line width=1.05pt},
  pf pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.3pt},
  pf apt/.style={pf pt,fill=pfaccent,minimum size=4.5pt},
  pf gpt/.style={pf pt,fill=black!45,minimum size=2.6pt},
  pf dash/.style={line width=0.4pt,black!45,dash pattern=on 2.4pt off 1.8pt},
}
 \newcommand{\loopdiff}[2]{\mathchoice
    {\begingroup
     \setbox0=\hbox{\scalebox{1.70}{$\displaystyle\Omega$}}\mathop{\vcenter{\hbox{\copy0}}}\limits_{\vbox{\kern-.03em\hbox to .56\wd0{\hbox to 0pt{\hss$\scriptstyle #1$\hss}\hfil
         \hbox to 0pt{\hss$\scriptstyle #2$\hss}}}}\endgroup}{\mathop{\Omega_{#1\,#2}}}{\mathop{\Omega_{#1\,#2}}}{\mathop{\Omega_{#1\,#2}}}}
 \newcommand{\pathstroke}[2]{\vcenter{\hbox{\dimen0=#1\relax\edef\pathunit{\the\dimen0}\edef\pathweight{\the\dimexpr .078\dimen0\relax}\edef\pathlength{\the\dimexpr .38\dimen0\relax}\edef\pathwidth{\the\dimexpr .36\dimen0\relax}\begin{tikzpicture}[x=\pathunit,y=\pathunit,line cap=round]
  \path[use as bounding box] (0,-.30) rectangle (1.34,.30);
  \draw[line width=\pathweight,-{Stealth[length=\pathlength,width=\pathwidth]}]
  (.055,-.19*#2) .. controls (.35,.36*#2) and (.94,.36*#2) .. (1.285,-.19*#2);
\end{tikzpicture}}}}
\newcommand{\travel}[1]{\mathord{\mathchoice
 {\pathstroke{1em}{#1}}{\pathstroke{1em}{#1}}
 {\pathstroke{.82em}{#1}}{\pathstroke{.68em}{#1}}}}
\newcommand{\alongpath}{\mkern1.5mu\travel{1}\mkern1.5mu}
\newcommand{\backpath}{\mkern1.5mu\travel{-1}\mkern1.5mu}
\newcommand{\topx}[2]{x_{#1\alongpath #2}}
\newcommand{\lowx}[2]{x_{#1\backpath #2}}
\newcommand{\QLcaploops}{Two ways to get degree two. On each block the frame at the tail acts on the left and the inverse of the frame at the head on the right. Splitting at $U_1$ and $U_3$ gives two runs. The upper arc under $x$ marks the product along the solid arrows and the lower arc the adjugate of the product along the dashed arrows. Each block contributes degree one in the first run and $d-1$ in the second. Thus $\operatorname{adj}Z$ has degree $2$ and $\operatorname{adj}(CD)=\operatorname{adj}D\,\operatorname{adj}C$ has degree $1+1$.}

\newcommand{\QLcapcircle}{A sign change and a reflection. On the left, the unit circle of the real plane spanned by the unit
maximizer $e=(I,0,0)/\sqrt3$ of $r$ and $y=(0,I,I)/\sqrt6$. It contains the reference state $p=(I,I,I)/3$, at the
angle $\theta_0=\arccos(1/\sqrt3)$ from $e$. The radial width of the grey band is proportional to the detection
probability $r$, which is $2/15$ at $\pm e$, zero at $\pm p$ and $1/10$ at $y$. Reflecting $p$ in the hyperplane
orthogonal to $e$ gives $s_e(p)=p'=(-I,I,I)/3$, with $r=16/135$. At
$p$ the reflection and the change of sign of the first block agree.
On the right, the detection probability of $s_a(c)$ for a unit maximizer $a$ and a unit zero $c$ of $r$, as a function of
$t=|\langle a,c\rangle|^2\le\frac13$ (Theorem~\ref{thm:reflection}). The shaded region $t>1/3$ contains no unit
zero. The dashed lines are at $16/135$ and at the maximum $2/15$ of $r$.}

\newcommand{\QLcapmodes}{The three reference states with scalar blocks, up to a common phase.
Each row gives the phases of one state in block order. A hand pointing up represents $1$, and each factor
$\omega=e^{2\pi i/3}$ turns the hand a third of a turn counterclockwise.
The phases of $p_0$ agree, those of $p_1$ advance by a third of a turn from one block to the next and those of $p_2$ recede by a third of a turn. Multiplying each block of $p_s$ by three gives
the special unitary matrices $I$, $\omega^sI$, $\omega^{-s}I$, whose product is $I$.}
 \usepackage{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\hypersetup{pdftitle={On entangled quantum loops and the Cayley plane},pdfauthor={Robert R. MacGregor}}
\usepackage{etoolbox}
\makeatletter
\newcommand{\PFbib@printsetup}{\let\PFbib@orig\bibitem
  \def\bibitem##1{\def\PFbib@key{##1}\PFbib@put}\long\def\PFbib@put##1\par{\expandafter\PFbib@orig\expandafter{\PFbib@key}##1\unskip.\par}}
\AtBeginEnvironment{thebibliography}{\PFbib@printsetup}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\phantomsection\addcontentsline{toc}{section}{\refname}}{}{\PackageWarning{PFcite}{References heading not patched}}
\makeatother

\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\pagenumbering{roman}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v3\enspace$\cdot$\enspace 24 December 2026\par}
\vspace{0.9in}

{\Large On entangled quantum loops\\[0.25ex] and the Cayley plane\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}
\coverhead{Abstract}
One pair of $d$-level systems, $d\ge2$, is in an equal coherent superposition of $m\ge3$ alternatives, one per link of a loop. The pair is maximally entangled on each link, with amplitude blocks $V_i/\sqrt{md}$ for unknown $V_i\in\mathrm{SU}(d)$ satisfying $V_1\cdots V_m=I$. Negating one block leaves each link just as likely. Can a test detect the change with positive probability, whatever the matrices and the link, without ever giving a false alarm? One copy never suffices. Two identical copies suffice exactly for $(m,d)=(3,3)$ and $(4,2)$, with best guaranteed detection probabilities $16/135$ and $1/8$, respectively. The optimal three-link test $E$ is unique on the symmetric subspace. The rays $[x]$ with $E(x\otimes x)=0$ form the complex Cayley plane. A unitary map identifies a tangent space of this plane with the four-link Hilbert space $M_2(\mathbb C)^4$. On corresponding unit vectors, $E$ gives $4/5$ of the detection probability of a particular optimal four-link test of rank ten.

\vspace{0.3in}
\coverhead{AI Statement}
The text and mathematics were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.3, Sol~6.2) and Gemini~4 (Carbon, Neon). The numbered statements are formalized in Lean in the models of Appendix~\ref{app:formalization}, with two remarks formalized only in part.
\emph{Except for this sentence, all content herein was generated by AI and has not been understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \leanrepo\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
 \clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

\leannoteexplain{Margin notes name the Lean declarations that prove the adjacent statement and say how the Lean statement relates to the printed one. Appendix~\ref{app:formalization} explains them.}One pair of three-level systems, or qutrits, is prepared in an equal coherent superposition of three alternatives, one for each link of a triangle (Figure~\ref{fig:loops}).
Write the amplitudes on each link as one $3\times3$ matrix block.
With all reference frames set to the identity the state is $p=\frac13(I,I,I)$, and changing the sign of the first block gives $p'=\frac13(-I,I,I)$.
In both states each link has probability $1/3$, with the pair maximally entangled on each.

Each vertex has a local reference frame $U_\ell\in\SU(3)$, unknown to the experimenter and fixed across copies.
The links use the frame pairs $(1,2)$, $(2,3)$ and $(3,1)$ in cyclic order.
On the first link the first qutrit uses $U_1$ and the second the conjugate of $U_2$, so the block $I/3$ becomes $U_1U_2^\dagger/3$.
The next block begins with $U_2$, so the intermediate frames cancel as we multiply around the loop.
The experimenter receives identical copies of either this reference state or the same state with one block of unknown index negated. A test must never report a reversal on a reference state.
Under this promise a detection certifies a reversal, while its absence need not certify anything.

In general the loop has $m\ge3$ links with the same cyclic convention, and the pair consists of two $d$-level systems, $d\ge2$.
For $d=2$ the systems are qubits. The four-link loop in Figure~\ref{fig:loops} has one pair of qubits and four amplitude blocks.
The blocks are the components of one state in the direct sum $H=M_d(\C)^m$. The reference states (Definition~\ref{def:routes:states}) are obtained from $(I,\dots,I)/\sqrt{md}$ by changes of the local frames.
By Lemma~\ref{lem:closed} they are exactly the states $(V_1,\dots,V_m)/\sqrt{md}$ with $V_\ell\in\SU(d)$ and $V_1V_2\cdots V_m=I$.
A reversed state replaces one $V_\ell$ by $-V_\ell$.

A $k$-copy test is an operator $0\le E\le1$ on the symmetric subspace
$\operatorname{Sym}^kH$ of $H^{\otimes k}$, with detection probability $\inn{x^{\otimes k}}{E\,x^{\otimes k}}$ on a unit
vector $x$. It annihilates $x$ if $E\,x^{\otimes k}=0$, that is, if its detection probability on $x$ is zero,
and it is unambiguous if it annihilates every reference state, in the sense of the error-free conclusive
outcomes used for two pure states by Ivanovi\'c~\cite{Ivanovic1987}, Dieks~\cite{Dieks1988} and
Peres~\cite{Peres1988}. Its power is the infimum of
its detection probabilities over all reversed states, that is, over all frames and all choices of block, and
$p_*^{(k)}(m,d)$ is the largest power of an unambiguous $k$-copy test, with $p_*(m,d)=p_*^{(2)}(m,d)$
(Definition~\ref{def:routes:test}).

The lower bound $m\ge3$ matters. With $m=d=2$ the entries of $x_1-\adj x_2$ are linear forms that vanish on the reference states, because the adjugate satisfies $\adj(V^{-1})=V$ on $\SU(2)$, and $x_1-\adj x_2$ is nonzero on every reversed state, so one copy already detects a reversal. The orientation is also essential. For four blocks split into two disjoint runs of two with the same initial and final frames, the difference of their products detects a reversal on two copies for every $d$, even with arbitrary frames in $\mathrm U(d)$. A common unknown determinant is harmless, since a common phase cancels between adjacent frames. But if, in the cyclic convention, each frame may independently be any matrix in $\mathrm U(d)$ whose determinant lies in a fixed open arc of the unit circle, no unambiguous test on any number of copies detects a reversal (Proposition~\ref{note:tolerance} and the paragraph
after it, with the frame conventions of Section~\ref{sec:routes}).

\begin{figure}[t]\centering
\begin{tikzpicture}[pf]
\node at (3.35,4.04) {$\displaystyle
   \loopdiff{i}{j} x\;=\;\topx{i}{j}\;-\;\lowx{i}{j}
 $};
\draw[pf thin] (-2.85,3.45)--(9.55,3.45);
\foreach \offset/\name in {0/Qutrits,6.7/Qubits}{
  \node at (\offset,3.04) {\name};
}
\begin{scope}[every node/.append style={inner sep=2pt},
  link/.style={pf move,shorten <=0pt,shorten >=0pt},
  back/.style={link,dash pattern=on 3.1pt off 2.1pt}]
  \node (t1) at (-1.45,0.25) {$U_1$};
  \node (t2) at (0,2.39) {$U_2$};
  \node (t3) at (1.45,0.25) {$U_3$};
  \draw[link] (t1)--node[above left] {$X$} (t2);
  \draw[link] (t2)--node[above right] {$Y$} (t3);
  \draw[back] (t3)--node[below] {$Z$} (t1);
  \node (s1) at (5.48,1.17) {$U_1$};
  \node (s2) at (6.70,2.39) {$U_2$};
  \node (s3) at (7.92,1.17) {$U_3$};
  \node (s4) at (6.70,-0.05) {$U_4$};
  \draw[link] (s1)--node[above left] {$A$} (s2);
  \draw[link] (s2)--node[above right] {$B$} (s3);
  \draw[back] (s3)--node[below right] {$C$} (s4);
  \draw[back] (s4)--node[below left] {$D$} (s1);
\end{scope}
\draw[pf sight] (3.35,3.28)--(3.35,-2.10);
\node at (0,-0.90) {$\displaystyle
 \loopdiff{1}{3} x=\underbrace{XY\vphantom{\operatorname{adj}(Z)}}_{\textstyle\topx{1}{3}}-\underbrace{\operatorname{adj} Z\vphantom{(Z)}}_{\textstyle\lowx{1}{3}}$};
\node at (6.70,-0.90) {$\displaystyle
 \loopdiff{1}{3} x=\underbrace{AB\vphantom{\operatorname{adj}(Z)}}_{\textstyle\topx{1}{3}}-\mkern2mu\underbrace{\operatorname{adj}(CD)}_{\textstyle\lowx{1}{3}}$};

\node at (0,-1.91) {Degrees \enspace $1+1=2$};
\node at (6.70,-1.91) {Degrees \enspace $1+1=1+1$};
\end{tikzpicture}
 \par\caption{\QLcaploops}\label{fig:loops}\end{figure}

\needspace{5\baselineskip}
Under our hypotheses one copy never suffices. A count of degrees suggests the only two cases in which two copies suffice. Remove the common factor $1/\sqrt{md}$ from a reference state to get its reference tuple $(V_1,\dots,V_m)$.
Split it before $i$ and $j$.
Since the full product is the identity, the product from $i$ up to but excluding $j$ is the inverse of the product of the remaining blocks in cyclic order.
On $\SU(d)$ that inverse is the adjugate, of degree $d-1$ in each factor.
Thus the product difference $\om{i}{j}x=x_i\cdots x_{j-1}-\adj(x_j\cdots x_{i-1})$
(Definition~\ref{def:routes:omega}) vanishes on every reference tuple, whatever the frames.
Restoring the factor $1/\sqrt{md}$ multiplies each term by that factor raised to its degree. The two equal, invertible matrices stay equal exactly when the degrees agree (Lemma~\ref{lem:return}, Figure~\ref{fig:loops}).

An amplitude on two copies is a quadratic form, so for a product difference to give such an amplitude each term must have degree two. The first product must have two factors, leaving $m-2$ blocks in the second, each contributing degree $d-1$ to the adjugate.
Hence $(m-2)(d-1)=2$, which leaves three blocks for a pair of qutrits and four for a pair of qubits.
Write $x=(X,Y,Z)$ in the first case and $x=(A,B,C,D)$ in the second. The quadratic product differences are
\[
  \begin{gathered}
  \Omega(x)=\bigl(YZ-\adj X,\ ZX-\adj Y,\ XY-\adj Z\bigr),\\
  P=AB-\adj(CD),\qquad R=BC-\adj(DA).
  \end{gathered}
\]

\needspace{0.2\textheight}
\leannote{formal}{(i) \leandecl{Count.pStar_one_eq_zero}. (ii) \leandecl{Count.pStar_two_pos_iff}, \leandecl{Loops.power_unambProj}, \leandecl{Routes.exceptional_power}. (iii) \leandecl{Triangle.power_eq_iff_eq_Pi27}, \leandecl{Routes.square_optimal_iff}, \leandecl{Square.finrank_formSpan_forms8}, \leandecl{Square.finrank_formSpan_forms11}.}
\begin{introtheorem}\label{thm:A}
Let $m\ge3$ and $d\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt]
\item No unambiguous one-copy test has positive power: $p_*^{(1)}(m,d)=0$.
\item An unambiguous two-copy test of positive power exists if and only if $(m-2)(d-1)=2$, and then the optimal
  power is
  \[
    p_*(m,d)=\frac{16}{m^2d(d+2)}=\begin{cases}16/135&\text{for three qutrit blocks},\\[2pt]
    1/8&\text{for four qubit blocks}.\end{cases}
  \]
\item For three qutrit blocks the optimal two-copy test is unique. For four qubit blocks the optimal two-copy tests are the operators $E$ with $\Pi_8\le E\le\Pi_{11}$, where $\Pi_{11}$, of rank $11$, is the largest unambiguous test and $\Pi_8$, of rank $8$, is built from the product differences $P,R$.
\end{enumerate}
\end{introtheorem}

Parts (i) and (ii) are Theorems~\ref{thm:two} and~\ref{thm:power}, and part (iii) is Theorem~\ref{thm:optimal}.
Other choices of the two parameters require more copies, and for some the optimal power is zero at every finite number of copies
(Proposition~\ref{note:threshold}).
The sign matters here. For qubits, differences of block determinants are quadratic forms that vanish on reference states.
Multiplying one block by a phase $\zeta$ multiplies its determinant by $\zeta^2$, so these forms miss a sign change but detect any phase with $\zeta^2\ne1$.

A quadratic form $f$ on $H$ has a unique representing vector $w\in\operatorname{Sym}^2H$ with $f(x)=\inn{w}{x\otimes x}$.
Projecting onto the span of the representing vectors of the entries of $\Omega$ for qutrits or of $P,R$ for qubits gives the detection probabilities
\[
  r_\Omega(x)=r(x)=\tfrac25\|\Omega(x)\|^2\quad\text{and}\quad
  r_\Omega(x)=\tfrac12\bigl(\|P\|^2+\|R\|^2\bigr),
\]
respectively, on unit vectors $x$, with Frobenius norms throughout. For qutrits this projector is the unique optimal test, of rank $27$.

On a state $(V_1,\dots,V_m)/\sqrt{md}$ with $V_\ell\in\SU(d)$ and $V_1\cdots V_m=\Gamma$ every optimal two-copy test
has detection probability $\frac4{45}\bigl(1-\Rea\tr(\Gamma)/3\bigr)$ for three qutrit blocks and $\frac1{16}\bigl(1-\Rea\tr(\Gamma)/2\bigr)$ for four qubit blocks, a multiple of the plaquette term of
Wilson's lattice action~\cite[(3.27)--(3.29)]{Wilson1974} for the ordered product $\Gamma$, the holonomy (Proposition~\ref{prop:wilson}). For three qutrit blocks a reversed state is not of this form, because the negated matrix has determinant $-1$, while for four qubit blocks a reversal has $\Gamma=-I$ and the formula returns $1/8$.

For four qubit blocks the product differences give only $\Pi_8$, the smallest optimal test in the operator order, of rank $8$. The two determinant differences
$\rho_1=\det A-\det C$ and $\rho_2=\det B-\det D$ also vanish on reference states, and the ten quadratic forms, the
entries of $P$ and $R$ and $\rho_1,\rho_2$, satisfy
\[
  \det P-\det R=\rho_1\rho_2 .
\]
The eleven forms obtained by adding $\rho_0=\det A+\det C-\det B-\det D$ span the quadratic forms vanishing on reference states. Up to a scalar the displayed relation is the only one of degree at most two among the eleven (Theorem~\ref{thm:relation}). Its partial derivatives in the eleven variables, evaluated at the forms, span exactly the ten other than $\rho_0$, so the relation singles out their span without any choice of coordinates.

In the complexified octonions, written as pairs of $2\times2$ matrices, the relation
says that the octonion norm of a product is the product of the octonion norms (Proposition~\ref{prop:octonions}; see Baez's
survey~\cite{Baez2002} and the book of Conway and Smith~\cite{ConwaySmith2003} for the octonions). Let $\Pi_{10}$ be
the projector onto the span of the representing vectors of the ten quadratic forms, the optimal test so selected, and $r_{10}(x)=\inn{x\otimes x}{\Pi_{10}(x\otimes x)}$, its detection probability on unit vectors. Each optimal two-copy test for four qubit blocks gives zero on every reference state and $1/8$ on every reversed state. It is $\Pi_{10}$ that appears, up to scale, on a tangent space of the complex Cayley plane.

The qutrit test annihilates many states besides the reference states. Let
\[
  T_p=\{(X,Y,Z)\in H:\ X+Y+Z=0,\ \tr X=\tr Y=\tr Z=0\},
\]
of complex dimension $16$, the dimension of the Hilbert space $M_2(\C)^4$ for four qubit blocks.

\needspace{0.3\textheight}
\leannote{formal}{(i) \leandecl{Model.rDet_eq_zero_iff_albertAdjoint}, \leandecl{Cubic.existsUnique_chart_zero}, \leandecl{Geometry.exists_affineChart_of_qMap_eq_zero}, \leandecl{Geometry.affineChart_line_deriv}, \leandecl{Waves.tangent_iff_mem_Tp}. (ii) \leandecl{Variable.isotope_compression}, \leandecl{Triality.exists_isometric_isotope_equiv}. (iii) \leandecl{Cubic.isCoherent_iff_orbit_pPhase}, \leandecl{Measure.rDet_phase}, \leandecl{Compression.isotope_transport}. The complex Cayley plane is taken as the set of rank-one rays, its tangent space in an affine chart.}
\begin{introtheorem}\label{thm:B}
For three qutrit blocks let $r(x)=\frac25\|\Omega(x)\|^2$ for $x\in H=M_3(\C)^3$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt]
\item The rays of the nonzero $x$ with $r(x)=0$ form the complex Cayley plane.
  In the affine chart $\inn{p}{x}=1$ its tangent directions at $p$ form $T_p$.
\item There is a unitary $\Phi$ from $T_p$ onto the Hilbert space for four qubit blocks with
  \[
    r(v)=\tfrac45\,r_{10}(\Phi v)\qquad\text{for all }v\in T_p .
  \]
\item Every unit vector $c$ with $r(c)=0$ is $\mathcal U p$ for a unitary $\mathcal U$ of $H$ preserving $r$, and
  \textup{(ii)} holds at $c$ with $T_p$ replaced by the tangent space $\mathcal U\,T_p$ and $\Phi$ by
  $\Phi\,\mathcal U^{-1}$.
\end{enumerate}
\end{introtheorem}

Part (i) is Theorem~\ref{thm:plane}, part (ii) is Theorem~\ref{thm:compression} and part (iii) is Theorem~\ref{thm:plane}(a) with Corollary~\ref{cor:compression-everywhere}. Part (ii) compares detection probabilities on unit vectors, without identifying the frame groups. Both sides extend to all vectors by quartic homogeneity.
In terms of operators, the compression of the qutrit test to
$\operatorname{Sym}^2T_p$ is four fifths of $\Pi_{10}$ transported by $\Phi$. The compression of an operator to a subspace is its restriction to the subspace followed by the projection onto it.

The plane in (i) arises because the product differences are, up to sign, the coefficients of the differential of the cubic
$N(x)=\det X+\det Y+\det Z-\tr(XYZ)$ (Proposition~\ref{prop:cubic}). A unitary built from the discrete Fourier transform over the blocks takes $N$ to Freudenthal's determinant on the complexified Albert algebra $H_3(\Oct)\otimes\C$ of Hermitian octonionic $3\times3$ matrices (Theorem~\ref{thm:determinant}).
There the differential vanishes on a nonzero element exactly when it has rank one, and the rays of these elements form the complex Cayley plane (Theorem~\ref{thm:plane}(a)).
The unitaries preserving $r$ in (iii) are the phases times compact $E_6$, the group
of unitaries preserving $N$ (Theorem~\ref{thm:symmetry}). The octonions in the qubit test arise on $T_p$ from Okubo's product \eqref{eq:modes:star} on traceless $3\times3$ matrices, a combination of the traceless parts of $UV$ and $VU$ (Theorems~\ref{thm:waves} and~\ref{thm:compression}).

The maximum of $r$ on unit vectors is $2/15$, attained exactly on the images $\mathcal U e$ of the state
$e=(I,0,0)/\sqrt3$ supported on the first alternative (Theorem~\ref{thm:plane}), and there the test recovers the Albert algebra itself.
With $y=(0,I,I)/\sqrt6$ the two states of the opening satisfy $p=(e+\sqrt2\,y)/\sqrt3$ and $-p'=(e-\sqrt2\,y)/\sqrt3$.
For any orthogonal unit vectors $a,v$, put $R_\pm=r\bigl((a\pm\sqrt2\,v)/\sqrt3\bigr)$.
Since $r$ is quartic, the separate contributions of $a$ and $v$ are $r(a)/9$ and $4r(v)/9$. Subtracting them from the mean leaves the excess
$\Delta(a,v)=\frac12(R_++R_-)-\frac19\bigl(r(a)+4r(v)\bigr)$.

At $p$ the excess vanishes exactly for the unit directions in $T_p$ (Theorem~\ref{thm:excess-zero}).
At any unit maximizer $a$ of $r$, the unit vectors $v\perp a$ of excess zero form the unit sphere of a real subspace $L_a$ of dimension $26$, and on this sphere
\[
  R_\pm=\tfrac{8}{135}\bigl(1\mp F_a(v)\bigr),
\]
where $F_a$ is Cartan's isoparametric cubic, which on a traceless element of the Albert algebra is $\sqrt6$ times the trace of its cube (Theorem~\ref{thm:maximum}(b)). Together with the real inner product, $F_a$ defines a product on
$\R a\oplus L_a$ with identity element $\sqrt3\,a$, isomorphic to the Albert algebra $H_3(\Oct)$ (Theorem~\ref{thm:maximum}). The
space, the cubic and the product are thus determined by the inner product, the chosen maximizer $a$ and the four detection probabilities $r(a),r(v),R_+,R_-$ as the unit direction $v\perp a$ varies.

Among states annihilated by the qutrit test, a sign change in the first block singles out the reference states up to phase. For every unit zero $c=(X,Y,Z)$ of $r$,
\[
  r(-X,Y,Z)\ \le\ \tfrac{16}{135},
\]
with equality if and only if $c$ is a reference state up to a phase, $c=\zeta\,(U,V,(UV)^\dagger)/3$ with
$|\zeta|=1$ and $U,V\in\SU(3)$ (Theorem~\ref{thm:recovery}). The optimal power is thus also the sharp bound, and the
states attaining it give equal weights to the three alternatives, with the pair maximally entangled in each.
Theorem~\ref{thm:reflection} gives the corresponding bound for the reflection that reverses the component along a maximizer $a$ of $r$, with equality exactly on the rays of the idempotents of trace one of the Albert algebra of $a$, a compact Cayley plane (the octonionic projective plane), and Proposition~\ref{prop:square-reflection} treats the four qubit blocks. Whether the
optimal tests can be carried out by operations local to the systems sharing each frame is not addressed here.

The proofs through Section~\ref{sec:modes} are self-contained apart from Hurwitz's theorem on composition algebras~\cite[p.~309]{Hurwitz1898}, in the form of the book of Springer and Veldkamp~\cite{SpringerVeldkamp2000}, and the multiplicativity of the norm of the Cayley--Dickson doubling, as given by Elduque~\cite[\S2.1, (7)]{Elduque2018}.
Sections~\ref{sec:triangle} and~\ref{sec:preparations} quote Freudenthal's determinant formula for a
Hermitian octonionic matrix~\cite[\S5.2, (5.2.5)]{Freudenthal1985}, Yokota's diagonal normal forms under compact $E_6$ and $F_4$ and his identification of $F_4$ as the stabilizer of the identity element~\cite[Prop.~2.8.2, Thm.~3.7.1, Lemma~3.8.1 and Prop.~3.8.2]{Yokota2009}, the identities of the Jordan adjugate in the book of Springer and Veldkamp~\cite{SpringerVeldkamp2000}, the description of the complex Cayley plane by
Landsberg and Manivel~\cite[\S6.2]{LandsbergManivel2003}, Bryant's representatives for the orbits of compact
$\Spin(10)$ on unit half-spinors~\cite[\S4]{Bryant2020} and Cartan's normalization of his
cubic~\cite[p.~341, (16)--(17)]{Cartan1939}.

\subsection{Relation to earlier work}\label{sec:intro:known}

The proofs begin in Section~\ref{sec:routes} and can be read independently of these comparisons.

\paragraph{Discrimination and plaquettes.} Chefles extended unambiguous discrimination to linearly independent
pure states~\cite[Sec.~II]{Chefles1998}, as described in the review of Barnett and Croke~\cite[\S3.2]{BarnettCroke2009}.
For mixed states with either outcome allowed to be conclusive, Rudolph, Spekkens and Turner show that unambiguous
discrimination succeeds with nonzero probability exactly when the supports of the two states
differ~\cite[Sec.~II]{RudolphSpekkensTurner2003}. Here only a reversal may be reported. Average the $k$ copies over
Haar-distributed frames, using the same frames on every copy, and give each possible position of the sign change positive prior probability. A
reversal can then be reported unambiguously with positive average probability exactly when the support of the
mixture of the reversed states is not contained in the support of the mixture of reference states (Lemma~\ref{lem:tests} and the paragraph
after it).

The projection onto the symmetric subspace of several copies was built from controlled swaps by Barenco, Berthiaume,
Deutsch, Ekert, Jozsa and Macchiavello~\cite[Secs.~3--4]{Barenco1997}, and for two copies it is the swap test of
Buhrman, Cleve, Watrous and de Wolf~\cite[Fig.~1, (3)--(4)]{BuhrmanCleveWatrousdeWolf2001}, surveyed by Montanaro and
de Wolf~\cite[\S4.1.1]{MontanarodeWolf2016}. Identical copies lie in the symmetric subspace under either hypothesis,
so the tests here are measurements within it. The optimal measurement certifying without error that two unknown pure
states differ, given by Barnett, Chefles and Jex, is the projection onto the antisymmetric
subspace~\cite[(1)--(6)]{BarnettCheflesJex2003}. Unknown reference frames are reviewed by Bartlett, Rudolph and
Spekkens~\cite{BartlettRudolphSpekkens2007}.

The plaquette term $1-\Rea\tr(\Gamma)/d$ is Wilson's~\cite[(3.27)--(3.29)]{Wilson1974}, the trace in
the form written by Ipp and M\"uller~\cite[(4.15), arXiv numbering]{IppMueller2018} divided by $2d$; its Hamiltonian form is due to Kogut and
Susskind~\cite{KogutSusskind1975}. For four arbitrary special unitary matrices $A,B,C,D$, before any closure
condition is imposed, $\adj(CD)=D^\dagger C^\dagger$, so the product difference $P=AB-D^\dagger C^\dagger$ compares the
product of the first two matrices with the inverse of the product of the last two. With the latter two taken in the opposite orientation in the lattice convention, this is the lattice field strength of a
plaquette used by Ipp and M\"uller~\cite[(4.17), (4.20), arXiv numbering]{IppMueller2018}, as in Smit's
treatment~\cite{Smit2002}, and $PP^\dagger=2I-\Gamma-\Gamma^\dagger$ with $\Gamma=ABCD$, so that
$\tr(PP^\dagger)/(2d)$ is the plaquette term.

\paragraph{Matrix triples and the first Tits construction.} The vectors of the Hilbert space for three qutrit blocks, with the cubic $N$, its trace
form and its Jordan adjugate, are the triples $A=(A_0,A_1,A_2)$ of complex $3\times3$ matrices
studied by Baez and Pumpl\"un~\cite[(10)--(13)]{BaezPumpluen2026}. In their notation the detection probability of the
qutrit test on a unit vector is $r(A)=\frac25\|A^\#\|^2$, with $A^\#$ their Jordan adjugate~\cite[(10)--(15)]{BaezPumpluen2026}.
With $\Omega_0=A_1A_2-\adj A_0$ and the other two components given by cyclic permutation, $A^\#=-(\Omega_0,\Omega_2,\Omega_1)$, with the last two components exchanged by the trace pairing (Section~\ref{sec:triangle}).

Baez and Pumpl\"un start from the cubic and the identity element $(I,0,0)$ to build the Albert algebra. Here the span of the entries of $\Omega$ determines the cubic up to a scalar (Proposition~\ref{prop:A3:cubic}), and each unit maximizer $a$ of the test supplies the identity element $\sqrt3\,a$ for the product recovered at $a$ (Theorem~\ref{thm:maximum}). Their choice corresponds to $a=e$.

The first Tits construction with algebra $M_3(\C)$ and parameter $1$ gives the complexified Albert algebra with this cubic and Jordan adjugate, as in McCrimmon~\cite[\S5, Thm.~6 and proof, pp.~507--508]{McCrimmon1969}. In the Fourier modes of Section~\ref{sec:modes} the formula for $N$ behind
Theorem~\ref{thm:determinant} is, up to normalization, the split case of the cubic norm of the Springer construction from a
twisted composition, given by Knus, Merkurjev, Rost and Tignol in their Example~36.2(1) and
Theorem~38.6(2)~\cite{KMRT1998}, who credit Springer, and Petersson and Racine. These identifications concern the
complex algebra and the coordinates used here. Twisted compositions enter only in this comparison and in the one after Theorem~\ref{thm:determinant}, and no proof uses them. The construction of a Jordan algebra from a cubic form, a base point
and the trace form, behind Theorem~\ref{thm:maximum}, is Springer's~\cite[\S2, (3), Props.~1--2]{Springer1962} and
McCrimmon's~\cite[\S1, (1)--(7), \S2, Thm.~1, and \S4, Thm.~5]{McCrimmon1969}.

\paragraph{Okubo's algebra and symmetric compositions.} The product in \eqref{eq:modes:star} and the multiplicativity of its norm are Okubo's~\cite{Okubo1978}, as presented in Elduque's survey~\cite[Example~3.4 and Remark~3.5]{Elduque2018}. The passage to a product with unit in \eqref{eq:modes:RL} is Kaplansky's~\cite{Kaplansky1953}, as presented by Elduque~\cite[proof of Cor.~2.10]{Elduque2018}. Okubo's algebra and the para-octonions are the symmetric
composition algebras of dimension eight over $\C$, by the classification of Elduque and Myung in the form of
Elduque's survey~\cite[Thm.~3.7 and Cor.~3.8]{Elduque2018}. Petersson's earlier theorem~\cite{Petersson1969} gives
the same alternative for the simple eight-dimensional complex algebras satisfying the two identities of Elduque's (9), as
stated by Elduque~\cite[Thm.~3.9]{Elduque2018}. Symmetric compositions as a class, and the para-octonions, enter only in comparisons with earlier work, and no proof uses them.

Elduque gives the Albert product in coordinates from a cyclic symmetric composition~\cite[Thm.~5.15,
(5.16)]{Elduque2009}. Elduque and Kochetov pass between three summands of the Albert algebra permuted cyclically by an
automorphism of order three and the eigenspaces of that
automorphism~\cite[\S6.4, (12), and Remark~6.5, arXiv numbering]{ElduqueKochetov2012}. For three qutrit blocks the automorphism $\kappa(X,Y,Z)=(X,\omega Y,\omega^2 Z)$, with $\omega=e^{2\pi i/3}$, cycles the Fourier modes and has the three matrix summands as eigenspaces. The cyclic shift of the blocks has the modes as eigenspaces and moves the identity element $(I,0,0)$ (Sections~\ref{sec:modes} and~\ref{sec:triangle}). Corradetti, Marrani and Zucconi write an affine chart of the real Okubic
projective plane as the graph of a quadratic map with Okubo's product~\cite[(4.1)--(4.2), (4.7)]{CorradettiMarraniZucconi2022}.

\paragraph{The ten quadrics and Cartan's cubics.} The ten quadrics for four qubit blocks are those of the pure spinors of
$\Spin(10)$, going back to Cartan~\cite{Cartan1938} and Chevalley~\cite{Chevalley1954}, whose purity criterion Krasnov
states~\cite[Thm.~7]{Krasnov2022}. Chaput and Maubon use Igusa's classification of spinors~\cite{Igusa1970} and write
the quadrics as the octonion norms of the two factors, two quadratic forms, and the product $uv$ of a pair of octonions~\cite[Props.~5.3--5.4]{ChaputMaubon2019}.
Movshev writes them in Pfaffian coordinates~\cite[(28)]{Movshev2015}. With octonion conjugation on one factor they also appear in
Landsberg and Manivel's description of the second fundamental form of the complex Cayley
plane~\cite[\S3.3]{LandsbergManivel2003}, with the product $u\bar v$, and in Krasnov's octonionic form of the pure
spinor conditions~\cite[\S4.3, (101)--(103)]{Krasnov2022}, where $a=u$ and $b=\bar v$ give $b\bar a=\overline{uv}$. Bryant describes the orbits of $\Spin(10)$ on the unit half-spinors~\cite[\S4]{Bryant2020}.

Cartan found the isoparametric cubics on the traceless Hermitian $3\times3$ matrices over the four normed division
algebras~\cite{Cartan1939}, and M\"unzner's general theory~\cite{Munzner1980,Munzner1981} is surveyed with
Cartan's examples by Cecil and Ryan~\cite[\S\S2--4]{CecilRyan2026}; Tkachev describes where the
octonionic one attains its maximum~\cite[Thm.~5.1]{Tkachev2026}.

\paragraph{The Cayley planes and qutrit triples.} The octonionic projective plane goes back to
Moufang~\cite{Moufang1933}, Jordan~\cite{Jordan1949}, Freudenthal~\cite{Freudenthal1985} and
Borel~\cite[Thm.~1]{Borel1950}, as recounted in Baez's survey~\cite[\S3 and \S4.2]{Baez2002}. The complex Cayley plane is a
Severi variety in Zak's classification~\cite{Zak1985}, homogeneous under the complex group $E_6$, as described by
Landsberg and Manivel~\cite[\S\S3.1, 6.2]{LandsbergManivel2003}; compact $E_6$ and $F_4$ are those of Yokota's
book~\cite{Yokota2009}, and Miyashita defines compact $E_6$ by the determinant and the
Hermitian form built from the conjugation~\cite[\S2.2]{Miyashita2024}. The Albert algebra is the one exceptional algebra in the classification of finite-dimensional simple formally real Jordan algebras by Jordan, von
Neumann and Wigner~\cite[\S22, Fundamental Theorem~2, pp.~63--64]{JordanvNWigner1934}, and Albert proved that it satisfies the Jordan identity and is
not isomorphic to an algebra of real matrices with the product $A\circ B$~\cite[\S3, and p.~70, Principal Theorem and Thm.~5]{Albert1934}, which
also excludes finite complex Hermitian matrices. Here the test recovers Albert multiplication on a real space of
amplitudes (Theorem~\ref{thm:maximum}).

Duff and Ferrara proposed a cubic invariant for the bipartite entanglement of three qutrits~\cite[\S3.2, (3.3)--(3.11), Fig.~3]{DuffFerrara2007}. In their displayed convention the mixed trace term has
the sign opposite to that in $N$ relative to the determinants, so the two cubics are not related by an overall
scalar. The frame changes and cyclic permutation of the blocks give a symmetry of the amplitude space shared with trinification. Trinification was proposed by De R\'ujula, Georgi and Glashow~\cite{Glashow1984}
inside the $E_6$ unification of G\"ursey, Ramond and Sikivie~\cite{GurseyRamondSikivie1976}. In the form of Babu, Bajc
and Susi\v{c}~\cite[\S2.1, (2.1), (A.17), (A.23)]{BabuBajcSusic2023} replacing their three blocks by $-X$, $Y$ and $-Z$
turns their cubic into $N$, and their Appendix~B, (B.5)--(B.9), gives the cyclic permutation. Kim found both extremes of
$\|dN_x\|^2$ on the unit sphere of the $27$-dimensional representation of $E_6$, in another
normalization~\cite[(121)--(125)]{Kim1984}.

Here $r(x)=\frac25\|dN_x\|^2$ on the unit sphere (Proposition~\ref{prop:cubic}). Starting at a zero, how large can $r$ become after a change of sign in one block? The bound $16/135$ is attained exactly when the original ray is a reference ray (Theorem~\ref{thm:recovery}).

\paragraph{Outline.} Section~\ref{sec:routes} sets up the states, the tests and the product differences.
Section~\ref{sec:loops} determines the forms of degree one and two vanishing on reference states and proves
Theorem~\ref{thm:A}, and Section~\ref{sec:square} proves the relation for four qubit blocks and writes it with octonions.
Section~\ref{sec:sign} applies the reversal to other pairs of states, Section~\ref{sec:modes} introduces the Fourier
modes and the compression to $T_p$, Section~\ref{sec:triangle} identifies the cubic with the Albert determinant and
completes Theorem~\ref{thm:B}, and Section~\ref{sec:preparations} determines which annihilated states saturate the bound $16/135$. Appendix~\ref{app:notes}
holds the proofs for frames with determinants in an arc and for longer sequences, and further notes.
 \section{The two products of a cyclic sequence}\label{sec:routes}

A split in the sequence of blocks gives two ordered products. In each, the frames at the intermediate indices cancel.

Fix integers $m\ge3$ and $d\ge2$. The $m$ alternatives for one pair of $d$-level systems correspond to the directed links $\ell\to\ell+1$ of a loop, indexed by $\ell\in\mathbb Z/m$.
On link $\ell$ the amplitudes form a \emph{block} $x_\ell\in M_d(\C)$.
Its entry $(x_\ell)_{\alpha\beta}$ is the amplitude on that link with the first system in level $\alpha$ and the second in level $\beta$.
In $\C^m\otimes\C^d\otimes\C^d$ the first factor labels the links and the other two describe the pair.
Grouping the amplitudes by link gives the \emph{Hilbert space} as a direct sum
\[
  H=M_d(\C)^m,\qquad \inn{x}{y}=\sum_{\ell}\tr\bigl(x_\ell^\dagger y_\ell\bigr),
\]
with the inner product linear in its second argument. The
squared norm $\|x\|^2$ is the sum of the squared Frobenius norms of the blocks. A \emph{state} is a unit
vector of $H$, and ``vector'' is used where the norm need not be one. A \emph{ray} is a nonzero vector up to a nonzero
complex scalar, and a \emph{phase} is a complex number of modulus one.
In a state, link $\ell$ has probability $\|x_\ell\|^2$. For example, $x_\ell=I/\sqrt d$ with the other blocks zero gives a maximally entangled pair on link $\ell$ alone. Conditional on that link, the pair is maximally entangled when $x_\ell$ is a nonzero multiple of a unitary matrix.

The local reference \emph{frames} $U_\ell\in\SU(d)$ are unknown to the experimenter
(Proposition~\ref{note:tolerance} also allows frames in $\mathrm U(d)$).
On link $\ell$ the first system uses frame $U_\ell$ and the second uses the conjugate of $U_{\ell+1}$, so the block is multiplied on the right by $(\overline{U_{\ell+1}})^T=U_{\ell+1}^\dagger$.
Thus the frame used in conjugate form in one block acts directly in the next, with the first block following the last.
With this consistent orientation the frames act on $H$ by the unitary
\begin{equation}\label{eq:routes:frames}
  T_U\colon\ (x_\ell)_\ell\longmapsto \bigl(U_\ell\,x_\ell\,U_{\ell+1}^\dagger\bigr)_\ell .
\end{equation}
In lattice gauge theory $T_U$ is a gauge transformation, as in Ipp and
M\"uller~\cite[(4.6), arXiv numbering]{IppMueller2018}. An ordered pair of indices $(i,j)$ with $i\ne j$ splits the cyclic sequence of blocks into
two consecutive runs, $i,\dots,j-1$ and $j,\dots,i-1$. In the product of the first run the intermediate frames cancel in pairs. Only the frame at $i$ on the left and the inverse of the frame at $j$ on the right remain. In the second product their roles are interchanged.

\begin{definition}\label{def:routes:states}
A \emph{reference state} is a state $T_U(I,\dots,I)/\sqrt{md}$ for some frames $U\in\SU(d)^m$, that is, the state with
blocks $U_\ell U_{\ell+1}^\dagger/\sqrt{md}$. A \emph{reversal at $i$} changes the sign of the corresponding block alone.
For a reference state with blocks $V_\ell/\sqrt{md}$ this replaces $V_i$ by $-V_i$.
A \emph{reversed state} is the result of such a reversal at any one index of any reference state.
\end{definition}

In lattice gauge theory the reference states correspond to pure-gauge configurations of trivial holonomy (Section~\ref{sec:loops}).
On each link the pair is maximally entangled, and each link has probability $1/m$.
A reversal changes the relative phase on one link by half a turn and preserves these probabilities and the orientation of the frames.

\leannote{formal}{\leandecl{Core.refState_iff_links}.}
\begin{lemma}\label{lem:closed}
The reference states, those with blocks $U_\ell U_{\ell+1}^\dagger/\sqrt{md}$ for special unitary frames $U_\ell$,
are exactly the states $(V_1,\dots,V_m)/\sqrt{md}$ with $V_\ell\in\SU(d)$ and $V_1V_2\cdots V_m=I$.
\end{lemma}

\begin{proof}
The product of the unscaled blocks $U_\ell U_{\ell+1}^\dagger$ telescopes to $U_1U_{m+1}^\dagger=I$. Conversely, given
$V_\ell\in\SU(d)$ with $V_1\cdots V_m=I$, put $U_1=I$ and $U_{\ell+1}=V_\ell^{\dagger}U_\ell$ for $\ell=1,\dots,m-1$.
Then $U_\ell U_{\ell+1}^\dagger=V_\ell$ for $\ell<m$, and $U_mU_1^\dagger=(V_1\cdots V_{m-1})^\dagger=V_m$ because the
product of all $m$ matrices is the identity.
\end{proof}

For a state with blocks $V_\ell/\sqrt{md}$, the unscaled blocks $(V_1,\dots,V_m)$ form a \emph{reference tuple} exactly when each $V_\ell$ is special unitary and their ordered product is $I$ (Lemma~\ref{lem:closed}).

For any tuple of special unitary matrices a change of frames conjugates the cyclic product by the frame at the initial index.
Choosing $U_1=I$ and $U_{\ell+1}=U_\ell V_\ell$ for $\ell<m$ brings the first $m-1$ matrices to $I$ and leaves the full product in the last block. Thus the conjugacy class of the product classifies the tuples up to frame changes.
The reference tuples form the class of the identity.
After a reversal the unscaled product is $-I$ at every initial index.
For odd $d$ the negated matrix has determinant $-1$ and lies outside $\SU(d)$.
For even $d$ it remains in $\SU(d)$, though the product has changed.

The experimenter receives $k$ copies of the state, prepared with the same frames and, in the event of reversal, the same position of the sign change. If the frames could vary independently from copy to copy, only the zero test on $H^{\otimes k}$ would be unambiguous. Indeed the reference states span $H$ (Theorem~\ref{thm:forms}(a)), so their arbitrary tensor products span $H^{\otimes k}$.
With fixed frames every input $x^{\otimes k}$ belongs to $\operatorname{Sym}^kH$, so compressing a measurement to this subspace preserves all outcome probabilities.

\begin{definition}\label{def:routes:test}
A \emph{$k$-copy test}, or \emph{two-copy test} when $k=2$, is an operator $E$ on $\operatorname{Sym}^kH$ with
$0\le E\le 1$. It is the detection effect of a two-outcome measurement $\{E,1-E\}$. Its \emph{detection probability} on a state $x\in H$ is $\inn{x^{\otimes k}}{E\,x^{\otimes k}}$.
The test \emph{annihilates} $x$ if $E\,x^{\otimes k}=0$, that is, if its detection probability on $x$ is zero. It is
\emph{unambiguous} if it annihilates every reference state. The \emph{power} of an unambiguous test is the infimum of
its detection probabilities over all reversed states, that is, over all frames and all positions of the sign change, and the \emph{optimal
power} $p_*^{(k)}(m,d)$ is the supremum of the powers of the unambiguous $k$-copy tests. An unambiguous test is
\emph{optimal} if its power equals $p_*^{(k)}(m,d)$. Write $p_*(m,d)=p_*^{(2)}(m,d)$.
\end{definition}

If the input is either a reference state or a reversed state, only the latter can give the conclusive outcome of an unambiguous test. This is the one-sided form of the requirement of
unambiguous state discrimination, introduced by Ivanovi\'c, Dieks and Peres for two pure
states~\cite{Ivanovic1987,Dieks1988,Peres1988}: only a reversal is reported conclusively, and the other outcome is
inconclusive. The probability of a conclusive outcome, averaged with prior probabilities, is the probability of success of
Rudolph, Spekkens and Turner~\cite[Sec.~II, (2)]{RudolphSpekkensTurner2003}, and the survey of Barnett and
Croke~\cite[\S3.2, (39)]{BarnettCroke2009} displays the complementary probability of an inconclusive outcome. Unambiguity amounts to zero
false-alarm probability in signal detection, or zero type I error in statistics. In the language of statistical
tests, the power defined here is the least power over a composite alternative, so an optimal test solves a maximin
problem.

For $w\in\operatorname{Sym}^kH$ the function $x\mapsto\inn{w}{x^{\otimes k}}$
is a homogeneous polynomial of degree $k$ in the entries of $x$, and every such polynomial arises from exactly one
$w$, its \emph{representing vector}. The polynomial is the amplitude of $x^{\otimes k}$ along $w$, and multiplying $x$ by a
phase $\zeta$ multiplies it by $\zeta^k$. Its squared modulus is measured on $k$ copies up to normalization: for $w\ne0$ the projector onto
the line of $w$ has detection probability $|\inn{w}{x^{\otimes k}}|^2/\|w\|^2$. This is a special case of Brun's
measurements of polynomials in the entries of the density matrix~\cite[(1), (9)]{Brun2004}. By the spectral
decomposition of $E$, the detection probability is a nonnegative
combination of squared moduli $|\inn{w}{x^{\otimes k}}|^2$ of such polynomials, one for each eigenvector. Let
\[
  W_k=\{w\in\operatorname{Sym}^kH:\ \inn{w}{c^{\otimes k}}=0\text{ for every reference state }c\},
\]
the space of representing vectors of the forms of degree $k$ that vanish on all reference states, and let $\Pi_{W}$ denote
the orthogonal projector onto $W_k$ when $k$ is clear.

For any property of pure states, Lovitz and Lowe~\cite[Lemma~2.1 and proof]{LovitzLowe2026} describe the acceptance effects of tests that always accept states with the property. Taking the reference rays as the property and the complementary outcome in $\operatorname{Sym}^kH$ gives part~(a) below. For a complex homogeneous algebraic cone of three-qubit states, Wu et al.~\cite[\S III.A, Thm.~1]{Wu2026} describe the detection projector by the degree-$k$ forms vanishing on the cone.

\leannote{stronger}{(a) \leandecl{Loops.isUnambiguous_iff_le}. (b) \leandecl{Routes.projector_reversal}. (c) \leandecl{Loops.optimum_iff}, \leandecl{Loops.isUnambiguous_of_le_of_le}, for every number of copies.}
\begin{lemma}\label{lem:tests}
Let $k\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A $k$-copy test $E$ is unambiguous if and only if $E\le\Pi_W$.
\item The projector $\Pi_W$ has the same detection probability on every reversed state, and this value is
  $p_*^{(k)}(m,d)$.
\item Let $k=2$, and let $L\subseteq W_2$ be the span of the vectors $\Pi_W(q\otimes q)$ over all reversed states $q$.
  A two-copy test $E$ is optimal if and only if $\Pi_L\le E\le\Pi_W$.
\end{enumerate}
\end{lemma}

The largest unambiguous test is the projector $\Pi_W$, and frame changes and cyclic shifts make its detection probability
the same on every reversed state.

\begin{proof}
(a) Since $E\ge0$, the test annihilates $c$ exactly when $E\,c^{\otimes k}=0$. So $E$ is unambiguous exactly when it
vanishes on the span of the vectors $c^{\otimes k}$, which is $W_k^\perp$. A self-adjoint $E$ with $0\le E\le1$ vanishing
on $W_k^\perp$ satisfies $E=\Pi_WE\Pi_W\le\Pi_W$. Conversely $E\le\Pi_W$ gives
$\inn{c^{\otimes k}}{E\,c^{\otimes k}}\le\|\Pi_Wc^{\otimes k}\|^2=0$.

(b) The frame changes $T_U$ of \eqref{eq:routes:frames} and the cyclic shift
$(x_1,\dots,x_m)\mapsto(x_2,\dots,x_m,x_1)$ are unitaries of $H$ that permute the reference states, the latter because
a cyclic product of the unscaled blocks is conjugate to $V_1\cdots V_m$ (Lemma~\ref{lem:closed}). Their $k$th tensor powers therefore preserve $W_k$ and
commute with $\Pi_W$. Since $T_U$ acts separately and linearly on each block, it commutes with a sign change at $i$.
By Definition~\ref{def:routes:states} every reversal at $i$ is thus the image under some $T_U$ of the reversal at $i$ of $(I,\dots,I)/\sqrt{md}$. The shift moves the sign change to any position.
Hence $\inn{q^{\otimes k}}{\Pi_W q^{\otimes k}}$ is constant on reversed states. By (a) every unambiguous test satisfies $E\le\Pi_W$, so its power is at most this common value, which $\Pi_W$ attains.

(c) Write $q_2=q\otimes q$. If $\Pi_L\le E\le\Pi_W$, then $E$ is unambiguous by (a) and $E=\Pi_WE\Pi_W$, so for every
reversed state $q$
\[
  \inn{q_2}{E\,q_2}=\inn{\Pi_Wq_2}{E\,\Pi_Wq_2}\ \ge\ \inn{\Pi_Wq_2}{\Pi_L\Pi_Wq_2}=\|\Pi_Wq_2\|^2=p_*(m,d).
\]
Conversely let $E$ be optimal. Then $E\le\Pi_W$ by (a), so by (b) its probability on each reversed state is at most $p_*(m,d)$, and by optimality its infimum is $p_*(m,d)$. Thus every reversed state attains that value.
The nonnegative operator $\Pi_W-E$ has zero expectation in $q_2$, so its square root annihilates $q_2$ and $E\,q_2=\Pi_Wq_2$.
Since $E$ vanishes on $W_2^\perp$, it follows that $E\,\Pi_Wq_2=\Pi_Wq_2$.
Thus $E$ fixes $L$ pointwise. Self-adjointness gives $E(L^\perp)\subseteq L^\perp$, and positivity gives
$E=\Pi_L+(1-\Pi_L)E(1-\Pi_L)\ge\Pi_L$.
\end{proof}

In terms of mixed states, average the $k$-copy states over frames drawn from Haar measure, the same frames on every
copy, and give every position of the sign change positive prior probability. Haar measure has full support and the detection probabilities
are continuous, so by (a) a reversal can be reported unambiguously with positive probability exactly when the support
of the average over reversed states is not contained in the support of the average over reference states. By (a) and (b) the largest test $\Pi_W$ has the same detection probability on every reversed state. Thus the optimal average and worst-case detection probabilities coincide.

Fix an ordered pair of distinct indices $(i,j)$. Write
\[
  F=x_i\,x_{i+1}\cdots x_{j-1}
\]
for the product of the first run and $\Xi=x_j\cdots x_{i-1}$ for the product of the second.
On a reference tuple $F\Xi=I$, so
$F=\Xi^{-1}=\adj\Xi$, where the adjugate $\adj\Xi$ is the transpose of the cofactor matrix.
The adjugate expresses the comparison as a polynomial even for singular blocks.

\begin{definition}\label{def:routes:omega}
The \emph{product difference} at the pair $(i,j)$ is the polynomial map
\[
  \om{i}{j}x=F-\adj\Xi .
\]
\end{definition}

Figure~\ref{fig:loops} shows the split before blocks $1$ and $3$ for three qutrit blocks and four qubit blocks.

For four qubit blocks take unscaled matrices $A,B,C,D$ in the special unitary group whose product $\Gamma=ABCD$ need not be $I$. Since
$\adj V=V^\dagger$ on $\SU(2)$, the product difference at the pair $(1,3)$ is $AB-D^\dagger C^\dagger$.
The inverse product in the second term corresponds to taking the second run in the opposite orientation in the lattice convention. The difference is the lattice field strength of a plaquette used by Ipp and
M\"uller~\cite[(4.17), (4.20), arXiv numbering]{IppMueller2018}, who refer to Smit's book~\cite{Smit2002} for (4.17).
Frame changes multiply it on the left by frame $1$ and on the right by the inverse of frame $3$, and $(AB-D^\dagger C^\dagger)(AB-D^\dagger C^\dagger)^\dagger=2I-\Gamma-\Gamma^\dagger$.

\leannote{formal}{\leandecl{Routes.routeDifference_mul}, \leandecl{Routes.routeDifference_eq_zero_iff}, \leandecl{Routes.normalizedRouteDifference_eq_zero_iff}.}
\begin{lemma}\label{lem:return}
For all matrices $x_1,\dots,x_m\in M_d(\C)$ and every pair $(i,j)$,
\begin{equation}\label{eq:routes:return}
  \Bigl(\om{i}{j}x\Bigr)\Xi=F\Xi-(\det\Xi)\,I .
\end{equation}
In particular the two terms agree, $F=\adj\Xi$, on every reference tuple.
On a reference state $x$, the product difference $\om{i}{j}x$ vanishes if and only if its two terms $F$ and $\adj\Xi$ have the same
degree as polynomials in the entries of $x$.
\end{lemma}

\begin{proof}
The identity \eqref{eq:routes:return} is $(\adj\Xi)\Xi=(\det\Xi)I$, valid for every square matrix. If the matrices are
special unitary with product $I$, then $F\Xi=I$ and $\det\Xi=1$, so $(F-\adj\Xi)\Xi=0$ with $\Xi$ invertible. If $a$ blocks
make up the first run, then $F$ is homogeneous of degree $a$ and $\adj\Xi$ of degree $(m-a)(d-1)$.

Passing from the reference tuple to the state multiplies these two terms by $(md)^{-a/2}$ and $(md)^{-(m-a)(d-1)/2}$, respectively.
Their common unscaled value is invertible and $md>1$, so the scaled terms agree exactly when the degrees agree.
\end{proof}

For the qutrit reference state $(I,I,I)/3$ the split $(1,2)$ gives runs of one and two blocks.
The product difference compares $x_1=I/3$ with $\adj(x_2x_3)=I/81$, so it does not vanish.

An amplitude on two copies is a homogeneous quadratic, so a product difference gives one only if both terms have
degree two. The first run then has two blocks, leaving $m-2$ in the second run. Each of those contributes degree $d-1$ to the adjugate. Hence
\begin{equation}\label{eq:routes:count}
  (m-2)(d-1)=2 .
\end{equation}
The solutions are $(m,d)=(3,3)$ and $(4,2)$, three alternatives for a pair of qutrits and four for a pair of qubits.
A product difference is \emph{quadratic} when the first run contains two blocks and \eqref{eq:routes:count} holds.

For three qutrit blocks write $x=(X,Y,Z)$. Order the three quadratic product differences by the block whose adjugate appears in each, giving
\begin{equation}\label{eq:routes:omega-tri}
  \Omega(x)=\Bigl(\om{2}{1}x,\ \om{3}{2}x,\ \om{1}{3}x\Bigr)
  =\bigl(YZ-\adj X,\ ZX-\adj Y,\ XY-\adj Z\bigr).
\end{equation}
For four qubit blocks write $x=(A,B,C,D)$. The splits starting at the first and second blocks give
\begin{equation}\label{eq:routes:omega-sq}
  P=\om{1}{3}x=AB-\adj(CD),\qquad R=\om{2}{4}x=BC-\adj(DA).
\end{equation}
For $2\times2$ matrices the adjugate is linear, reverses products and is an involution, so interchanging the two runs in each split gives
$\om{3}{1}x=CD-\adj(AB)=-\adj P$ and $\om{4}{2}x=-\adj R$, signed rearrangements of the same entries.

In these two cases, projecting onto the span of the representing vectors of the entries of these product differences
gives unambiguous two-copy tests.
 \section{When two copies detect a reversal}\label{sec:loops}

Counting degrees gives the possible product differences. To decide whether one or two copies can detect a reversal unambiguously, it suffices to classify the linear and quadratic forms that vanish on all reference states.

\leannote{route}{(a) \leandecl{Routes.linearForms}. (b) \leandecl{Routes.triangleForms}, \leandecl{Routes.squareForms}, \leandecl{Routes.nonexceptionalForms}. Lean replaces Haar averaging by proving that the block variations are additive and vanish.}
\begin{theorem}\label{thm:forms}
Let $m\ge3$ and $d\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item No nonzero linear form on $H$ vanishes on all reference states.
\item A quadratic form on $H$, that is, a homogeneous polynomial of degree two in the entries of $x$, vanishes on all
  reference states if and only if it is a linear combination, with constant
  coefficients, of the entries of the quadratic product differences $\om{i}{i+2}x$, which exist only when
  $(m-2)(d-1)=2$, and, when $d=2$, of the differences $\det x_\ell-\det x_{\ell'}$ of block determinants.
\end{enumerate}
\end{theorem}

For three qutrit blocks the pairs $(i,i+2)$ are $(1,3)$, $(2,1)$ and $(3,2)$, those collected in $\Omega$
in \eqref{eq:routes:omega-tri}. For four qubit blocks they are $(1,3)$, $(2,4)$, $(3,1)$ and $(4,2)$.
For $d\ge3$ and $(m,d)\ne(3,3)$ the theorem says that no nonzero quadratic form vanishes on all reference states, and
for qubits with any number of alternatives other than four only the determinant differences do. The proof groups monomials by how they transform under central phases on the blocks. First, identities on freely varying special unitary blocks extend to arbitrary matrices if the polynomials are homogeneous in each block separately.

\begin{proof}
The forms listed vanish on all reference states, by Lemma~\ref{lem:return} for the product differences and because every
block of a reference state has the same determinant $(md)^{-d/2}$.

\emph{Extension from special unitaries.} Let $S$ be a set of indices and $f$ a polynomial in the blocks $x_\ell$,
$\ell\in S$, homogeneous in each block separately. If $f$ vanishes whenever every block lies in $\SU(d)$, then $f=0$.
Indeed, homogeneity in each block extends the vanishing to scalar multiples of special unitaries, and these include
$\mathrm U(d)$, since a unitary $U'$ equals $\lambda U$ with $\lambda^d=\det U'$ and $U\in\SU(d)$. Fix one block and
unitaries $U,V$. The polynomial $z\mapsto f(\dots,U\operatorname{diag}(z_1,\dots,z_d)V,\dots)$ vanishes on the torus
$|z_1|=\dots=|z_d|=1$, hence identically, since its coefficients are its Fourier coefficients on the torus. By the
singular value decomposition every matrix has the form $U\operatorname{diag}(z)V$, so $f$ vanishes when this block is
arbitrary and the others are unitary. Repeating the argument block by block gives $f=0$. A form $f$ of degree $k$
takes the value $(md)^{-k/2}f(V_1,\dots,V_m)$ at a reference state, so it vanishes on the reference states exactly when it
vanishes on the reference tuples. Throughout, the projection of the set of reference tuples onto any $m-1$ positions
is all of $\SU(d)^{m-1}$, because the remaining matrix can be chosen to make the product the identity.

\emph{Phase classes.} Let $f$ be a form of degree one or two that vanishes on all reference states, and let $G$ be the group of tuples $\zeta=(\zeta_1,\dots,\zeta_m)$ of $d$th roots of unity with
$\zeta_1\cdots\zeta_m=1$, acting by $x_\ell\mapsto\zeta_\ell x_\ell$. It maps reference states to reference states, since
$\zeta_\ell V_\ell\in\SU(d)$ and the ordered product is unchanged. A monomial in the entries of $x$ has a
\emph{multidegree} $n\in\mathbb Z_{\ge0}^m$, recording how many of its factors come from each block, and $G$ multiplies
it by the character $\zeta^n=\prod_\ell\zeta_\ell^{n_\ell}$. For each character $\chi$ of $G$, averaging
$\overline{\chi(\zeta)}\,f(\zeta x)$ over $\zeta\in G$ splits $f$ into components $f_\chi$, each the sum of the monomials of $f$ with character $\chi$, and each $f_\chi$
again vanishes on all reference states. Two multidegrees $n,n'$ give the same character, and so lie in one \emph{phase class}, exactly when all the differences
$\delta_\ell=n_\ell-n'_\ell$ are congruent modulo $d$: putting a primitive root $\zeta$ on block $i$ and $\zeta^{-1}$ on
block $j$ shows $\delta_i\equiv\delta_j$, and conversely $\delta\equiv c(1,\dots,1)$ gives
$\zeta^\delta=(\zeta_1\cdots\zeta_m)^c=1$.

In degree one, two distinct multidegrees differ by $\delta=e_i-e_j$, which has a zero entry since $m\ge3$; the
congruence would force $1\equiv0$. So each class has one multidegree.

In degree two, let $\delta\ne0$ join two multidegrees of one class, with common residue $c$.
The positive entries of $\delta$ sum to at most $2$, and $\sum_\ell\delta_\ell=0$.
If $c\equiv0$, every $\delta_\ell$ is a multiple of $d$ with $|\delta_\ell|\le2$, so $d=2$ and $\delta=2e_i-2e_j$.

If $c\not\equiv0$, every $\delta_\ell$ is nonzero. Every block therefore supplies at least one of the four factors counted by $n$ and $n'$ together, so $m\le4$.
Up to order and overall sign, $\delta$ is then $(1,1,-2)$ for $m=3$, requiring $d=3$, or $(1,1,-1,-1)$ for $m=4$, requiring $d=2$.
For $m=4$ each pair of positions is consecutive or alternating.

The degree-two classes, with $i$ any index, are as follows.
\begin{center}\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Multidegrees in the class & Occurs for & What remains\\
\midrule
one multidegree & $(m,d)\ne(3,3),(4,2)$ & nothing\\
$2e_1,\dots,2e_m$ & $d=2$ & $\det x_\ell-\det x_{\ell'}$\\
$2e_i$ and $e_{i+1}+e_{i+2}$ & $(m,d)=(3,3)$ & entries of $\om{i+1}{i}x$\\
$e_i+e_{i+1}$ and $e_{i+2}+e_{i+3}$ & $(m,d)=(4,2)$ & entries of $\om{i}{i+2}x$\\
$e_1+e_3$ and $e_2+e_4$ & $(m,d)=(4,2)$ & nothing\\
\bottomrule
\end{tabular}
\end{center}

\emph{A multidegree by itself.} A class with one multidegree $n$ gives a component $f_n$ that is a polynomial in the at most
two blocks it involves, homogeneous in each. Those blocks vary freely over $\SU(d)$ on reference tuples, so $f_n=0$ by the
extension step. This proves (a), and settles every class of degree two when
$d\ge3$ and $(m,d)\ne(3,3)$. For $d=2$ and $m\ne4$ only the class $2e_1,\dots,2e_m$ remains.

\emph{One block twice.} Let $d=2$ and suppose that $f=\sum_\ell f_\ell(x_\ell)$, with each $f_\ell$ a quadratic form
on $M_2(\C)$, vanishes on all reference states. To show that each $f_\ell$ is constant on $\SU(2)$, choose $V_1,\dots,V_{m-1}$ independently from normalized Haar measure on $\SU(2)$ and complete the
reference tuple with $V_m=(V_1\cdots V_{m-1})^{-1}$. Any two of the $V_\ell$ are independent and Haar distributed. For two of $V_1,\dots,V_{m-1}$ this holds by
construction. For a pair $(V_i,V_m)$ with $i<m$, choose $\ell_0<m$ with $\ell_0\ne i$, which exists since $m\ge3$, and fix all of
$V_1,\dots,V_{m-1}$ except $V_{\ell_0}$. In $V_m$ the inverse of $V_{\ell_0}$ is multiplied on either side by fixed special unitary matrices. By invariance of Haar measure under inversion and both translations, $V_m$ is Haar distributed given the fixed matrices, in particular given $V_i$.

Put $g_\ell=f_\ell(V_\ell)-\mathbb E\,f_\ell(V_\ell)$. Since $\sum_\ell f_\ell(V_\ell)=0$, the sum $\sum_\ell g_\ell$ is a
constant with mean zero, hence zero, and pairwise independence gives
$0=\mathbb E\bigl|\sum_\ell g_\ell\bigr|^2=\sum_\ell\mathbb E|g_\ell|^2$. So each $g_\ell$ vanishes almost surely, and by
continuity and full support of Haar measure each $f_\ell$ is constant on $\SU(2)$, equal to $c_\ell$ say. Then $f_\ell-c_\ell\det$ vanishes on $\SU(2)$, so $f_\ell=c_\ell\det$ by the
extension step, and evaluating at the reference tuple $(I,\dots,I)$ gives $\sum_\ell c_\ell=0$. Hence $f$ is a combination of
differences of block determinants.

\emph{Consecutive blocks.} In a class of two multidegrees one of which involves two consecutive blocks once each, the component is $\beta(X,Y)+g$, where $X=x_i$ and $Y=x_{i+1}$ are
consecutive blocks, $\beta$ is bilinear and $g$ is a polynomial in the other blocks, of the same multidegree as $\adj\Xi$
for the product $\Xi=x_{i+2}\cdots x_{i-1}$ of the second run. The component vanishes on the reference tuples, and on these $XY\Xi=I$.
Replacing $(X,Y)$ by $(XY,I)$ gives another reference tuple and leaves $g$ unchanged, so $\beta(X,Y)=\beta(XY,I)$ for all $X,Y\in\SU(d)$. Put $\lambda(M)=\beta(M,I)$, a linear functional on
$M_d(\C)$. The bilinear form $\beta(X,Y)-\lambda(XY)$ vanishes on $\SU(d)^2$, hence identically. On reference tuples
$g=-\lambda(XY)=-\lambda(\Xi^{-1})=-\lambda(\adj\Xi)$, and the factors in $\Xi$ vary freely, so $g=-\lambda(\adj\Xi)$
identically by the extension step. The component is therefore $\lambda(XY-\adj\Xi)=\lambda\bigl(\om{i}{i+2}x\bigr)$, a
combination of entries of a quadratic product difference.

\emph{Alternating blocks.} For four qubit blocks the last case is $\beta(A,C)+g(B,D)$ with $\beta$ and $g$ bilinear, vanishing on
the reference tuples, that is, for $A,B,C,D\in\SU(2)$ with $ABCD=I$. Putting $B=I$ and closing with $D=(AC)^{-1}$ shows that $\beta(A,C)$ depends only on $AC$, so as before
$\beta(A,C)=\lambda(AC)$ for a linear functional $\lambda$. Putting $C=I$ and $A=(BD)^{-1}$ then gives
$g(B,D)=-\lambda\bigl((BD)^{-1}\bigr)$ on $\SU(2)^2$. On a general reference tuple $(BD)^{-1}=ABCB^{-1}$, so
\[
  \lambda(AC)=\lambda(ABCB^{-1})\qquad\text{for all }A,B,C\in\SU(2).
\]
The matrices $B=\operatorname{diag}(i,-i)$ and $C=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ lie in
$\SU(2)$ and anticommute, so $BCB^{-1}=-C$ and $\lambda(AC)=0$ for every $A\in\SU(2)$. Since $\SU(2)$ spans
$M_2(\C)$, $\lambda=0$, and the extension step gives $\beta=g=0$.

Summing the components over all classes proves (b).
\end{proof}

\leannote{route}{\leandecl{Count.pStar_one_eq_zero}, \leandecl{Count.pStar_two_pos_iff}. A count of characters replaces the appeal to Theorem~\ref{thm:forms}.}
\begin{theorem}\label{thm:two}
One copy never detects a reversal: $p_*^{(1)}(m,d)=0$ for all $m\ge3$ and $d\ge2$. Two copies detect a reversal,
$p_*(m,d)>0$, exactly for $(m,d)=(3,3)$ and $(4,2)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:tests}(b), $p_*^{(k)}(m,d)>0$ exactly when some form of degree $k$ vanishing on all reference states is
nonzero at a reversed state. For $k=1$ there is no such form by Theorem~\ref{thm:forms}(a). For $k=2$ and
$(m,d)\notin\{(3,3),(4,2)\}$, Theorem~\ref{thm:forms}(b) leaves only the determinant differences of qubit blocks, and
$\det(-V)=\det V$ for $2\times2$ matrices, so they vanish on reversed states as well. On the reversal
$(-I,I,I)/3$ for qutrits, $\om{1}{3}x=XY-\adj Z=-2I/9$, and on the reversal $(-I,I,I,I)/\sqrt8$ for qubits,
$P=-I/8-I/8=-I/4$.
\end{proof}

From here to Theorem~\ref{thm:optimal}, $(m,d)$ is $(3,3)$ or $(4,2)$.

The \emph{pairs of the test} are the three index pairs $(2,1),(3,2),(1,3)$ for qutrits and
$(1,3)$ and $(2,4)$ for qubits. In the latter case interchanging the runs gives $-\adj P$ and $-\adj R$, whose entries are the same up to order and sign. Taking all four ordered pairs would only double the sum below.
Let $\Pi_\Omega$ be the orthogonal projector onto the span of the representing vectors of the entries of the product differences of the test.

\leannote{details}{\leandecl{Triangle.inner_qVec_qVec}, \leandecl{Square.inner_formVec8}, \leandecl{Triangle.rDet_eq}, \leandecl{Square.detectionProbability_Pi8}, \leandecl{Routes.exceptional_reversal_probability}, \leandecl{Routes.exceptional_power}.}
\begin{theorem}\label{thm:power}
For three qutrit blocks and for four qubit blocks, the representing vectors of the entries of the product differences of the test are pairwise orthogonal of squared norm $(d+2)/2$, and $\Pi_\Omega$ has detection probability
\begin{equation}\label{eq:loops:rOmega}
  r_\Omega(x)=\frac{2}{d+2}\sum_{\text{pairs of the test}}\Bigl\|\om{i}{j}x\Bigr\|^2
\end{equation}
on unit vectors $x$. On every reversed state it equals
\[
  \frac{16}{m^2d(d+2)}=\begin{cases}16/135&\text{for qutrits},\\ 1/8&\text{for qubits},\end{cases}
\]
and these are the optimal powers $p_*(3,3)=16/135$ and $p_*(4,2)=1/8$.
\end{theorem}

For arbitrary $x\in H$, the right side of \eqref{eq:loops:rOmega} defines $r_\Omega$ as a homogeneous quartic, the
extension of the detection probability from unit vectors; the word probability is kept for unit vectors. For
qutrits write
\begin{equation}\label{eq:loops:r}
  r(x)=\tfrac25\,\|\Omega(x)\|^2,
\end{equation}
with $\Omega$ as in \eqref{eq:routes:omega-tri}, and for qubits $r_\Omega(x)=\frac12(\|P\|^2+\|R\|^2)$.

\begin{proof}
Use the entries of the blocks as orthonormal coordinates on $H$. A product $x_ax_b$ of two distinct coordinates has
representing vector $(e_a\otimes e_b+e_b\otimes e_a)/2$, of squared norm $1/2$, and distinct monomials have
orthogonal representing vectors. An entry of a product difference of the test has $d$ monomials from the first product and
two from the adjugate of the second product, a cofactor of a qutrit block or an entry of the product of two qubit blocks up to sign, all with coefficients
$\pm1$ and all products of two distinct coordinates. A product monomial records its two blocks, the row and column of
its entry and the intermediate index. A cofactor monomial on one qutrit block records the omitted row and column, hence
its entry. The two runs for each of the selected pairs use distinct sets of blocks, with no set repeated across pairs, so no monomial occurs twice. This gives the orthogonality and the squared norm $(d+2)/2$, and
\eqref{eq:loops:rOmega} follows: for orthogonal $w_t$ of squared norm $(d+2)/2$ the projector has expectation
$\sum_t|\inn{w_t}{x\otimes x}|^2/\|w_t\|^2$.

On a reversed state, unscaled, the product $F\Xi$ from any initial index is $-I$. Then \eqref{eq:routes:return} reads $\bigl(\om{i}{j}x\bigr)\,\Xi=-(1+\det\Xi)\,I$. By \eqref{eq:routes:return} a
product difference vanishes when the second product has determinant $-1$, and otherwise equals $-2\Xi^{-1}$, twice a unitary
matrix up to sign, of squared norm $4d$. For qutrits the second run consists of one block, a different one for each pair of indices.
Exactly one of these blocks has changed sign and has determinant $-1$. For qubits $d$ is even, so in both splits the second product has determinant $1$. So in
both cases exactly two product differences of the test are nonzero. After scaling by $(md)^{-1}$ each contributes $4d/(md)^2$, and
\[
  r_\Omega=\frac{2}{d+2}\cdot\frac{8d}{(md)^2}=\frac{16}{m^2d(d+2)} .
\]
By Theorem~\ref{thm:forms}, $W_2$ is spanned by the entries of the product differences of the test for qutrits, and for qubits by these
entries and the determinant differences. The latter are orthogonal to the entries of the product differences because each determinant involves one block
twice. They vanish on reversed states. Hence $\Pi_W$ and $\Pi_\Omega$ agree on reversed states, and
Lemma~\ref{lem:tests}(b) identifies the common value as the optimal power.
\end{proof}

For qubits let $\Pi_8=\Pi_\Omega$, of rank eight, and let $\Pi_{11}=\Pi_W$, the projector onto the span of the eight
entries of $P$ and $R$ and the three independent determinant differences.

\leannote{formal}{(a) \leandecl{Triangle.power_eq_iff_eq_Pi27}, \leandecl{Triangle.finrank_formSpan_qEntries}, \leandecl{Triangle.rDet_eq}. (b) \leandecl{Routes.square_optimal_iff}, \leandecl{Square.detectionProbability_Pi11_sub_Pi8_revState}.}
\begin{theorem}\label{thm:optimal}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For three qutrit blocks the optimal two-copy test is unique: it is the rank-$27$ projector $\Pi_\Omega$, with
  detection probability $r(x)=\frac25\|\Omega(x)\|^2$ on unit vectors.
\item For four qubit blocks a two-copy test $E$ is optimal if and only if $\Pi_8\le E\le\Pi_{11}$. The difference
  $\Pi_{11}-\Pi_8$ has detection probability zero on every reversed state.
\end{enumerate}
\end{theorem}

A central element of $\SU(d)$ acting on one frame changes the value of one
of the two nonzero product differences and not the other, so the values on reversed states separate the pairs of the test, and at
each index pair they run over the matrices $U_iU_j^\dagger$, up to a fixed nonzero scalar, which span $M_d(\C)$.

\begin{proof}
By Lemma~\ref{lem:tests}(c), optimality means $\Pi_L\le E\le\Pi_W$, where $L$ is the span of $\Pi_W(q\otimes q)$ over reversed states $q$.
It suffices to show that $L$ is the span of the entries of the product differences, of dimension $27$ for qutrits and $8$ for qubits. By the proof of
Theorem~\ref{thm:power}, $\Pi_W(q\otimes q)=\sum_t\Omega_t(q)\,w_t/\|w_t\|^2$, where $\Omega_t$ runs over the
entries of the product differences of the test and $w_t$ are their orthogonal representing vectors, so $\Omega_t(q)=\inn{w_t}{q\otimes q}$.
Thus $\dim L$ is the dimension of the complex span of the tuples $\bigl(\om{i}{j}q\bigr)_{\text{pairs of the test}}$ as $q$ ranges over the reversed states.

Let $q$ be obtained by changing the sign of one block of the reference state with frames $U$.
For the pair $(i,j)$ the unscaled second product is
$\Xi=\pm U_jU_i^\dagger$, and by the proof of Theorem~\ref{thm:power} a nonzero product difference has unscaled value $-2\Xi^{-1}$.
Thus its value is a fixed nonzero scalar times $U_iU_j^\dagger$, with the scalar depending only on the index pair and the position of the sign change.

Fix that position. Each of the two index pairs giving nonzero values contains an index absent from the other pair.
For qutrits, reversing block $1$ gives nonzero values at $(3,2)$ and $(1,3)$, which share only index $3$. The other positions follow by cyclic shift. For qubits the two sets of indices are
$\{1,3\}$ and $\{2,4\}$. Multiply the frame at such an unshared index by a central element $\zeta I\in\SU(d)$ with $\zeta\ne1$,
namely $\zeta=e^{2\pi i/3}$ for qutrits and $\zeta=-1$ for qubits. This multiplies one value by
$\zeta^{\pm1}$ and leaves the other unchanged. The difference of the two vectors of values is therefore nonzero at one index pair only,
where it is a nonzero multiple of $U_iU_j^\dagger$. As the frames vary these matrices run over $\SU(d)$, which spans
$M_d(\C)$. Every product difference of the test is nonzero for some position of the sign change, so $L$ is the whole span.

For qutrits $W_2$ is this span by Theorem~\ref{thm:forms}, so $\Pi_L=\Pi_W=\Pi_\Omega$, which gives (a). For
qubits $\Pi_L=\Pi_8$ and $\Pi_W=\Pi_{11}$, and $\Pi_{11}-\Pi_8$ projects onto the determinant differences, which
vanish on reversed states.
\end{proof}

When the unscaled blocks are special unitary, their ordered product $\Gamma$ starting at index $1$ is the
\emph{holonomy}. A change of frames conjugates $\Gamma$, so its trace is frame invariant. In the two cases of positive power
the detection probability of every optimal two-copy test is proportional to the normalized
fundamental-representation plaquette term $1-\Rea\tr(\Gamma)/d$ of Wilson's lattice
action~\cite[(3.27)--(3.29)]{Wilson1974}. For three factors the lattice comparison uses a plaquette with boundary of length three.

\leannote{route}{\leandecl{Routes.triangle_wilson}, \leandecl{Routes.square_wilson}, \leandecl{Routes.nonexceptional_wilson}. Outside the two cases a character count replaces Theorem~\ref{thm:forms}.}
\begin{proposition}\label{prop:wilson}
Let $x=(V_1,\dots,V_m)/\sqrt{md}$ with $V_\ell\in\SU(d)$ and $V_1\cdots V_m=\Gamma$. For three qutrit blocks, $(m,d)=(3,3)$, every optimal two-copy test has
detection probability $\frac4{45}\bigl(1-\Rea\tr(\Gamma)/3\bigr)$ on $x$, and for four qubit blocks, $(m,d)=(4,2)$,
$\frac1{16}\bigl(1-\Rea\tr(\Gamma)/2\bigr)$. For every other $(m,d)$ every unambiguous two-copy test has detection
probability zero on $x$.
\end{proposition}

\begin{proof}
For $(m,d)\notin\{(3,3),(4,2)\}$, Theorem~\ref{thm:forms} leaves only differences of qubit determinants, which vanish
on $x$ because its blocks all have the determinant $(md)^{-d/2}$; by Lemma~\ref{lem:tests}(a) every unambiguous two-copy
test then annihilates $x$. For four qubit blocks the determinant differences vanish on $x$ for the same reason, so
$\Pi_{11}(x\otimes x)=\Pi_8(x\otimes x)$, and every optimal $E$, which fixes the range of $\Pi_8$ by
Theorem~\ref{thm:optimal}(b), has $\inn{x\otimes x}{E(x\otimes x)}=\|\Pi_8(x\otimes x)\|^2=r_\Omega(x)$. In both
cases it remains to evaluate $r_\Omega$. Write $V=(V_1,\dots,V_m)$, so that $x=V/\sqrt{md}$. For $V$, the product
$F\Xi$ at the pair $(i,j)$ is the cyclic product starting at index $i$, a unitary conjugate of $\Gamma$, and
$\det\Xi=1$, so by \eqref{eq:routes:return}
\[
  \Bigl\|\om{i}{j}V\Bigr\|^2=\|(F\Xi-I)\Xi^{-1}\|^2=\|\Gamma-I\|^2=2d-2\Rea\tr\Gamma .
\]
For each pair of the test both terms of the product difference are quadratic, so $\|\om{i}{j}x\|^2$ is this divided by $(md)^2$. With three pairs of the test for qutrits and two for qubits,
\eqref{eq:loops:rOmega} gives $\frac25\cdot3\cdot\frac{6-2\Rea\tr\Gamma}{81}$ and
$\frac12\cdot2\cdot\frac{4-2\Rea\tr\Gamma}{64}$, which are the stated values.
\end{proof}

For four qubit blocks a reversal has $\Gamma=-I$ and the formula returns the
optimal power $1/8$. For three qutrit blocks the unscaled determinants after reversal are $-1,1,1$ in some order. No common phase makes all three equal to $1$, so the proposition does not apply. In \eqref{eq:routes:return} the product difference vanishes when $\Xi$ is the negated block, leaving two contributions to the power $16/135$ of Theorem~\ref{thm:power}.

For qutrits the value $\frac4{45}(1-\Rea\tr(\Gamma)/3)$ is largest when $\Rea\tr\Gamma=-3/2$, which on
$\SU(3)$ happens exactly for $\Gamma=\omega I$ and $\Gamma=\omega^2I$, $\omega=e^{2\pi i/3}$. To see this, write the
eigenvalues of $\Gamma\in\SU(3)$ as $e^{i(s+t)}$, $e^{i(s-t)}$ and $e^{-2is}$. Then
\[
  \Rea\tr\Gamma=2\cos s\cos t+2\cos^2s-1\ \ge\ 2\bigl(|\cos s|-\tfrac12\bigr)^2-\tfrac32\ \ge\ -\tfrac32 ,
\]
with equality throughout exactly when $|\cos s|=1/2$ and $\cos t=-\operatorname{sgn}(\cos s)$. In that case the three eigenvalues
all equal $\omega$ or all equal $\omega^2$, so $\Gamma$ is scalar. The detection probability is then $2/15$, the maximum of
$r$ on all unit vectors (Theorem~\ref{thm:plane}(c)), so a state with special unitary unscaled blocks and central holonomy
$\omega I$ or $\omega^2I$ is a unit maximizer of $r$.

Suppose now that each frame can independently be any matrix in $\mathrm U(d)$ whose determinant lies in a fixed open arc of the unit circle.
A test on any number of copies that annihilates every reference state made from these frames also annihilates every reversal made from them and every reversal with $\SU(d)$ frames (Proposition~\ref{note:tolerance}).
Equal unknown determinants for all frames change nothing, since one common scalar puts all frames in $\SU(d)$. The example after that proposition changes the orientation of the frame pairs.

For the original $\SU(d)$ frames, write $\gamma=\gcd(m,d)$, $d=\gamma d_0$ and $m=\gamma m_0$. The optimal power on $k$
copies, $k\ge1$, is positive if and only if either ($d$ is odd and $k\ge d$) or ($\gamma>1$, $d_0$ is odd and
$k\ge d_0(m-m_0)$) (Proposition~\ref{note:threshold}). In particular it is zero for every $k$ when $d_0$ is even. A
pair of qubits with three alternatives has optimal power zero on any number of copies, and a pair of qutrits with six alternatives needs three copies. For
three qubit blocks the trace of the holonomy is $2$ on reference states and $-2$ on
reversed states, a frame invariant that separates the unscaled representatives. It does not separate the states. The
reversal $(-V_1,V_2,V_3)/\sqrt6$ of a reference state is the negative of the reference state $(V_1,-V_2,-V_3)/\sqrt6$, so the
two states lie on one ray, the trace changes sign with the representative, and no number of copies distinguishes them.

For four qubit blocks each reversed state, and each state with special unitary unscaled blocks, is detected with the same probability by all the optimal tests
$\Pi_8\le E\le\Pi_{11}$. Section~\ref{sec:square} asks whether one of them is singled out.
 \section{Ten forms for four qubit blocks}\label{sec:square}

By Theorem~\ref{thm:optimal} the optimal tests for four qubit blocks are the operators $E$ with $\Pi_8\le E\le\Pi_{11}$.
A quadratic relation among the eleven forms for $\Pi_{11}$ singles out a ten-dimensional subspace of their span independently of the basis, and hence an optimal projector $\Pi_{10}$. On the tangent space at $p$ the qutrit test gives four fifths of this projector's detection probability under the unitary identification of Theorem~\ref{thm:compression}.

Write $x=(A,B,C,D)\in M_2(\C)^4$ for the four blocks in cyclic order. The two product differences of the test are
\[
  P=\om{1}{3}x=AB-\adj(CD),\qquad R=\om{2}{4}x=BC-\adj(DA),
\]
and the three determinant differences are
\[
  \rho_0=\det A+\det C-\det B-\det D,\qquad
  \rho_1=\det A-\det C,\qquad
  \rho_2=\det B-\det D .
\]
By Theorem~\ref{thm:forms} the eight entries of $P$ and $R$ together with $\rho_0,\rho_1,\rho_2$ span the quadratic forms that vanish on all reference states with four qubit blocks.

\leannote{route}{\leandecl{Square.det_pForm_sub_det_rForm}, \leandecl{Square.eq_smul_Gamma0_of_eval_forms11}, \leandecl{Routes.square_relation_partial_span}. Explicit test points replace the substitutions of Appendix~\ref{sec:A2:uniqueness}.}
\begin{theorem}\label{thm:relation}
For all $x\in M_2(\C)^4$,
\begin{equation}\label{eq:square:relation}
  \det P-\det R=\rho_1\rho_2 .
\end{equation}
Up to a scalar factor this is the only quadratic relation among the eleven forms: a polynomial of degree at most two in eleven variables that vanishes identically in $x$ after the entries of $P$, $R$ and $\rho_0,\rho_1,\rho_2$ are substituted is a multiple of $\det P-\det R-\rho_1\rho_2$. The first partial derivatives of this relation, evaluated at the eleven forms, span the ten forms other than $\rho_0$.
\end{theorem}

\begin{proof}
For $2\times2$ matrices $F$ and $G$, expanding the determinant gives
\begin{equation}\label{eq:square:det}
  \det(F-\adj G)=\det F+\det G-\tr(FG).
\end{equation}
Applied to the two product differences this gives $\det P=\det(AB)+\det(CD)-\tr(ABCD)$ and $\det R=\det(BC)+\det(DA)-\tr(BCDA)$. The two traces agree by cyclicity, and the remaining four terms of $\det P-\det R$ factor as $(\det A-\det C)(\det B-\det D)$.

The partial derivative of $\det P$ with respect to $P_{ij}$ is $(\adj P)_{ji}$, so these four derivatives are the entries of $P$ up to order and sign; the same holds for $R$. The derivatives with respect to $\rho_1$ and $\rho_2$ are $-\rho_2$ and $-\rho_1$, and the derivative with respect to $\rho_0$ is zero. The uniqueness clause is proved in Section~\ref{sec:A2:uniqueness} of the appendix.
\end{proof}

By the chain rule an invertible linear change of the forms makes an invertible linear change of the first derivatives of the relation. Their span is therefore independent of the basis. By Theorem~\ref{thm:relation} this is the ten-dimensional space spanned by the entries of $P$ and $R$ and by $\rho_1,\rho_2$.

Let $\Pi_{10}$ be the orthogonal projector onto the span of the representing vectors of these ten forms in $\operatorname{Sym}^2(M_2(\C)^4)$ (Lemma~\ref{lem:tests}), and write $r_{10}(x)=\inn{x\otimes x}{\Pi_{10}(x\otimes x)}$ for all $x$, a homogeneous quartic that is the detection probability of $\Pi_{10}$ on unit vectors. Since $\Pi_8\le\Pi_{10}\le\Pi_{11}$, the test $\Pi_{10}$ is optimal by Theorem~\ref{thm:optimal}. The smallest optimal
test $\Pi_8$ already determines $\Pi_{10}$, through the zeros of the entries of $P$ and $R$ at which their differential is not
onto (Section~\ref{sec:A2:least} of the appendix).

The relation expresses multiplicativity of the octonion norm. Write the real quaternions as the matrices
$\left(\begin{smallmatrix}z&w\\-\bar w&\bar z\end{smallmatrix}\right)$ in $M_2(\C)$. Their complex span is $M_2(\C)$, the determinant restricts to the quaternion norm, and quaternion conjugation extends complex linearly to the adjugate. On $M_2(\C)^2$ put
\begin{equation}\label{eq:square:doubling}
  (a,b)(c,d)=\bigl(ac-\adj(d)\,b,\ da+b\adj(c)\bigr),\qquad \nu(a,b)=\det a+\det b .
\end{equation}
On pairs of real quaternions this is the Cayley--Dickson doubling of the quaternions, which gives the octonions $\Oct$ with the octonion norm $\nu$, a quadratic form; on $M_2(\C)^2$ it gives the complexified octonions $\Oct_\C=\Oct\oplus i\,\Oct$, as in Elduque's account of the doubling process~\cite[\S2.1, (7)]{Elduque2018}. The identity $\nu(st)=\nu(s)\nu(t)$ holds on $\Oct$, hence on $\Oct_\C$, since both sides are polynomials. A real quaternion $a$ has squared Frobenius norm $2\det a$, so on the real octonions the squared norm is $\|s\|^2=2\nu(s)$.

\leannote{details}{\leandecl{Square.octCNorm_spinorU}, \leandecl{Square.octCNorm_spinorV}, \leandecl{Square.octCMul_spinor}, \leandecl{Routes.spinorLinearEquiv}, \leandecl{Square.frob_spinor}, \leandecl{Square.inner_formVec10}, \leandecl{Routes.square_octonion_probability}, \leandecl{Square.det_pForm_sub_det_rForm_of_octonions}.}
\begin{proposition}\label{prop:octonions}
For $x=(A,B,C,D)$ put $u=(A,\,i\adj C)$ and $v=(B,\,-iD)$ in $\Oct_\C$. Then
\begin{equation}\label{eq:square:octonions}
  \nu(u)=\rho_1,\qquad \nu(v)=\rho_2,\qquad uv=(P,\ i\adj R).
\end{equation}
The map $x\mapsto(u,v)$ is unitary from $M_2(\C)^4$ onto $\Oct_\C^2$ with the sum of squared Frobenius norms on both sides. The representing vectors of the ten forms are orthogonal of squared norm two, so that
\begin{equation}\label{eq:square:r10}
  r_{10}(x)=\tfrac12\left(|\nu(u)|^2+|\nu(v)|^2+\|uv\|^2\right),
\end{equation}
and \eqref{eq:square:relation} is the identity $\nu(uv)=\nu(u)\nu(v)$.
\end{proposition}

\begin{proof}
Since $\det(i\adj C)=-\det C$ and $\det(-iD)=-\det D$, the two quadratic forms $\nu(u),\nu(v)$ are $\rho_1,\rho_2$. By \eqref{eq:square:doubling} the first component of $uv$ is $AB-\adj(-iD)\,i\adj C=AB-\adj(D)\adj(C)=AB-\adj(CD)=P$.
For the second component, the adjugate on $2\times2$ matrices is linear and is its own inverse, so $\adj R=\adj(BC)-DA$. This gives $-iDA+i\adj(C)\adj(B)=i\adj R$.
Then $\det P-\det R=\nu(P,i\adj R)$, which gives the last claim.

The adjugate of a $2\times2$ matrix permutes its entries up to sign, so it preserves the Frobenius norm; so does multiplication by $\pm i$. Hence $x\mapsto(u,v)$ is unitary.

By the proof of Theorem~\ref{thm:power} the representing vectors of the eight entries of $P$ and $R$ are orthogonal of squared norm $2$. Each of $\rho_1$ and $\rho_2$ is a sum of four monomials $\pm z_az_b$ in two distinct coordinates of one block, while each monomial of $P$ or $R$ involves two blocks, and $\rho_1$, $\rho_2$ involve disjoint sets of blocks. The representing vector of $z_az_b$ is $(e_a\otimes e_b+e_b\otimes e_a)/2$, of squared norm $1/2$, so the representing vectors of $\rho_1$ and $\rho_2$ also have squared norm $2$ and complete the orthogonal family. The detection probability of the projector onto ten orthogonal vectors $w_k$ is $\sum_k|\inn{w_k}{x\otimes x}|^2/\|w_k\|^2$, which is \eqref{eq:square:r10} since $\|uv\|^2=\|P\|^2+\|R\|^2$.
\end{proof}

The ten forms, written as $\nu(u),\nu(v)$ and the product of $(u,v)$ in $\Oct_\C$, give the classical quadratic equations whose nonzero solutions are the pure spinors of $\Spin(10)$. Written with octonions, up to a conjugation on one factor of the product, they appear as the second fundamental form of the complex Cayley plane in Landsberg and Manivel~\cite[\S3.3, after Prop.~3.4]{LandsbergManivel2003} and as the pure spinor conditions in Krasnov~\cite[\S4.3, (99)--(103)]{Krasnov2022}. Krasnov also uses the squared norm of the ten quadrics, up to a positive factor, as a potential vanishing on pure spinors~\cite[(180)]{Krasnov2022}. Movshev writes them in skew-matrix coordinates using Pfaffians~\cite[(28)]{Movshev2015}.

The detection probability of $\Pi_8$ is $r_\Omega=\tfrac12(\|P\|^2+\|R\|^2)$, so \eqref{eq:square:r10} reads $r_{10}=r_\Omega+\tfrac12(|\rho_1|^2+|\rho_2|^2)$.

Section~\ref{sec:triangle} finds these ten forms again, as the quadratic map whose graph is the complex Cayley plane near a reference state with three qutrit blocks.
 \section{The sign again}\label{sec:sign}

The qutrit test must work for every choice of frames and every position of the sign change. The states $p$ and $p'$ illustrate the case of identity frames and a change in the first block. The same change
of relative sign can be applied to any pair of orthogonal unit vectors. Four detection probabilities for each unit direction then single out
two spaces of directions, one at the reference state and one at the state supported on the first alternative.

Throughout this section and the next two, $x=(X,Y,Z)$ is a vector of $H=M_3(\C)^3$, the blocks are numbered from
zero, so that $X_0=X$, $X_1=Y$, $X_2=Z$, and
\begin{equation}\label{eq:sign:omega}
  \Omega(x)=\bigl(\Omega_0,\Omega_1,\Omega_2\bigr)
  =\bigl(YZ-\adj X,\ ZX-\adj Y,\ XY-\adj Z\bigr),
\end{equation}
that is, $\Omega_j=X_{j+1}X_{j-1}-\adj X_j$ with indices modulo three. By Theorem~\ref{thm:optimal}, the optimal qutrit test has detection probability
\begin{equation}\label{eq:sign:r}
  r(x)=\tfrac25\,\|\Omega(x)\|^2
\end{equation}
on every unit vector $x$. The same formula defines $r$ on all of $H$ as a real quartic form, and it equals
$\inn{x\otimes x}{\Pi_\Omega(x\otimes x)}$ for the optimal test $\Pi_\Omega$ of Theorem~\ref{thm:optimal} and every $x$. Since $\Omega$ is quadratic, its differential at $a$ is
\[
  d\Omega_a(v)=\Omega(a+v)-\Omega(a)-\Omega(v),
\]
which is complex bilinear and symmetric in $a,v$, and $\Omega(sa+tv)=s^2\Omega(a)+st\,d\Omega_a(v)+t^2\Omega(v)$.

\subsection*{One alternative alone}

Separate the first alternative in the reference state from the other two. With
\[
  p=\tfrac13(I,I,I),\quad p'=\tfrac13(-I,I,I),\quad e=\tfrac1{\sqrt3}(I,0,0),\quad y=\tfrac1{\sqrt6}(0,I,I),
\]
the state $e$ is supported on the first alternative and $y$ is the state supported equally on the other two.

\leannote{details}{\leandecl{Excess.readings_full}.}
\begin{lemma}\label{lem:readings}
The vectors $p,p',e,y$ are unit vectors, $e\perp y$, and
\[
  p=\frac{e+\sqrt2\,y}{\sqrt3},\qquad -p'=\frac{e-\sqrt2\,y}{\sqrt3}.
\]
Their detection probabilities are
\[
  r(p)=0,\qquad r(e)=\tfrac2{15},\qquad r(y)=\tfrac1{10},\qquad r(p')=\tfrac{16}{135}.
\]
\end{lemma}

\begin{proof}
The decompositions are immediate. Since $\adj(cI)=c^2I$ for $3\times3$ matrices,
\[
  \Omega(p)=0,\quad \Omega(e)=-\tfrac13(I,0,0),\quad \Omega(y)=\tfrac16(I,-I,-I),\quad
  \Omega(p')=-\tfrac29(0,I,I).
\]
With $\|I\|^2=3$ the squared norms are $0$, $1/3$, $1/4$ and $8/27$, and multiplying by $2/5$ gives the four
values.
\end{proof}

The state $e$ supported on the first alternative is detected more often than the reversal, and by Theorem~\ref{thm:plane} its
probability $2/15$ is the largest value of $r$ on unit vectors.

\subsection*{The excess}

The reversal keeps the weights $1/3$ and $2/3$ of $e$ and $y$ and changes their relative sign. For orthogonal unit
vectors $a,v$ put
\begin{equation}\label{eq:sign:Rpm}
  R_\pm=r\Bigl(\frac{a\pm\sqrt2\,v}{\sqrt3}\Bigr),
  \qquad
  \Delta(a,v)=\frac{R_++R_-}2-\frac{r(a)+4r(v)}9 .
\end{equation}
In the two-copy state of $(a\pm\sqrt2\,v)/\sqrt3$ the components $a\otimes a$ and $v\otimes v$ have the weights
$1/9$ and $4/9$. Subtracting these two diagonal contributions from the mean probability leaves the \emph{excess} $\Delta(a,v)$ at $a$ in the direction $v$. It is one ninth of the second derivative of $t\mapsto r(a+tv)$, for real $t$, at $t=0$. For $a=e$ and $v=y$, Lemma~\ref{lem:readings}
gives $R_+=0$, $R_-=16/135$ and $(r(e)+4r(y))/9=8/135$, so the original reversal has excess zero.

\leannote{stronger}{\leandecl{Excess.excess_eq}, for all $a,v\in H$.}
\begin{proposition}\label{prop:excess}
For orthogonal unit vectors $a,v$ in $H$,
\begin{equation}\label{eq:sign:excess}
  \Delta(a,v)=\frac4{45}\Bigl(\|d\Omega_a(v)\|^2+2\Rea\inn{\Omega(a)}{\Omega(v)}\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
Expanding the quadratic map gives
$\Omega\bigl((a\pm\sqrt2\,v)/\sqrt3\bigr)=\frac13\bigl(\Omega(a)+2\Omega(v)\pm\sqrt2\,d\Omega_a(v)\bigr)$. Averaging the two squared norms cancels the terms
odd in the sign, which leaves
\[
  \frac{R_++R_-}2=\frac2{45}\Bigl(\|\Omega(a)\|^2+4\|\Omega(v)\|^2+4\Rea\inn{\Omega(a)}{\Omega(v)}
     +2\|d\Omega_a(v)\|^2\Bigr).
\]
The first two terms are $(r(a)+4r(v))/9$.
\end{proof}

Neither orthogonality nor unit norm enters the identity; they make $R_\pm$ detection probabilities. The excess
is unchanged by any unitary that preserves $r$, since such a unitary preserves orthogonality and all four
probabilities. Writing $r(a+tv)=\sum_kc_kt^k$ for real $t$, one has $R_++R_-=\frac29(c_0+2c_2+4c_4)$, so
\begin{equation}\label{eq:sign:c2}
  c_2=\tfrac92\,\Delta(a,v)=2r_++2r_--r(a)-r(v),\qquad r_\pm=r\Bigl(\frac{a\pm v}{\sqrt2}\Bigr),
\end{equation}
where $r_\pm$ use equal weights and $R_\pm$ use the original weights $1/3$ and $2/3$.
More generally, with weights $\mu$ and $1-\mu$ for $0<\mu<1$, the same subtraction leaves $\mu(1-\mu)c_2$.
Thus the directions of zero excess are independent of the weights for fixed relative phase.

\subsection*{At the reference state}

At $a=p$ the product differences vanish, so the excess is a squared norm. It measures the distance to a space of
sixteen complex directions.

\leannote{stronger}{\leandecl{Excess.finrank_Tp}, \leandecl{Excess.Tp_orthogonal_p}, \leandecl{Excess.excess_p_eq_dist}, \leandecl{Excess.excess_p_eq_zero_iff}, \leandecl{Excess.readings_on_Tp}. The identities hold for every $v\perp p$, not only unit vectors.}
\begin{theorem}\label{thm:excess-zero}
Let
\[
  T_p=\{(X,Y,Z)\in H:\ X+Y+Z=0,\ \tr X=\tr Y=\tr Z=0\}.
\]
Then $T_p$ is a complex subspace of dimension $16$ orthogonal to $p$, and for every unit vector $v\perp p$
\begin{equation}\label{eq:sign:excess-zero}
  \Delta(p,v)=\frac4{45}\,\dist(v,T_p)^2 .
\end{equation}
In particular $\Delta(p,v)\ge0$, with equality exactly for $v\in T_p$, and then $R_+=R_-=4r(v)/9$.
\end{theorem}

\begin{proof}
Write $v=(X_0,X_1,X_2)$, $S=X_0+X_1+X_2$ and $t_j=\tr X_j$. The condition $v\perp p$ is $\tr S=0$, that is,
$t_0+t_1+t_2=0$. Since $\Omega(p)=0$, Proposition~\ref{prop:excess} gives $\Delta(p,v)=\frac4{45}\|d\Omega_p(v)\|^2$.
For $3\times3$ matrices multiplication by $cI+M$ and the Cayley--Hamilton theorem give $\adj(cI+M)=c^2I+c\bigl((\tr M)I-M\bigr)+\adj M$. The part of $\Omega_0$ at $p+v$ that is
linear in $v$ is therefore $\frac13(X_1+X_2)-\frac13\bigl(t_0I-X_0\bigr)$, and cyclically,
\begin{equation}\label{eq:sign:Bp}
  d\Omega_p(v)_j=\tfrac13\bigl(S-t_jI\bigr),\qquad j=0,1,2 .
\end{equation}
Because $\tr S=0$, $\|S-t_jI\|^2=\|S\|^2+3|t_j|^2$, and so
$\|d\Omega_p(v)\|^2=\frac13\bigl(\|S\|^2+\sum_j|t_j|^2\bigr)$.

To compute the distance, decompose
\[
  v=\tfrac13(S,S,S)+\tfrac13(t_0I,t_1I,t_2I)+v'',\qquad v''_j=X_j-\tfrac13S-\tfrac13t_jI .
\]
Each block of $v''$ is traceless because $\tr S=0$, and the blocks of $v''$ sum to zero because
$\sum_jt_j=0$; thus $v''\in T_p$. The first summand is orthogonal to every triple of sum zero, the second to every
triple of traceless blocks, and the two are orthogonal to each other since $\sum_jt_j=0$. Hence $v''$ is the
orthogonal projection of $v$ to $T_p$ and
$\dist(v,T_p)^2=\frac13\|S\|^2+\frac13\sum_j|t_j|^2=\|d\Omega_p(v)\|^2$, which is \eqref{eq:sign:excess-zero}.

In $T_p$ two traceless blocks are free and determine the third, which gives the dimension $2\cdot8=16$, and
$\tr S=0$ on $T_p$ gives $T_p\perp p$. For $v\in T_p$, \eqref{eq:sign:Bp} gives $d\Omega_p(v)=0$, so
$\Omega\bigl((p\pm\sqrt2\,v)/\sqrt3\bigr)=\frac23\Omega(v)$, so $R_\pm=\frac25\cdot\frac49\|\Omega(v)\|^2=\frac49r(v)$.
\end{proof}

\subsection*{At the state supported on the first alternative}

At $a=e$ the excess is again a squared distance, now to a real subspace. Let $\tau$ be the map
\[
  \tau(X,Y,Z)=(X^\dagger,Z^\dagger,Y^\dagger),
\]
which exchanges the last two blocks and takes adjoints. It is conjugate linear, preserves norms, satisfies
$\tau^2=1$ and fixes $e$. Hence it preserves $e^\perp=\{\tr X=0\}$, and $H$ is the orthogonal sum, for the real
inner product $\Rea\inn{\cdot}{\cdot}$, of the fixed space of $\tau$ and $i$ times it.

\leannote{stronger}{\leandecl{Excess.excess_max}, \leandecl{Excess.mem_Le_iff}, \leandecl{Excess.excess_e_eq_zero_iff}. The identities hold for every $v\perp e$, not only unit vectors.}
\begin{theorem}\label{thm:excess-max}
Let
\[
  L_e=\{(X,Y,Y^\dagger):\ X=X^\dagger,\ \tr X=0\},
\]
a real subspace of $e^\perp$ of dimension $26$. For every unit vector $v\perp e$
\begin{equation}\label{eq:sign:excess-max}
  \Delta(e,v)=\frac2{135}\,\|v-\tau v\|^2=\frac8{135}\,\dist_{\R}(v,L_e)^2 ,
\end{equation}
where $\dist_{\R}$ is the distance in $H$ to the real subspace $L_e$. In particular $\Delta(e,v)\ge0$, with
equality exactly for $v\in L_e$.
\end{theorem}

\begin{proof}
Write $v=(X,Y,Z)$ with $\tr X=0$. By Lemma~\ref{lem:readings}, $\Omega(e)=-\frac13(I,0,0)$. Since $\tr X=0$, the linear term of $\adj(cI+X)$ is $-cX$. With $c=1/\sqrt3$, the parts of $\Omega$ at $e+v$ linear in $v$ give
\begin{equation}\label{eq:sign:Be}
  \sqrt3\,d\Omega_e(v)=(X,Z,Y),
\end{equation}
so $\|d\Omega_e(v)\|^2=\frac13$. Since $\tr\adj X=\frac12\bigl((\tr X)^2-\tr X^2\bigr)=-\frac12\tr X^2$,
\[
  \Rea\inn{\Omega(e)}{\Omega(v)}=-\tfrac13\Rea\tr\bigl(YZ-\adj X\bigr)=-\tfrac16\Rea\tr\bigl(X^2+2YZ\bigr).
\]
Proposition~\ref{prop:excess} gives $\Delta(e,v)=\frac4{135}\bigl(1-\Rea\tr(X^2+2YZ)\bigr)$. On the other hand
$\inn{v}{\tau v}=\tr\bigl((X^\dagger)^2\bigr)+2\tr(Y^\dagger Z^\dagger)$ has real part $\Rea\tr(X^2+2YZ)$, so
$\|v-\tau v\|^2=2-2\Rea\tr(X^2+2YZ)$, which is the first equality.

The fixed space of $\tau$ in $e^\perp$ is $L_e$: $X$ Hermitian and traceless, $Z=Y^\dagger$, with $8$ real
parameters in $X$ and $18$ in $Y$. Since $\tau$ is an isometric involution preserving $e^\perp$, the nearest
point of $L_e$ to $v\perp e$ is $(v+\tau v)/2$, at distance $\frac12\|v-\tau v\|$. This gives the second equality.
\end{proof}

Changing the relative phase can change the excess. For $y=(0,I,I)/\sqrt6$, $\tau y=y$ and $\tau(iy)=-iy$, so Theorem~\ref{thm:excess-max} gives $\Delta(e,y)=0$ but $\Delta(e,iy)=8/135$.

On $L_e$ the two probabilities $R_\pm$ need not agree. Theorem~\ref{thm:maximum} shows that their difference is a constant multiple of
Cartan's isoparametric cubic. Remark~\ref{rem:converse} records that the inequality $\Delta(a,v)\ge0$ in every direction holds only
at zeros and at maximizers of $r$.

 \section{Three reference states and their Fourier modes}\label{sec:modes}

Theorem~\ref{thm:excess-zero} found, at the reference state $p$, a complex space $T_p$ of dimension sixteen on which the excess of Section~\ref{sec:sign} vanishes. The Hilbert space $M_2(\C)^4$ for four qubit blocks has complex dimension sixteen as well. Under a suitable unitary identification of these spaces, the detection probability on $T_p$ is four fifths of that for the qubit test $\Pi_{10}$, and the octonion product in that test becomes a product of traceless $3\times3$ matrices.

The notation is that of Section~\ref{sec:sign}: $x=(X_0,X_1,X_2)=(X,Y,Z)$ with indices modulo three, the product differences $\Omega_j$ of \eqref{eq:sign:omega}, and the optimal test $\Pi_\Omega$ with detection probability $r$. Put $\omega=e^{2\pi i/3}$.

\subsection*{The cyclic shift of the blocks}

The three states
\[
  p_s=\tfrac13\bigl(I,\ \omega^sI,\ \omega^{-s}I\bigr),\qquad s=0,1,2,
\]
are reference states, since the unscaled blocks $I,\omega^sI,\omega^{-s}I$ lie in $\SU(3)$ and have product $I$. The first, $p_0=p$, is the reference state of Section~\ref{sec:sign}. In $p_1$ and $p_2$ (Figure~\ref{fig:modes}) the phase advances or recedes by a third of a turn from one block to the next, so that the three amplitudes sum to zero.

\begin{figure}[t]\centering
\begin{tikzpicture}[pf]
  \newcommand\QLdial[2]{\draw[pf thin,fill=white] #1 circle[radius=0.35];
    \draw[pf ray,->,shorten >=0pt,shorten <=0pt,>={Latex[length=4.6pt,width=3.8pt]}] #1 -- ++({90+120*(#2)}:0.325);}
  \node[anchor=west] at (0,.88) {Reference state};
  \node at (5.3,.88) {$X$};
  \node at (6.9,.88) {$Y$};
  \node at (8.5,.88) {$Z$};
  \draw[pf thin] (0,.52)--(9.18,.52);
  \foreach \s/\lab in {0/{p_0=\tfrac13(I,\,I,\,I)},1/{p_1=\tfrac13(I,\,\omega I,\,\bar\omega I)},2/{p_2=\tfrac13(I,\,\bar\omega I,\,\omega I)}}{
    \begin{scope}[yshift={-\s*1.05cm}]
      \node[anchor=west] at (0,0) {$\displaystyle \lab$};
      \QLdial{(5.3,0)}{0}
      \QLdial{(6.9,0)}{\s}
      \QLdial{(8.5,0)}{2*\s}
    \end{scope}}
\end{tikzpicture}
 \par\caption{\QLcapmodes}\label{fig:modes}\end{figure}

The phases of the three states $p_s$ can multiply an arbitrary matrix instead of the identity. For $x\in M_3(\C)^3$ define its Fourier modes
\begin{equation}\label{eq:modes:fourier}
  M_s=\frac1{\sqrt3}\sum_{j=0}^2\omega^{-sj}X_j,\qquad
  X_j=\frac1{\sqrt3}\sum_{s=0}^2\omega^{sj}M_s ,
\end{equation}
and split each mode into its scalar and traceless parts,
\[
  M_s=\frac{\alpha_s}{\sqrt3}\,I+U_s,\qquad \tr U_s=0 .
\]
The modes correspond to the eigenspaces of the cyclic shift of the blocks, equivalently to the characters of the cyclic group of order three. The \emph{constant mode} $M_0$ is fixed by the shift, while the \emph{nonconstant modes} $M_1$, $M_2$ acquire the two nontrivial cube roots of unity as factors. Write $\mathfrak{sl}_3$ for the traceless complex $3\times3$ matrices. The antiunitary map $\tau(X,Y,Z)=(X^\dagger,Z^\dagger,Y^\dagger)$ is the one of Theorem~\ref{thm:excess-max}.

\leannote{details}{(a) \leandecl{Waves.pPhase_closed}, \leandecl{Waves.pPhase_orthonormal}, \leandecl{Waves.e0_eq_sum_pPhase}. (b) \leandecl{Waves.inner_eq_modes}, \leandecl{Waves.exists_modes}, \leandecl{Waves.alpha_eq_inner}. (c) \leandecl{Waves.tangent_iff}, \leandecl{Waves.tangent_iff_mem_Tp}. (d) \leandecl{Waves.mode_tauMap}.}
\begin{lemma}\label{lem:modes}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The reference states $p_0,p_1,p_2$ are orthonormal, and $e=(p_0+p_1+p_2)/\sqrt3$.
\item The map $x\mapsto(\alpha_s,U_s)_{s=0,1,2}$ is unitary from $M_3(\C)^3$ onto $\C^3\times\mathfrak{sl}_3^3$, and $\alpha_s=\inn{p_s}{x}$.
\item $T_p=\{x:\alpha_0=\alpha_1=\alpha_2=0,\ U_0=0\}$.
\item $\tau$ acts on the modes by $M_s\mapsto M_s^\dagger$.
\end{enumerate}
\end{lemma}

\begin{proof}
The change \eqref{eq:modes:fourier} is the discrete Fourier transform of order three acting on the block index, hence unitary. Since $I/\sqrt3$ has unit norm and is orthogonal to $\mathfrak{sl}_3$, $\|M_s\|^2=|\alpha_s|^2+\|U_s\|^2$, which gives the first claim of (b). The state with $\alpha_s=1$ and all other coordinates zero has blocks $X_j=\omega^{sj}I/3$, which is $p_s$; this gives $\alpha_s=\inn{p_s}{x}$ and the orthonormality in (a). Summing the three $p_s$ block by block leaves $(3I,0,0)/3$, so $(p_0+p_1+p_2)/\sqrt3=(I,0,0)/\sqrt3=e$.

For (c), $X_0+X_1+X_2=\sqrt3\,M_0$, and $\tr X_j=\alpha_0+\omega^j\alpha_1+\omega^{-j}\alpha_2$. The three traces vanish exactly when all $\alpha_s$ vanish, and then $X_0+X_1+X_2=0$ exactly when $U_0=0$. For (d), $\tau$ sends $X_j$ to $X_{-j}^\dagger$, so the new mode $s$ is $3^{-1/2}\sum_j\omega^{-sj}X_{-j}^\dagger=\bigl(3^{-1/2}\sum_k\omega^{-sk}X_k\bigr)^\dagger=M_s^\dagger$.
\end{proof}

By Lemma~\ref{lem:modes}(d), the fixed space of $\tau$, which contains the real subspace of Theorem~\ref{thm:excess-max}, is given by real $\alpha_s$ and Hermitian $U_s$ in every mode.

Elduque and Kochetov pass, for the Albert algebra, between three summands permuted cyclically by an automorphism of order three and the eigenspaces of that automorphism~\cite[\S6.4, (12) and Remark~6.5, arXiv numbering]{ElduqueKochetov2012}.
Here the three matrix summands are the eigenspaces of $\kappa(X_0,X_1,X_2)=(X_0,\omega X_1,\omega^2X_2)$.
By \eqref{eq:modes:fourier} mode $s+1$ of $\kappa x$ is mode $s$ of $x$, so $\kappa$ cycles the three mode spaces $\C p_s\oplus\mathfrak{sl}_3$ and the states $p_s$.
The shift $(X_0,X_1,X_2)\mapsto(X_1,X_2,X_0)$ instead multiplies each $M_s$ by $\omega^s$.
Section~\ref{sec:triangle} identifies the $p_s$ with the diagonal idempotents of the Albert algebra and $\kappa$ with an automorphism fixing its identity element.

\subsection*{The product differences on the two nonconstant modes}

For $M\in\mathfrak{sl}_3$ put $\nu(M)=\tfrac12\tr(M^2)$, for any matrix $M\in M_3(\C)$ let
\[
  (M)_0=M-\tfrac13\tr(M)\,I
\]
be its traceless part, and define a bilinear product on $\mathfrak{sl}_3$
\begin{equation}\label{eq:modes:star}
  U*V=e^{i\pi/6}\,(UV)_0+e^{-i\pi/6}\,(VU)_0 .
\end{equation}
The form $\nu$ is complex quadratic, not a squared norm; on Hermitian $M$ it is $\tfrac12\|M\|^2$. The phases in \eqref{eq:modes:star} are those of $1-\omega^2=\sqrt3\,e^{i\pi/6}$ and $1-\omega=\sqrt3\,e^{-i\pi/6}$.

\leannote{details}{\leandecl{Waves.omega_on_tangent}, \leandecl{Waves.rDet_on_tangent}, \leandecl{Waves.okubo_eq_exponential}.}
\begin{theorem}\label{thm:waves}
Let $x\in T_p$ and write $U=U_1$, $V=U_2$. Then for $j=0,1,2$
\begin{equation}\label{eq:modes:waves}
  \Omega_j(x)=-\frac{U*V}{\sqrt3}+\frac{\omega^{-j}\nu(U)+\omega^{j}\nu(V)}3\,I ,
\end{equation}
and hence
\begin{equation}\label{eq:modes:r}
  r(x)=\tfrac25\left(\|U*V\|^2+|\nu(U)|^2+|\nu(V)|^2\right).
\end{equation}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:modes}(c) and \eqref{eq:modes:fourier}, the blocks of $x$ are
\[
  X_j=\frac{\omega^jU+\omega^{-j}V}{\sqrt3}.
\]
Each $X_j$ is traceless. For a traceless $3\times3$ matrix $M$ the Cayley--Hamilton theorem gives $\adj M=M^2-\nu(M)I$, so
\begin{equation}\label{eq:modes:split}
  \Omega_j=\bigl(X_{j+1}X_{j-1}-X_j^2\bigr)+\nu(X_j)\,I .
\end{equation}
The products of the blocks are
\[
  \begin{gathered}
  X_{j+1}X_{j-1}=\tfrac13\bigl(\omega^{2j}U^2+\omega^2UV+\omega VU+\omega^{-2j}V^2\bigr),\\
  X_j^2=\tfrac13\bigl(\omega^{2j}U^2+UV+VU+\omega^{-2j}V^2\bigr).
  \end{gathered}
\]
The terms in $U^2$ and $V^2$ cancel in the difference, which is independent of the block index, giving
\[
  X_{j+1}X_{j-1}-X_j^2=\tfrac13\bigl[(\omega^2-1)\,UV+(\omega-1)\,VU\bigr].
\]
For the scalar term, $\nu(X_j)=\tfrac16\bigl(\omega^{2j}\tr U^2+2\tr UV+\omega^{-2j}\tr V^2\bigr)
=\tfrac13\bigl(\omega^{-j}\nu(U)+\omega^{j}\nu(V)\bigr)+\tfrac13\tr(UV)$, using $\omega^{2j}=\omega^{-j}$.

Insert both into \eqref{eq:modes:split}. The mixed part $\tfrac13\tr(UV)I$ of $\nu(X_j)I$ joins the bracket. Writing $UV$ and $VU$ as their traceless parts plus scalars, the scalars cancel, since $(\omega^2-1)+(\omega-1)+3=1+\omega+\omega^2=0$, so
\[
  \Omega_j=\tfrac13\bigl[(\omega^2-1)(UV)_0+(\omega-1)(VU)_0\bigr]
  +\frac{\omega^{-j}\nu(U)+\omega^{j}\nu(V)}3\,I .
\]
Finally $1-\omega^2=\tfrac32+\tfrac{\sqrt3}2\,i=\sqrt3\,e^{i\pi/6}$ and $1-\omega=\sqrt3\,e^{-i\pi/6}$, so the bracket is $-\sqrt3\,(U*V)$. This proves \eqref{eq:modes:waves}.

For \eqref{eq:modes:r}, the two terms of \eqref{eq:modes:waves} are orthogonal because $U*V$ is traceless, and $\|I\|^2=3$. Hence
\[
  \sum_j\|\Omega_j\|^2=\|U*V\|^2+\tfrac13\sum_j\bigl|\omega^{-j}\nu(U)+\omega^{j}\nu(V)\bigr|^2
  =\|U*V\|^2+|\nu(U)|^2+|\nu(V)|^2,
\]
since the cross terms contain the factor $\sum_j\omega^{2j}=0$. Multiply by $2/5$.
\end{proof}

Formula~\eqref{eq:modes:waves} gives the product differences on $T_p$ in block coordinates. Their Fourier modes in the sense of \eqref{eq:modes:fourier} are $-U*V$ in mode zero and $\nu(V)I/\sqrt3$ and $\nu(U)I/\sqrt3$ in modes one and two, so the constant mode contains the product and each nonconstant mode the quadratic form $\nu$ of one factor. Section~\ref{sec:triangle} shows that the product differences give the differential of one cubic (Proposition~\ref{prop:cubic}) and relates them to the Jordan adjugate of the Albert algebra.

The product \eqref{eq:modes:star} is Okubo's. Under $U\mapsto-iU$ on Hermitian $U$ it becomes Okubo's pseudo-octonion product $(x,y)\mapsto\omega xy-\omega^2yx-\tfrac{\omega-\omega^2}3\tr(xy)I$ on $\mathfrak{su}_3$, with norm $-\tfrac12\tr(x^2)$, and on all traceless complex matrices it is the product of Okubo's algebra~\cite{Okubo1978}, as presented in Elduque's survey~\cite[Example~3.4 and Remark~3.5]{Elduque2018}. In this form it is in Section~34 of the book of Knus, Merkurjev, Rost and Tignol~\cite{KMRT1998}.

\leannote{route}{\leandecl{Cubic.nu_okubo}. Lean expands the trace identity in entries instead of using Cayley--Hamilton.}
\begin{lemma}\label{lem:norm}
For all traceless $U,V\in M_3(\C)$, $\nu(U*V)=\nu(U)\,\nu(V)$.
\end{lemma}

\begin{proof}
Put $\beta=\tr(UV)=\tr(VU)$. Then $\tr\bigl((UV)_0^2\bigr)=\tr\bigl((VU)_0^2\bigr)=\tr(UVUV)-\beta^2/3$ and $\tr\bigl((UV)_0(VU)_0\bigr)=\tr(U^2V^2)-\beta^2/3$. Since $e^{i\pi/3}+e^{-i\pi/3}=1$, expanding the square of \eqref{eq:modes:star} gives
\[
  \tr\bigl((U*V)^2\bigr)=\tr(UVUV)+2\tr(U^2V^2)-\beta^2 .
\]
For a traceless $3\times3$ matrix $M$ the Cayley--Hamilton theorem reads $M^3=\nu(M)M+(\det M)I$; multiplying by $M$ and taking traces gives $\tr(M^4)=\tfrac12(\tr M^2)^2$. Put $M=U+\lambda V$ and compare the coefficients of $\lambda^2$:
\[
  4\tr(U^2V^2)+2\tr(UVUV)=\tr(U^2)\tr(V^2)+2\beta^2 .
\]
Hence $\tr\bigl((U*V)^2\bigr)=\tfrac12\tr(U^2)\tr(V^2)$, which is $\nu(U*V)=\nu(U)\nu(V)$.
\end{proof}

Lemma~\ref{lem:norm} is Okubo's multiplicativity of the pseudo-octonion norm~\cite{Okubo1978}, as presented by Elduque~\cite[Example~3.4]{Elduque2018}. For traceless Hermitian $U,V$, taking adjoints interchanges the two terms of \eqref{eq:modes:star}, so $U*V$ is Hermitian, and since $\|M\|^2=2\nu(M)$ for Hermitian $M$ the lemma gives $\|U*V\|=\|U\|\,\|V\|/\sqrt2$.

\subsection*{Octonion multiplication in both tests}

Let $H_0$ be the real space of traceless Hermitian $3\times3$ matrices, of dimension eight, with the inner product $\tr(MK)$. On $H_0$ the form $\nu$ is positive definite. Fix $h\in H_0$ with $\nu(h)=1$, for instance $h=\operatorname{diag}(1,-1,0)$, and put
\begin{equation}\label{eq:modes:RL}
  \begin{gathered}
  \mathcal R_h(U)=U*h,\qquad \mathcal L_h(V)=h*V,\\
  \xi\cdot\eta=\mathcal R_h^{-1}(\xi)*\mathcal L_h^{-1}(\eta)\qquad(U,V,\xi,\eta\in H_0).
  \end{gathered}
\end{equation}

The two tests involve a product and two quadratic forms, in \eqref{eq:modes:r} and \eqref{eq:square:r10}.
On the qutrit side $\nu(U)=\tfrac12\tr(U^2)$ for a traceless matrix. On the qubit side $\nu(a,b)=\det a+\det b$ for a pair of matrices.
Both forms are half the squared Hilbert norm on their respective real spaces $H_0$ and $\Oct$.

\leannote{route}{(a) \leandecl{Triality.right_isometric}, \leandecl{Triality.left_isometric}, \leandecl{Triality.hProduct_intertwines}, \leandecl{Triality.exists_isometric_isotope_equiv}. (b) \leandecl{Variable.isotope_spinorU}, \leandecl{Variable.isotope_spinorV}, \leandecl{Variable.tangentToSquare_terms}. (c) \leandecl{Variable.isotope_compression}. For every admissible $h,\psi$, that is, $h$ traceless Hermitian with $\nu(h)=1$ and $\psi$ as in (b). A triality isometry replaces Hurwitz's theorem.}
\begin{theorem}\label{thm:compression}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The maps $\mathcal R_h$ and $\mathcal L_h$ are isometries of $H_0$, and $(H_0,\cdot,\nu)$ is an algebra of octonions with identity element $h*h$. For all $U,V\in H_0$,
\begin{equation}\label{eq:modes:intertwine}
  U*V=\mathcal R_h(U)\cdot \mathcal L_h(V),
\end{equation}
so on traceless Hermitian modes $U_1,U_2\in H_0$ Okubo's product is octonion multiplication after the isometries $\mathcal R_h$ and $\mathcal L_h$ on the two factors and the identity on the product.
\item Let $\psi$ be an isomorphism of $(H_0,\cdot)$ onto the real octonions $\Oct\subset M_2(\C)^2$ of \eqref{eq:square:doubling}, and extend $\mathcal R_h$, $\mathcal L_h$ and $\psi$ complex linearly to $\mathfrak{sl}_3$. Let $\Phi$ send $x\in T_p$, with $U=U_1$, $V=U_2$, to the vector of four qubit blocks whose octonion coordinates in Proposition~\ref{prop:octonions} are $(u,v)=(\psi \mathcal R_h(U),\psi \mathcal L_h(V))$. Then $\Phi$ is a unitary map from $T_p$ onto $M_2(\C)^4$, and the three terms of \eqref{eq:modes:r} and \eqref{eq:square:r10} agree one by one:
\[
  \nu(u)=\nu(U),\qquad \nu(v)=\nu(V),\qquad uv=\psi(U*V).
\]
Hence $r(x)=\tfrac45\,r_{10}(\Phi x)$ for every unit $x\in T_p$.
\item The compression of the rank-27 projector $\Pi_\Omega$ to $\operatorname{Sym}^2T_p$ equals $\tfrac45(\Phi\otimes\Phi)^*\,\Pi_{10}\,(\Phi\otimes\Phi)$. Its eigenvalues are $4/5$, with multiplicity $10$, and $0$, with multiplicity $126$.
\end{enumerate}
\end{theorem}

By Lemma~\ref{lem:norm} Okubo's product has a multiplicative norm. The change of product in \eqref{eq:modes:RL} supplies an identity element, so Hurwitz's theorem identifies the result with the octonions of the qubit test.
In part (b) the octonion coordinates of $\Phi x=(A,B,C,D)$ are $u=(A,\,i\adj C)$ and $v=(B,\,-iD)$, and \eqref{eq:square:r10} reads $r_{10}(\Phi x)=\tfrac12\left(|\nu(u)|^2+|\nu(v)|^2+\|uv\|^2\right)$.

\begin{proof}
(a) Taking adjoints exchanges the two terms of \eqref{eq:modes:star}, so $H_0$ is closed under $*$. By Lemma~\ref{lem:norm}, $\nu(\mathcal R_h(U))=\nu(U)\nu(h)=\nu(U)$, and likewise for $\mathcal L_h$. Since $\nu$ is half the squared norm on $H_0$, the maps $\mathcal R_h$ and $\mathcal L_h$ are isometries, hence invertible. The product $\xi\cdot\eta$ satisfies $\nu(\xi\cdot\eta)=\nu(\mathcal R_h^{-1}\xi)\,\nu(\mathcal L_h^{-1}\eta)=\nu(\xi)\nu(\eta)$. It has identity element $h*h$, because $(h*h)\cdot\eta=\mathcal R_h^{-1}(h*h)*\mathcal L_h^{-1}(\eta)=h*\mathcal L_h^{-1}(\eta)=\eta$, and similarly $\xi\cdot(h*h)=\mathcal R_h^{-1}(\xi)*h=\xi$. This is the device of Kaplansky~\cite{Kaplansky1953}, as presented by Elduque~\cite[proof of Cor.~2.10]{Elduque2018}: twisting a composition by the inverses of the multiplications by an element of norm one produces an identity element. Thus $(H_0,\cdot,\nu)$ is a real unital composition algebra of dimension eight with positive definite norm. By Hurwitz's theorem~\cite[p.~309]{Hurwitz1898}, in the form of Theorems~1.6.2 and~1.7.1 of the book of Springer and Veldkamp~\cite{SpringerVeldkamp2000}, it is an algebra of octonions. Identity~\eqref{eq:modes:intertwine} is the definition of $\xi\cdot\eta$ at $\xi=\mathcal R_h(U)$, $\eta=\mathcal L_h(V)$.

(b) The real octonions $\Oct$ of \eqref{eq:square:doubling} form another real unital composition algebra of dimension eight with positive definite norm, and Theorem~1.7.1 of the book of Springer and Veldkamp~\cite{SpringerVeldkamp2000} gives an isomorphism $\psi$, since positive definite real quadratic forms of the same dimension are isometric. The norm of a unital composition algebra is determined by its multiplication: with the half polar form $\inn{\xi}{\eta}_\nu=\frac12\bigl(\nu(\xi+\eta)-\nu(\xi)-\nu(\eta)\bigr)$, used also in Section~\ref{sec:triangle}, every $\xi$ satisfies $\xi^2-2\inn{\xi}{1}_\nu \xi+\nu(\xi)1=0$, as in Proposition~1.2.3 of the same book, where the polar form is not halved. For $\xi$ not a multiple of $1$ this determines $\nu(\xi)$ from the product, and $\nu(\lambda1)=\lambda^2$. So $\psi$ preserves $\nu$. On both sides the squared norm is $2\nu$, so $\psi$ is a real isometry. Applying $\psi$ to \eqref{eq:modes:intertwine} gives $\psi(U*V)=\psi \mathcal R_h(U)\,\psi \mathcal L_h(V)$ for $U,V\in H_0$.

Now complexify. The traceless complex matrices are $\mathfrak{sl}_3=H_0\oplus iH_0$ and $\Oct_\C=\Oct\oplus i\,\Oct$, and in both the Hilbert inner product is the Hermitian extension of the real one (for $\Oct_\C$ because $\tr(a^\dagger b)$ is real for real quaternions $a,b$). The complex linear extensions of $\psi \mathcal R_h$, $\psi \mathcal L_h$ and $\psi$ are therefore unitary from $\mathfrak{sl}_3$ onto $\Oct_\C$. The identities $\nu(\psi \mathcal R_h(U))=\nu(U)$, $\nu(\psi \mathcal L_h(V))=\nu(V)$ and $\psi(U*V)=\psi \mathcal R_h(U)\,\psi \mathcal L_h(V)$ are polynomial, so they hold for all $U,V\in\mathfrak{sl}_3$. By Lemma~\ref{lem:modes}(b) and (c), $x\mapsto(U_1,U_2)$ is unitary from $T_p$ onto $\mathfrak{sl}_3^2$, and by Proposition~\ref{prop:octonions} the octonion coordinates for the four qubit blocks are unitary, so $\Phi$ is unitary. By \eqref{eq:square:r10} and \eqref{eq:modes:r},
\[
  r_{10}(\Phi x)=\tfrac12\bigl(|\nu(U)|^2+|\nu(V)|^2+\|\psi(U*V)\|^2\bigr)
  =\tfrac12\bigl(|\nu(U)|^2+|\nu(V)|^2+\|U*V\|^2\bigr)=\tfrac54\,r(x).
\]

(c) Let $D$ be the difference of the compression of $\Pi_\Omega$ to $\operatorname{Sym}^2T_p$ and the operator $\tfrac45(\Phi\otimes\Phi)^*\Pi_{10}(\Phi\otimes\Phi)$ on $\operatorname{Sym}^2T_p$. By (b) and homogeneity, $\inn{x\otimes x}{D(x\otimes x)}=0$ for every $x\in T_p$. In orthonormal coordinates $z_i$ of $T_p$ and the corresponding symmetric tensor basis, the coefficient of $\bar z_i\bar z_jz_kz_l$, $i\le j$, $k\le l$, in this expectation is an entry of $D$ times a nonzero normalization factor. These monomials are linearly independent, since $z,\bar z$ arise from the real and imaginary parts of the coordinates by an invertible complex linear change, so $D=0$. Since $\Phi\otimes\Phi$ is unitary from $\operatorname{Sym}^2T_p$ onto the symmetric square of the Hilbert space for four qubit blocks and $\Pi_{10}$ is a projector of rank ten there, the eigenvalue $4/5$ has multiplicity $10$ and $0$ has multiplicity $136-10=126$, where $136$ is the dimension of the symmetric square of $\C^{16}$.
\end{proof}

For $a=p$ and a unit vector $v\in T_p$, Theorem~\ref{thm:excess-zero} gives $R_\pm=4r(v)/9=16r_{10}(\Phi v)/45$. The factor $4/5$ is the ratio of the normalizations $2/5$ and $1/2$ of the two tests, each fixed by the norms of its representing vectors.

In Theorem~\ref{thm:compression}, composing $\Phi$ with a symmetry of $\Pi_{10}$ still matches $r$ with $\tfrac45r_{10}$, but need not preserve the real subspaces $H_0$ of the two modes or the octonion product. Section~\ref{sec:triangle} uses the isometries $\mathcal R_h$ and $\mathcal L_h$ to express $r$ through the differential of the Albert determinant.

 \section{The cubic on all three qutrit blocks}\label{sec:triangle}

Restoring the third mode $U_0$ and the scalars $\alpha_s$ gives the test on all twenty-seven amplitudes of the qutrit pair. The three product differences give the differential of one cubic form. That
cubic is the determinant of the Albert algebra, and the zeros and maximizers of $r$, the real directions at a
maximizer and the symmetries of the test all follow from it.

The notation is that of Sections~\ref{sec:sign} and~\ref{sec:modes}: $x=(X_0,X_1,X_2)=(X,Y,Z)$, the product differences $\Omega_j$ of \eqref{eq:sign:omega}, the Fourier modes $M_s=\alpha_sI/\sqrt3+U_s$ of
\eqref{eq:modes:fourier}, the reference states $p_s$, the antiunitary map $\tau$, the quadratic form $\nu$ and the
product $*$ of \eqref{eq:modes:star}.

\subsection*{The cubic}

Put
\begin{equation}\label{eq:triangle:N}
  N(x)=\det X+\det Y+\det Z-\tr(XYZ).
\end{equation}

\leannote{formal}{\leandecl{Model.fderiv_Ncubic_routes}, \leandecl{Model.rDet_fderiv}, \leandecl{Model.cubicDifferential_euler}.}
\begin{proposition}\label{prop:cubic}
For all $x,w\in H$,
\begin{equation}\label{eq:triangle:dN}
  dN_x(w)=-\sum_{j=0}^2\tr\bigl(\Omega_j(x)\,w_j\bigr),
\end{equation}
and hence $r(x)=\frac25\|dN_x\|^2$, where $\|dN_x\|$ is the norm of the complex linear functional $dN_x$ on the
Hilbert space $H$. In particular $3N(x)=-\sum_j\tr(\Omega_j(x)X_j)$.
\end{proposition}

\begin{proof}
By Jacobi's formula the derivative of $\det X$ in the direction $w_0$ is $\tr(\adj X\,w_0)$, and the derivative
of $\tr(XYZ)$ is $\tr(w_0YZ)=\tr(YZ\,w_0)$. Hence the derivative of $N$ in the first block is
$\tr\bigl((\adj X-YZ)w_0\bigr)=-\tr(\Omega_0w_0)$, and the other two blocks follow by cycling the blocks, under which
$N$ is invariant. Since $\tr(\Omega_jw_j)=\inn{\overline{\Omega_j}^{\,T}}{w_j}$ and transposition and complex
conjugation preserve the Frobenius norm, $\|dN_x\|=\|\Omega(x)\|$. The last identity is Euler's relation
$dN_x(x)=3N(x)$ for the cubic $N$.
\end{proof}

The zeros of $r$ are the critical points of $N$. Duff and Ferrara described the bipartite entanglement of three qutrits with a
cubic of this shape~\cite[\S3.2, (3.3)--(3.11) and Fig.~3]{DuffFerrara2007}; in their displayed convention the mixed
term has the opposite sign relative to the determinants. Baez and Pumpl\"un give $N$ itself on triples of $3\times3$ complex matrices~\cite[(10)--(12)]{BaezPumpluen2026}. Up to a scalar, $N$ is the only cubic whose first partial derivatives are combinations of the entries of $\Omega$ (Proposition~\ref{prop:A3:cubic}).

\subsection*{The determinant of the Albert algebra}

Two unitary symmetries of $N$ move the Fourier modes. The cyclic shift $\sigma(X_0,X_1,X_2)=(X_1,X_2,X_0)$
multiplies the mode $M_s$ by $\omega^s$, so the mode spaces are its eigenspaces. It permutes the three determinants
and preserves $\tr(XYZ)$ by cyclicity of the trace. The map $\kappa(X_0,X_1,X_2)=(X_0,\omega X_1,\omega^2X_2)$ sends
$(M_0,M_1,M_2)$ to $(M_2,M_0,M_1)$ by \eqref{eq:modes:fourier}, and its eigenspaces are the three matrix summands. It
preserves each determinant, since $\omega^3=1$, and multiplies $XYZ$ by $\omega^{0+1+2}=1$. For Hermitian
octonionic $3\times3$ matrices write $A\circ B=\frac12(AB+BA)$ for the Jordan product and $\Tr(A)$ for the sum of
the diagonal entries. In Theorem~\ref{thm:determinant}(b) the letters $x_0,x_1,x_2$ denote octonions, not the blocks
of $x$. Let $J=\{x\in H:\tau x=x\}$, the real
subspace of vectors with real $\alpha_s$ and Hermitian $U_s$ (Lemma~\ref{lem:modes}(d)).

\leannote{route}{(a) \leandecl{Cubic.Ncubic_fourier}. (b) \leandecl{Variable.isotope_thetaReal_literal}, \leandecl{Variable.isotope_equiv_conj}, \leandecl{Variable.isotope_thetaComplex_identification}, for every admissible $h,\psi$. Lean expands $N$ in the modes directly.}
\begin{theorem}\label{thm:determinant}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item In mode coordinates
\begin{equation}\label{eq:triangle:N-modes}
  N=\alpha_0\alpha_1\alpha_2-\sum_{s=0}^2\alpha_s\,\nu(U_s)+\tr\bigl[U_0\,(U_1*U_2)\bigr].
\end{equation}
\item Let $\mathcal R_h,\mathcal L_h$ and the octonion product $\cdot$ on the traceless Hermitian matrices $H_0$ be those of
Theorem~\ref{thm:compression}, write $\bar a=\tr\bigl(a\,(h*h)\bigr)\,h*h-a$ for octonion conjugation in
$(H_0,\cdot)$ with identity element $h*h$ (not complex conjugation of the matrix), and send $x\in J$ to the Hermitian
octonionic matrix
\begin{equation}\label{eq:triangle:Theta}
  \Theta(x)=\begin{pmatrix}
     \alpha_0&x_2&\bar x_1\\
     \bar x_2&\alpha_1&x_0\\
     x_1&\bar x_0&\alpha_2
  \end{pmatrix},\qquad x_0=\overline{U_0},\quad x_1=\mathcal R_h(U_1),\quad x_2=\mathcal L_h(U_2).
\end{equation}
Then $\Theta$ is an isometry of $J$ onto the real Albert algebra $H_3(H_0,\cdot)$, identified with $H_3(\Oct)$ by
an isomorphism $\psi$ as in Theorem~\ref{thm:compression}(b) applied to each entry, with its trace form
$\Tr(A\circ B)$, and $N(x)=\det\Theta(x)$. It sends $p_s$ to the diagonal matrix unit $E_{ss}$ and $\sqrt3\,e$
to the identity. Its complex linear extension, also written $\Theta$, is a unitary map of $H=J\oplus iJ$ onto $H_3(\Oct)\otimes\C$ that
takes $N$ to the complexified determinant.
\end{enumerate}
\end{theorem}

For (a), compute one derivative from the product differences, obtain the others from
the symmetry $\kappa$, and fix the part free of scalars from the formula of Theorem~\ref{thm:waves} on the two nonconstant modes.
For (b), $x_1$ and $x_2$ are the modes $U_1$ and $U_2$ after the isometries of Theorem~\ref{thm:compression}(a), so
$x_1x_2=U_1*U_2$ by \eqref{eq:modes:intertwine}. With the octonion conjugate $x_0=\overline{U_0}$ the last term
$\tr\bigl[U_0(U_1*U_2)\bigr]$ of \eqref{eq:triangle:N-modes} becomes $2\Rea\bigl(x_0(x_1x_2)\bigr)$, the last term of
Freudenthal's determinant formula.

\begin{proof}
(a) The vector $p_0=\frac13(I,I,I)$ is the coordinate direction of $\alpha_0$. By \eqref{eq:triangle:dN} and
$\tr\adj X=\frac12\bigl((\tr X)^2-\tr X^2\bigr)$,
\[
  \frac{\partial N}{\partial\alpha_0}=-\frac13\sum_j\tr\Omega_j
  =\frac16\Bigl(\sum_j(\tr X_j)^2-\tr(S^2)\Bigr),\qquad S=X_0+X_1+X_2 .
\]
In modes $\tr X_j=\alpha_0+\omega^j\alpha_1+\omega^{-j}\alpha_2$ and $S=\sqrt3\,M_0$, so
$\sum_j(\tr X_j)^2=3\alpha_0^2+6\alpha_1\alpha_2$ and $\tr S^2=3\alpha_0^2+6\nu(U_0)$. Hence
$\partial N/\partial\alpha_0=\alpha_1\alpha_2-\nu(U_0)$. Since $N(\kappa x)=N(x)$ and $\kappa$ cycles the
$\alpha_s$ and the $U_s$ together, $\partial N/\partial\alpha_s=\alpha_{s+1}\alpha_{s+2}-\nu(U_s)$ for each $s$.
These are the $\alpha$-derivatives of the first two terms of \eqref{eq:triangle:N-modes}, so the difference
between $N$ and those terms does not depend on the $\alpha_s$. It equals $N$ on the vectors with all
$\alpha_s=0$.

On these vectors $N$ is a cubic in $U_0,U_1,U_2$. Invariance under $\sigma$, which multiplies $U_s$ by
$\omega^s$, leaves only monomials whose mode indices sum to zero modulo three: three factors from one mode, or
one from each. On a single traceless mode, $x=(\omega^{sj}U/\sqrt3)_j$ and
$N=(3\det U-\tr U^3)/(3\sqrt3)=0$, by the Cayley--Hamilton identity $\tr U^3=3\det U$ for traceless $U$.

Only the term linear in each mode remains. At $x\in T_p$ with modes $U_1,U_2$, adding $t(U_0,U_0,U_0)/\sqrt3$ inserts the constant mode $tU_0$. The required term is therefore the coefficient of $t$, given by \eqref{eq:triangle:dN} and \eqref{eq:modes:waves} as
\[
\begin{aligned}
  -\frac1{\sqrt3}\sum_j\tr\bigl(\Omega_j(x)U_0\bigr)
  &=\tr\bigl[U_0(U_1*U_2)\bigr]
  -\frac1{3\sqrt3}\sum_j\bigl(\omega^{-j}\nu(U_1)+\omega^j\nu(U_2)\bigr)\tr U_0\\
  &=\tr\bigl[U_0(U_1*U_2)\bigr].
\end{aligned}
\]
This proves \eqref{eq:triangle:N-modes}.

(b) For a Hermitian octonionic matrix with diagonal $\xi_0,\xi_1,\xi_2$ and off-diagonal entries placed as in
\eqref{eq:triangle:Theta}, Freudenthal's determinant formula reads
$\det=\xi_0\xi_1\xi_2-\sum_s\xi_s\,n(x_s)+2\Rea\bigl(x_0(x_1x_2)\bigr)$, with $n$ the octonion norm, given by Freudenthal~\cite[\S5.2, (5.2.5)]{Freudenthal1985} and, with this placement of the entries, by Baez and Pumpl\"un~\cite[(7)--(8)]{BaezPumpluen2026}, and in Section~5.1 of the book of Springer and Veldkamp~\cite{SpringerVeldkamp2000}. By Theorem~\ref{thm:compression}(a) the octonion norm on $(H_0,\cdot)$ is $\nu$, the
maps $\mathcal R_h,\mathcal L_h$ preserve it, and so does conjugation. Thus $n(x_s)=\nu(U_s)$.

For the mixed term, octonion conjugation gives $\Rea(\bar a\cdot b)=\inn{a}{b}_\nu$ on $H_0$.
The half polar form of Theorem~\ref{thm:compression}(b) is $\inn{a}{b}_\nu=\frac12\tr(ab)$ with ordinary matrix multiplication in the trace.
Taking $a=U_0$ gives $\bar a=x_0$, and $b=x_1x_2$ is the Okubo product by \eqref{eq:modes:intertwine},
\[
  x_1x_2=\mathcal R_h(U_1)\cdot \mathcal L_h(U_2)=U_1*U_2 .
\]
Hence $2\Rea\bigl(x_0(x_1x_2)\bigr)=\tr\bigl[U_0(U_1*U_2)\bigr]$, and (a) gives $\det\Theta(x)=N(x)$ on $J$.

The squared norm of $\Theta(x)$ for the trace form is $\sum_s\alpha_s^2+2\sum_s n(x_s)=\sum_s\alpha_s^2+\sum_s\|U_s\|^2$, the
squared norm of $x$ by Lemma~\ref{lem:modes}(b); so $\Theta$ is an isometry, and it is onto by dimension. The
vector $p_s$ has $\alpha_s=1$ and all other coordinates zero, which gives $E_{ss}$, and
$\sqrt3\,e=p_0+p_1+p_2$ by Lemma~\ref{lem:modes}(a). Since $H=J\oplus iJ$ with the Hermitian extension of the
real inner product, the complex linear extension of $\Theta$ is unitary, and the two cubic polynomials $N$ and
$x\mapsto\det\Theta(x)$ agree on the real form $J$, hence everywhere.
\end{proof}

On a unit vector the detection probability of the optimal qutrit test is two fifths of the squared norm of the
differential of the Albert determinant. In the original block coordinates $X_0,X_1,X_2$, \eqref{eq:triangle:N} is the cubic norm of
the first Tits construction of $M_3(\C)$, as given by McCrimmon~\cite[\S5, Thm.~6]{McCrimmon1969}. In the mode
coordinates, up to normalization, \eqref{eq:triangle:N-modes} is the split case of the Springer construction from a
twisted composition, given by Knus, Merkurjev, Rost and Tignol in their Example~36.2(1) and
Theorem~38.6(2)~\cite{KMRT1998}, who credit Springer, and Petersson and Racine. Elduque gives the Albert product in
cyclic coordinates built from a symmetric composition~\cite[Thm.~5.15 and (5.16)]{Elduque2009}. In this complex realization the identifications
depend on the particular isometries $\mathcal R_h$, $\mathcal L_h$
and the conjugation on $x_0$. For example, multiplying all three blocks by $i$ preserves $r$ but sends the real form $J$ to $iJ$ and $N(x)$ to $-iN(x)$.

Under $\Theta$ the differential of the determinant is given by the Jordan adjugate. For $A$ in $H_3(\Oct)\otimes\C$
with diagonal $\xi_0,\xi_1,\xi_2$ and off-diagonal entries $x_0,x_1,x_2$ placed as in \eqref{eq:triangle:Theta}, let
$S(A)=\xi_0\xi_1+\xi_1\xi_2+\xi_2\xi_0-\sum_sn(x_s)$ and call $A^\#=A^2-\Tr(A)A+S(A)\unit$ the \emph{Jordan
adjugate} of $A$ (the adjoint $A^\#$ of a cubic Jordan algebra). With the complex bilinear trace form $T(A,B)=\Tr(A\circ B)$ one has $d(\det)_A(B)=T(A^\#,B)$ and
$A\circ A^\#=(\det A)\unit$, as in Section~5.1 of the book of Springer and Veldkamp~\cite{SpringerVeldkamp2000}. Both
$T(\Theta x,\Theta w)$ and $\inn{\tau x}{w}$ are complex bilinear and agree with the real inner product on $J$, so
\begin{equation}\label{eq:triangle:pairings}
  T(\Theta x,\Theta w)=\inn{\tau x}{w}=\tr\bigl(Xw_0+Zw_1+Yw_2\bigr),\qquad
  dN_x(w)=-\sum_{j=0}^2\tr\bigl(\Omega_j(x)\,w_j\bigr).
\end{equation}
Since $N$ is the determinant composed with $\Theta$, the first formula gives $dN_x(w)=T\bigl(\Theta(x)^\#,\Theta w\bigr)=\inn{\tau\,\Theta^{-1}(\Theta(x)^\#)}{w}$.
In \eqref{eq:triangle:pairings} the trace form pairs the third block with $w_1$ and the second with $w_2$. Matching the three coefficients of $w_j$ therefore gives
\[
  \Theta^{-1}\bigl(\Theta(x)^\#\bigr)=-\bigl(\Omega_0(x),\Omega_2(x),\Omega_1(x)\bigr).
\]
In the block coordinates this is the adjugate of the first Tits construction given by
McCrimmon~\cite[\S5, Thm.~6]{McCrimmon1969} and by Baez and Pumpl\"un~\cite[(10)--(15)]{BaezPumpluen2026}, whose
second and third components are crossed in this way. Since $\Theta$ is unitary and
exchanging the last two blocks preserves the Hermitian inner product, $\|dN_x\|=\|\Omega(x)\|=\|\Theta(x)^\#\|$ and
$\inn{\Omega(y)}{\Omega(x)}=\inn{\Theta(y)^\#}{\Theta(x)^\#}$ for all $x,y\in H$.

\subsection*{Symmetries and Yokota's diagonal normal form}

Call \emph{compact $E_6$} the group of unitaries of $H$ that preserve $N$. Under $\Theta$ this is Yokota's
compact group $E_6$, the complex linear maps of $H_3(\Oct)\otimes\C$ preserving the determinant and the Hermitian
inner product~\cite[\S3.1 and Thm.~3.9.2]{Yokota2009}. It contains the
maps $\sigma$, $\kappa$ and $(X,Y,Z)\mapsto(X^T,Z^T,Y^T)$. The map $\kappa$ cycles the $p_s$ and fixes $\sqrt3\,e=(I,0,0)$, so under $\Theta$ it lies in the stabilizer $F_4$ of the identity element~\cite[Thm.~3.7.1]{Yokota2009} and is an automorphism of the Albert algebra; the last map fixes
$p_0$ and interchanges $p_1$ and $p_2$. For $g\in E_6$ and $|\zeta|=1$, $N(\zeta gx)=\zeta^3N(x)$, so $dN_{\zeta gx}(\zeta gv)=\zeta^3dN_x(v)$ for all $v$
and $\|dN_{\zeta gx}\|=\|dN_x\|$. By Proposition~\ref{prop:cubic},
\begin{equation}\label{eq:triangle:invariance}
  r(\zeta gx)=r(x)\qquad(g\in E_6,\ |\zeta|=1,\ x\in H).
\end{equation}

Yokota diagonalizes the complexified Albert algebra under compact $E_6$~\cite[\S3.8, Lemma~3.8.1 and Prop.~3.8.2]{Yokota2009}.
With a common phase and a permutation of the diagonal this gives the following form.

\leannote{route}{\leandecl{Cubic.exists_ordered_fourier_diagonal}, \leandecl{Measure.quoted_a}. Proved by maximizing on an orbit and diagonalizing real elements under $F_4$.}
\begin{quoted}[Yokota's diagonal normal form]\label{thm:diagonal}
For every $x\in H$ there are $g\in E_6$, $|\zeta|=1$ and $\lambda_0\ge\lambda_1\ge\lambda_2\ge0$ with
$x=\zeta g\,(\lambda_0p_0+\lambda_1p_1+\lambda_2p_2)$.
\end{quoted}

Indeed, write the diagonal entries given by Yokota as $\lambda_se^{i\theta_s}$ with $\lambda_s\ge0$, choosing $\theta_s$
arbitrarily where $\lambda_s=0$. Let $\zeta=e^{i(\theta_0+\theta_1+\theta_2)/3}$, so that $\beta_s=e^{i\theta_s}/\zeta$
have product one, and choose $\gamma_s$ with $\gamma_s^2=\beta_s$, $|\gamma_s|=1$. The unitary that multiplies the
$(s,t)$ entry of $\Theta(x)$ by $\gamma_s\gamma_t$ multiplies each term of Freudenthal's formula, hence $\det\Theta(x)$, by $(\gamma_0\gamma_1\gamma_2)^2=1$, so it
lies in compact $E_6$ and turns $\sum_s\lambda_sp_s$ into $\zeta^{-1}\sum_s\lambda_se^{i\theta_s}p_s$. The maps $\kappa$ and
$(X,Y,Z)\mapsto(X^T,Z^T,Y^T)$ then sort the $\lambda_s$. On a diagonal vector $U_s=0$, so by
\eqref{eq:triangle:N-modes} the gradient of $N$ has the components $\lambda_1\lambda_2$, $\lambda_0\lambda_2$,
$\lambda_0\lambda_1$ in the orthonormal coordinates $\alpha_s$ and none in the $U_s$. For a unit vector
\begin{equation}\label{eq:triangle:rdiag}
  r\Bigl(\zeta g\sum_s\lambda_sp_s\Bigr)=\tfrac25\sum_{s<t}\lambda_s^2\lambda_t^2
  =\tfrac15\Bigl(1-\sum_s\lambda_s^4\Bigr).
\end{equation}
Since $\sum_s\lambda_s^4\le(\sum_s\lambda_s^2)^2=1$ with equality exactly when one $\lambda_s$ is nonzero, the
unit zeros of $r$ are the vectors $\zeta gp$. Since $\sum_s\lambda_s^4\ge\frac13$ with equality exactly when the
$\lambda_s$ are equal, the maximum of $r$ on unit vectors is $\frac15\cdot\frac23=\frac2{15}$, attained exactly at
the vectors $\zeta ge$. Kim found the extrema $0$ and $2/3$ for the orbit parameter $\alpha_4$, equal to $5r$ on unit vectors~\cite[p.~1710, (121)--(125)]{Kim1984}.

The four states of Lemma~\ref{lem:readings} are combinations $\sum_s\lambda_sp_s$ with real $\lambda_s$, for which the derivation of \eqref{eq:triangle:rdiag} also holds and gives their detection probabilities.
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}*{5}{l}@{}}
\toprule
State & Blocks & $(\lambda_0,\lambda_1,\lambda_2)$ & $(\lambda_0^2,\lambda_1^2,\lambda_2^2)$ & $r$ by \eqref{eq:triangle:rdiag}\\
\midrule
$p$ & $(I,I,I)/3$ & $(1,0,0)$ & $(1,0,0)$ & $0$\\
$e$ & $(I,0,0)/\sqrt3$ & $(1,1,1)/\sqrt3$ & $(1,1,1)/3$ & $2/15$\\
$y$ & $(0,I,I)/\sqrt6$ & $(2,-1,-1)/\sqrt6$ & $(4,1,1)/6$ & $1/10$\\
$p'$ & $(-I,I,I)/3$ & $(1,-2,-2)/3$ & $(1,4,4)/9$ & $16/135$\\
\bottomrule
\end{tabular}
\end{center}

If a unitary $\mathcal U$ satisfies $r(\mathcal Ux)=r(x)$ for all $x$, then $\mathcal U\otimes\mathcal U$ commutes with the
optimal test $\Pi_\Omega$ on $\operatorname{Sym}^2H$. Indeed the difference
$(\mathcal U\otimes\mathcal U)^*\Pi_\Omega(\mathcal U\otimes\mathcal U)-\Pi_\Omega$ has expectation zero on every $x\otimes x$,
and the comparison of the coefficients of $\bar z_i\bar z_jz_kz_l$ in the proof of Theorem~\ref{thm:compression}(c)
shows that it vanishes. This transports Theorem~\ref{thm:compression}
from $p$ to every unit zero.

\leannote{formal}{\leandecl{Compression.isotope_transport}, \leandecl{Compression.directions_map}.}
\begin{corollary}\label{cor:compression-everywhere}
Let $c$ be a unit zero of $r$, write $c=\zeta gp$ with $g\in E_6$ and $|\zeta|=1$, and put $T_c=\zeta g\,T_p$
and $\Phi_c=\Phi\,(\zeta g)^{-1}$ on $T_c$, with $\Phi$ as in Theorem~\ref{thm:compression}. Then $T_c$ is the
set of $v\perp c$ with $v=0$ or $\Delta(c,v/\|v\|)=0$, and the compression of $\Pi_\Omega$ to $\operatorname{Sym}^2T_c$
equals $\frac45(\Phi_c\otimes\Phi_c)^*\,\Pi_{10}\,(\Phi_c\otimes\Phi_c)$, with eigenvalues $4/5$ of multiplicity
$10$ and $0$ of multiplicity $126$.
\end{corollary}

\begin{proof}
The unitary $\mathcal U=\zeta g$ preserves orthogonality and, by \eqref{eq:triangle:invariance}, preserves $r$,
hence the four probabilities in \eqref{eq:sign:Rpm} and the excess, so $\Delta(c,\mathcal Uv)=\Delta(p,v)$. Theorem~\ref{thm:excess-zero}
then describes $T_c$, which shows that $T_c$ does not depend on the choice of $g$ and $\zeta$. Since $\mathcal U\otimes\mathcal U$
commutes with $\Pi_\Omega$ and maps $\operatorname{Sym}^2T_p$ onto $\operatorname{Sym}^2T_c$, the compression at $c$ is
the conjugate of the compression at $p$ by $\mathcal U\otimes\mathcal U$, and Theorem~\ref{thm:compression}(c) gives the formula.
\end{proof}

Since $\Theta(p)=E_{00}$, the diagonal idempotent called $E_1$ by Yokota, his Lemma~3.10.1 and
Theorems~3.10.4--3.10.5~\cite{Yokota2009} identify the stabilizer of the vector $p$ in compact $E_6$ with $\Spin(10)$.
A unitary that fixes $p$ and preserves $r$, such as an element of $\Spin(10)$, preserves orthogonality to $p$ and the
excess at $p$, so by Theorem~\ref{thm:excess-zero} it preserves $T_p$ and its orthogonal complement $V_p$ in $p^\perp$,
the ten coordinates $\alpha_1,\alpha_2,U_0$. If $gp=\zeta p$, then $\bar\zeta g$ is such a unitary, so $g$ preserves
them too. The stabilizer of the ray of $p$ in compact $E_6$ is the centralizer $(\Spin(10)\times U(1))/\mu_4$ given by
Yokota~\cite[Thm.~3.10.7]{Yokota2009}, whose circle has weights $4$, $1$, $-2$ on $\C p$, $T_p$,
$V_p$~\cite[proof of Lemma~3.10.6]{Yokota2009}. The twenty-seven coordinates thus split as $1+16+10$: the
line of $p$, the tangent space $T_p$ and $V_p$.

In the matrix \eqref{eq:triangle:Theta} the line of $p$, $T_p$ and $V_p$ have the following entries.
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}*{3}{l}r@{}}
\toprule
& Entries & Coordinates & Complex dimension\\
\midrule
Line of $p$ & the entry $\alpha_0$ & $\alpha_0$ & $1$\\
$T_p$ & the rest of the first row and column & $U_1,U_2$ & $16$\\
$V_p$ & the remaining entries $\alpha_1,\alpha_2,x_0,\bar x_0$ & $\alpha_1,\alpha_2,U_0$ & $10$\\
\bottomrule
\end{tabular}
\end{center}

The quadratic map of Theorem~\ref{thm:plane}(b) below is the map
from $T_p$ to $V_p$ that sends the vector with modes $U_1,U_2$ to the vector with coordinates
$(\alpha_1,\alpha_2,U_0)=(\nu(U_2),\nu(U_1),U_1*U_2)$. Under $\Phi$ its ten components become, up to the isomorphism $\psi$, the ten quadratic forms for four qubit blocks, the two quadratic forms $\nu(u),\nu(v)$
and the product of the octonion coordinates, by Theorem~\ref{thm:compression}(b); they are linearly independent, so
the values of the map span $V_p$. In the table of Landsberg and Manivel for the complex Cayley
plane~\cite[\S3.3]{LandsbergManivel2003}, the tangent space, here $T_p$, is a half-spin representation of
$\Spin(10)$, and the second normal space, here $V_p$, is its vector representation. By Theorem~\ref{thm:waves}, $r$
on $T_p$ is two fifths of the squared norm of the quadratic map, and Theorem~\ref{thm:compression} and Corollary~\ref{cor:compression-everywhere} compare it with
$r_{10}$ through the same ten components, with the factor $4/5$.

The frame changes for three qutrit blocks preserve their determinants and conjugate $XYZ$, so they preserve $N$.
They act through the image of $\SU(3)^3$, the quotient $\SU(3)^3/\mu_3$ by the scalars $(\zeta I,\zeta I,\zeta I)$ with
$\zeta^3=1$, which is a subgroup of compact $E_6$. This action of $\SU(3)^3$ by frame changes is the restriction to the special unitary groups of the action of $\mathrm{SL}_3(\C)^3$ given by Baez and Pumpl\"un~\cite[Prop.~12]{BaezPumpluen2026}, with their blocks $A_0,A_1,A_2$ equal to $X_0,X_1,X_2$ and their $(g,h,k)$ equal to the frames acting on the left of $X_0$, $X_1$ and $X_2$. The same subgroup acts on the three qutrits of Duff and
Ferrara~\cite[\S3.2, (3.3)--(3.11)]{DuffFerrara2007} and in the trinification models proposed by De R\'ujula, Georgi and Glashow~\cite{Glashow1984}, in the form of Babu, Bajc and
Susi\v{c}~\cite[\S2.1, (A.17), (A.23)]{BabuBajcSusic2023}, whose cubic (A.23) becomes \eqref{eq:triangle:N} when their matrices $L$, $M$ and $N$ are replaced by $-X$, $Y$ and $-Z$, and
who add the cyclic permutation of the three factors~\cite[App.~B, (B.5)--(B.9)]{BabuBajcSusic2023}. The frame changes
for four qubit blocks act through $\SU(2)^4/\{\pm(I,I,I,I)\}$. They multiply $P$ and $R$ on both sides by special unitary
matrices and fix $\rho_1$ and $\rho_2$, so they preserve $r_{10}$.

Yokota's diagonal normal form also gives a converse to Theorems~\ref{thm:excess-zero} and~\ref{thm:excess-max}.
Recall from \eqref{eq:sign:c2} that $\Delta(a,v)$ is $2/9$ of the coefficient of $t^2$ in $r(a+tv)$ for real $t$.

\leannote{part}{\leandecl{Excess.excess_nonnegative_all_iff} proves the first sentence and its converse.}
\begin{remark}\label{rem:converse}
If $a$ is a unit vector with $\Delta(a,v)\ge0$ for every unit $v\perp a$, then $a$ is a zero or a maximizer of
$r$. By \eqref{eq:triangle:invariance} the excess is invariant under $\zeta g$, so one may take
$a=\sum_s\lambda_sp_s$ with $\lambda_0\ge\lambda_1\ge\lambda_2\ge0$.
The traceless Hermitian matrix $h$ of Theorem~\ref{thm:compression} has $\|h\|^2=2\nu(h)=2$.
Thus taking $U_2=h/\sqrt2$ and all other mode coordinates zero gives a unit vector $v\perp a$.
Since $\mathcal L_h(h)=h*h$ is the octonion identity, $\Theta(v)$ is the real off-diagonal direction $(E_{01}+E_{10})/\sqrt2$.
By \eqref{eq:triangle:N-modes}, at $a+tv$ the gradient of $N$
has the components $\lambda_1\lambda_2$, $\lambda_0\lambda_2$, $\lambda_0\lambda_1-t^2/2$ in the $\alpha_s$ and
norm $\lambda_2|t|$ in $U_2$ for real $t$, so the coefficient of $t^2$ in $r(a+tv)$ is $\frac25(\lambda_2^2-\lambda_0\lambda_1)$.
By \eqref{eq:sign:c2},
\[
  \Delta(a,v)=\tfrac4{45}\bigl(\lambda_2^2-\lambda_0\lambda_1\bigr),
\]
which is negative unless $\lambda_1=0$, when $a=p_0$, or $\lambda_0=\lambda_1=\lambda_2$, when $a=e$. The excess
therefore picks out the two extremes of $r$ without being told the value of the maximum.
\end{remark}

\subsection*{The zeros and the maximum}

\leannote{formal}{(a) \leandecl{Model.rDet_eq_zero_iff_fderiv}, \leandecl{Model.rDet_eq_zero_iff_albertAdjoint}, \leandecl{Cubic.isCoherent_iff_orbit_pPhase}. (b) \leandecl{Cubic.rDet_eq_zero_iff_fourier}, \leandecl{Cubic.existsUnique_chart_zero}, \leandecl{Geometry.affineChart_line_deriv}. (c) \leandecl{Measure.Null.rDet_le}, \leandecl{Measure.Null.rDet_eq_iff_orbit_e0}. The complex Cayley plane is taken as the set of rank-one rays.}
\begin{theorem}\label{thm:plane}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item A nonzero $x\in H$ has $r(x)=0$ if and only if $dN_x=0$, if and only if $\Theta(x)$ has rank one, that is,
$\Theta(x)^\#=0$. The rays of these vectors are the rays of $\zeta gp$, $g\in E_6$, $|\zeta|=1$, and they form the
complex Cayley plane in the projective space of $H$.
\item A ray with $\alpha_0\neq0$ consists of zeros of $r$ if and only if its representative with $\alpha_0=1$
satisfies
\begin{equation}\label{eq:triangle:graph}
  \alpha_1=\nu(U_2),\qquad \alpha_2=\nu(U_1),\qquad U_0=U_1*U_2 .
\end{equation}
Thus near $p$ the zero rays form a graph over $T_p$, with the sixteen coordinates of $U_1,U_2$ free, and in the
affine chart $\alpha_0=1$ the tangent space of the zero locus at $p$ is $T_p$.
\item The maximum of $r$ on unit vectors is $2/15$, attained exactly on the vectors $\zeta ge$.
\end{enumerate}
\end{theorem}

Parts (a) and (c) follow from Yokota's diagonal normal form and the relation between $dN$ and the
Jordan adjugate. For (b), complete the square in the mode formula \eqref{eq:triangle:N-modes} for $N$.

\begin{proof}
(a) The first equivalence is Proposition~\ref{prop:cubic}, the second is the relation between $dN$ and the
Jordan adjugate stated after Theorem~\ref{thm:determinant}.
In the diagonal form of \eqref{eq:triangle:rdiag}, a unit vector has $r=0$ exactly when only one $\lambda_s$ is nonzero, giving the orbit of $p$ under compact $E_6$ and phases.
Rank one here is not matrix rank one of the blocks, whose rank at $p$ is three. The rays of the nonzero elements of rank one in the complexified Albert algebra form
the complex Cayley plane $E_6(\C)/P_1$, in the node convention of Landsberg and Manivel, a homogeneous projective variety of dimension sixteen and one of Zak's Severi varieties~\cite{Zak1985}, as described by Landsberg and Manivel~\cite[\S\S3.1 and 6.2]{LandsbergManivel2003}.

(b) With $\alpha_0=1$, completing the square in \eqref{eq:triangle:N-modes} gives
\begin{equation}\label{eq:triangle:square}
  N=\bigl(\alpha_1-\nu(U_2)\bigr)\bigl(\alpha_2-\nu(U_1)\bigr)-\nu\bigl(U_0-U_1*U_2\bigr),
\end{equation}
using $\nu(A-B)=\nu(A)-\tr(AB)+\nu(B)$. The terms of degree four cancel because $\nu(U_1*U_2)=\nu(U_1)\nu(U_2)$ by Lemma~\ref{lem:norm}. If the ray is
a zero, every partial derivative of $N$ vanishes, in particular those in $\alpha_1$, $\alpha_2$ and $U_0$, which
are $\alpha_2-\nu(U_1)$, $\alpha_1-\nu(U_2)$ and $W\mapsto-\tr\bigl((U_0-U_1*U_2)W\bigr)$ on traceless $W$; their
vanishing is \eqref{eq:triangle:graph}. Conversely, under \eqref{eq:triangle:graph} both factors in the product and the argument of the quadratic form $\nu$ in
\eqref{eq:triangle:square} vanish. Thus $N$ and all its first derivatives in the chart vanish.
The chart holds $\alpha_0=1$ fixed, so one derivative remains. Euler's relation $\sum(\text{coordinate})\cdot(\text{partial derivative})=3N$ gives
$\partial N/\partial\alpha_0=0$. At $p$ we have $U_1=U_2=0$, so the quadratic right sides of \eqref{eq:triangle:graph} have zero differential.
Thus $\delta\alpha_1=\delta\alpha_2=0$ and $\delta U_0=0$. Together with $\delta\alpha_0=0$ in this chart, these equations give precisely the tangent directions $T_p$ by Lemma~\ref{lem:modes}(c).

(c) By \eqref{eq:triangle:rdiag}, maximizing $r$ amounts to minimizing $\sum_s\lambda_s^4$ at $\sum_s\lambda_s^2=1$. Its minimum $1/3$ requires all three $\lambda_s=1/\sqrt3$, giving $e$ up to the same symmetries.
\end{proof}

Lichtenstein~\cite[pp.~605--606, (1)]{Lichtenstein1982} gives quadratic equations for the orbit of a highest weight line and cites the complex Cayley plane in the $27$-dimensional representation of $E_6$ as an example. Oszmaniec and Ku\'s~\cite[\S3, (5)]{OszmaniecKus2012} express the criterion by a projector. For this $27$-dimensional representation of highest weight $\lambda$, the ray of $x\ne0$ belongs to this orbit exactly when the projection onto the summand of highest weight $2\lambda$ fixes $x\otimes x$.

In the coordinates of Theorem~\ref{thm:compression} the right sides of \eqref{eq:triangle:graph}, two quadratic forms and an
octonion product, are the ten quadratic forms for four qubit blocks in Section~\ref{sec:square}. Roos~\cite[\S2.5, Props.~2.15 and~3.10]{Roos2008} writes this chart in octonion coordinates as $[e_1+x-e_1\times x^\#]$. For $x=\Theta(t)$ with $t\in T_p$, his quartic $(x^\#\mid x^\#)$ is $2r_{10}(\Phi t)$.

These quadrics, up to a conjugation on one factor, appear after Proposition~3.4 of Landsberg and
Manivel~\cite[\S3.3]{LandsbergManivel2003} and in Krasnov's work~\cite[\S4.3, (101)--(103)]{Krasnov2022}. Corradetti, Marrani and
Zucconi~\cite[(4.1)--(4.2), (4.7)]{CorradettiMarraniZucconi2022} give an affine chart of the real Okubic projective plane as the graph of a quadratic map with Okubo's product.

By Proposition~\ref{prop:A3:closure}(a), scalar multiples of triples $(X,Y,(XY)^{-1})$ with $X,Y\in\mathrm{SL}_3(\C)$ are dense in the zeros of $r$. When $X,Y$ are unitary the triple is a reference tuple.

On the real form $J$ the same quadratic map describes the compact Cayley plane near $p$, and the qubit test $\Pi_{10}$ gives its curvature.
The \emph{compact Cayley plane} (the real Cayley plane) is the set of rays of the idempotents of trace one in the real Albert algebra. It
is the octonionic projective plane, written $\Oct P^2$ in Baez's survey~\cite[\S\S3.4, 4.2]{Baez2002}. Borel identified it with the homogeneous space $F_4/\Spin(9)$~\cite[Thm.~1]{Borel1950}. Yokota~\cite[\S2.8]{Yokota2009} and Baez~\cite[Week~163, p.~90]{BaezFindsIV} take the trace-one idempotents themselves as points, one on each ray. ``Compact'' refers to
the compact real form $F_4$. The complex Cayley plane of Theorem~\ref{thm:plane}(a) is itself a compact variety.

\leannote{part}{\leandecl{Geometry.traceOneChart_existsUnique_iff}, \leandecl{Geometry.intrinsicCurvatureHalfTrace_eq_gauss}, \leandecl{Geometry.gaussCurvatureHalfTrace_eq_isotope_square}, \leandecl{Compression.isotope_curvature_transport}, \leandecl{Geometry.gaussCurvatureHalfTrace_attains_endpoints}. Curvature is the normal-coordinate expression in the metric equal to half the trace form.}
\begin{remark}\label{rem:curvature}
By Theorem~\ref{thm:determinant} the real form $J$ is the real Albert algebra with its trace form, and $p$ is an
idempotent of trace one. Let $v_1,v_2\in T_p\cap J$ be tangent vectors of the compact Cayley plane at $p$,
orthonormal for the trace form, and give the plane the metric $\mathsf g$ equal to half the trace form. Then the
sectional curvature of the plane spanned by $v_1$ and $v_2$ is
\[
  K_{\mathsf g}(v_1\wedge v_2)=4-30\,r(z)=4-24\,r_{10}(\Phi z),\qquad z=\tfrac1{\sqrt2}(v_1+iv_2),
\]
with $\Phi$ as in Theorem~\ref{thm:compression}. The global bound $r\le2/15$ gives only $r_{10}(\Phi z)\le1/6$. On Bryant's orbit representatives \eqref{eq:prep:bryant} for unit vectors, $r_{10}=\cos^2(2\theta)/8$. Thus the curvature is largest, $4$, when $r_{10}(\Phi z)=0$ and smallest, $1$, when $r_{10}(\Phi z)=1/8$. The automorphisms of $J$ act transitively on the compact Cayley plane, since they diagonalize every real element, a diagonal idempotent of trace one is a diagonal matrix unit, and they permute the diagonal matrix units~\cite[Prop.~2.8.2]{Yokota2009}. By transport the curvature formula holds at every point of the compact Cayley
plane.

In the rest of this remark $J$ is identified with the real Albert algebra by $\Theta$, so that $\Tr$ and the
Jordan adjugate apply to elements of $J$. For a tangent vector $w\in T_p\cap J$, with Hermitian $U_1,U_2$, let $Q(w)$ be the vector with
$(\alpha_1,\alpha_2,U_0)=\bigl(\nu(U_2),\nu(U_1),U_1*U_2\bigr)$ and all other coordinates zero. By
Theorem~\ref{thm:plane}(b) the real zero rays near $p$ are the rays of $p+w+Q(w)$, which lies in $J$ and has
trace $1+\frac12\|w\|^2$. A nonzero $A$ in $J$ with $A^\#=0$ is $\Tr(A)$ times an idempotent of trace
one: an automorphism diagonalizes $\Theta(A)$ and preserves the Jordan adjugate, and a real diagonal matrix with zero
Jordan adjugate has at most one nonzero entry. By Theorem~\ref{thm:plane}(a) this applies to $p+w+Q(w)$, and conversely every
idempotent of trace one near $p$ has zero Jordan adjugate and real $\alpha_0\ne0$, so near $p$ the idempotents of
trace one are the image of
\[
  f(w)=\frac{p+w+Q(w)}{1+\frac12\|w\|^2}=p+w+Q(w)-\tfrac12\|w\|^2p+O(\|w\|^3).
\]

Put $\varphi=2Q$ and let $\varphi(v_1,v_2)$ be its symmetric polarization, $\varphi(v_1+v_2)=\varphi(v_1)+2\varphi(v_1,v_2)+\varphi(v_2)$. The second derivatives of $f$
at $0$ are normal to $T_p$, since $Q(w)$ and $p$ have no coordinates in $U_1,U_2$, so the second fundamental form
is $\mathrm{II}(v_1,v_1)=\varphi(v_1)-p$, $\mathrm{II}(v_2,v_2)=\varphi(v_2)-p$ and $\mathrm{II}(v_1,v_2)=\varphi(v_1,v_2)$. The quadratic map satisfies
$\|\varphi(w)\|=\|w\|^2$, since by Lemma~\ref{lem:norm} $\|U_1*U_2\|^2=2\nu(U_1)\nu(U_2)$, so
$\|Q(w)\|^2=(\nu(U_1)+\nu(U_2))^2=\frac14\|w\|^4$. Put $\gamma=\inn{\varphi(v_1)}{\varphi(v_2)}$. The coefficient of $t^2$ in
$\|\varphi(v_1+tv_2)\|^2=(1+t^2)^2$ gives $\|\varphi(v_1,v_2)\|^2=\frac12(1-\gamma)$, and the Gauss equation, as in the book of Kobayashi and Nomizu~\cite{KobayashiNomizu1969}, gives, for the trace form,
\[
  K=\inn{\mathrm{II}(v_1,v_1)}{\mathrm{II}(v_2,v_2)}-\|\mathrm{II}(v_1,v_2)\|^2=(1+\gamma)-\tfrac12(1-\gamma),
\]
so $K_{\mathsf g}=2K=1+3\gamma$. Extending the polarization complex bilinearly gives
$\varphi(z)=\frac12\bigl(\varphi(v_1)-\varphi(v_2)\bigr)+i\varphi(v_1,v_2)$, so $\|\varphi(z)\|^2=\frac14(2-2\gamma)+\frac12(1-\gamma)=1-\gamma$, while
\eqref{eq:modes:r} gives $\|\varphi(z)\|^2=4\bigl(\|U_1*U_2\|^2+|\nu(U_1)|^2+|\nu(U_2)|^2\bigr)=10\,r(z)$. Hence
$\gamma=1-10\,r(z)$ and $K_{\mathsf g}=4-30\,r(z)$, which is $4-24\,r_{10}(\Phi z)$ by Theorem~\ref{thm:compression}.

For the range, let $U_1,U_2$ be the modes of $v_1$ and $U_1',U_2'$ those of $v_2$, all Hermitian, so that
$\varphi(v_1)=\bigl(\|U_2\|^2,\|U_1\|^2,2U_1*U_2\bigr)$ in the coordinates $(\alpha_1,\alpha_2,U_0)$. Since
$\|U_1*U_2\|=\|U_1\|\,\|U_2\|/\sqrt2$ on Hermitian matrices, the Cauchy--Schwarz inequality gives
$\gamma\ge\bigl(\|U_1\|\,\|U_1'\|-\|U_2\|\,\|U_2'\|\bigr)^2\ge0$, and $\gamma\le1$ since $\varphi(v_1)$ and $\varphi(v_2)$ are unit
vectors. So $1\le K_{\mathsf g}\le4$, with $4$ for $v_1,v_2$ in one mode and $1$ for one vector in each mode.

The embedding of the compact Cayley plane by its idempotents of trace one is due to Tai~\cite{Tai1968}, as presented
by Sakamoto~\cite[introduction and \S2]{Sakamoto1977}, who computes its second fundamental
form~\cite[\S2, Lemmas~2.10--2.11 and (2.10)]{Sakamoto1977}. Batista and Mendes use the corresponding spherical
normalization~\cite[\S2.4, (11)--(12)]{BatistaMendes2026}. The form $\mathrm{II}$ above is the Euclidean second
fundamental form of the trace-one embedding in the real Albert algebra, with the radial term $-p$, and differs from
the projective second fundamental form of the affine chart $\alpha_0=1$ in Theorem~\ref{thm:plane}(b).
\end{remark}

\subsection*{The real directions at a maximizer}

Let $a$ be a unit maximizer of $r$. Let $L_a$ be the set of $v\perp a$ with $v=0$ or $\Delta(a,v/\|v\|)=0$; its elements are the \emph{real directions} at $a$. For
unit $v\in L_a$, recall $R_\pm=r\bigl((a\pm\sqrt2\,v)/\sqrt3\bigr)$ from \eqref{eq:sign:Rpm} and put
\begin{equation}\label{eq:triangle:F}
  F_a(v)=\tfrac{135}{16}\,(R_--R_+).
\end{equation}
For each unit $v\perp a$, four detection probabilities, $r(a)$, $r(v)$ and $R_\pm$, decide whether $v$ lies in $L_a$ and, if so, give $F_a(v)$. By Theorem~\ref{thm:plane}(c),
$a=\zeta ge$ for some $g\in E_6$ and $|\zeta|=1$, and since $\mathcal U=\zeta g$ preserves the excess and the
probabilities, $L_a=\mathcal U\,L_e$ with $L_e$ as in Theorem~\ref{thm:excess-max}, a real space of dimension $26$, and
$F_a(\mathcal Uv_0)=F_e(v_0)$ for unit $v_0\in L_e$. Extend $F_a$ to $L_a$ by homogeneity of degree three; part~(b) below shows that the extension is a cubic polynomial.
Put $\unit_a=\sqrt3\,a$.

\leannote{route}{(a) \leandecl{Maximum.readings}. (b) \leandecl{Variable.isotope_contrast_trace_cube}, \leandecl{Maximum.contrast_range}. (c) \leandecl{Maximum.product_unique}, \leandecl{Variable.albert_isomorphism}, \leandecl{Variable.toAlbert_phase}. Cartan's cubic is taken as $\sqrt6\,\Tr(x^3)$. Lean obtains both probabilities from the formula for $r(\cos\theta\,a+\sin\theta\,v)$.}
\begin{theorem}\label{thm:maximum}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For every unit $v\in L_a$, $R_++R_-=16/135$, so $R_\pm=\frac8{135}\bigl(1\mp F_a(v)\bigr)$.
\item If $v=\mathcal Uv_0$ with $\mathcal U=\zeta g$ as above and $v_0\in L_e$ a unit vector, then
$F_a(v)=\sqrt6\,\Tr\bigl(\Theta(v_0)^3\bigr)$. Thus $F_a$ is Cartan's isoparametric cubic on the traceless
part of the real Albert algebra, with values in $[-1,1]$ on unit vectors.
\item Let $C_a$ be the real symmetric trilinear form on $L_a$ obtained by polarizing $F_a/\sqrt6$, so that
$C_a(v,v,v)=F_a(v)/\sqrt6$. On $A_a=\R\unit_a\oplus L_a$ define a real bilinear product with identity element $\unit_a$ by letting,
for $x,y\in L_a$, $x\circ y$ be the element of $A_a$ with
\[
  \Rea\inn{\unit_a}{x\circ y}=\Rea\inn{x}{y},\qquad \Rea\inn{z}{x\circ y}=C_a(x,y,z)\quad(z\in L_a).
\]
Then $\Theta\,\mathcal U^{-1}$ is an isomorphism of $A_a$ onto the Albert algebra $H_3(\Oct)$.
\end{enumerate}
\end{theorem}

The cube and the trace in (b) are taken in the coordinates at $e$, after transporting $a$ and $v$ together; in the
original coordinates at a maximizer with a phase they would acquire a spurious power of $\zeta$ as a factor.

Yokota's diagonal normal form under $F_4$ fixes the sum $R_++R_-$, while the difference $R_+-R_-$
is a multiple of the pairing $\inn{d\Omega_e(v)}{\Omega(v)}$, which on $L_e$ equals $-\sqrt3\,N(v)$ by Euler's relation.

\begin{proof}
It suffices to take $a=e$ and $v=v_0$, since all quantities are transported by $\mathcal U$. Let $v\in L_e$ be a unit vector,
so $v\in J$ and $\Tr\Theta(v)=\sqrt3\inn{e}{v}=0$. The automorphism group $F_4$ of $H_3(\Oct)$ diagonalizes every
real element, preserves the determinant and the trace form, and fixes the identity~\cite[Prop.~2.8.2 and Thm.~3.7.1]{Yokota2009}; under $\Theta$ it acts by elements
of $E_6$ fixing $e$ and preserving $J$. Hence $\Theta(v)$ may be taken diagonal, with real entries
$\lambda_0,\lambda_1,\lambda_2$ of sum $0$ and squares summing to $1$.
Then $\sum_{s<t}\lambda_s\lambda_t=-\frac12$. On squaring, the cross terms sum to $2\lambda_0\lambda_1\lambda_2\sum_s\lambda_s=0$, so
$\sum_{s<t}\lambda_s^2\lambda_t^2=\frac14$ and $\sum_s\lambda_s^4=\frac12$.
Thus \eqref{eq:triangle:rdiag}, whose derivation holds for any real $\lambda_s$, gives $r(v)=\frac15(1-\frac12)=\frac1{10}$. Since $\Delta(e,v)=0$,
$\frac12(R_++R_-)=\frac19\bigl(\frac2{15}+\frac4{10}\bigr)=\frac8{135}$.

For the difference, $\Omega\bigl((e\pm\sqrt2\,v)/\sqrt3\bigr)=\frac13\bigl(\Omega(e)+2\Omega(v)\pm\sqrt2\,d\Omega_e(v)\bigr)$,
so
\[
  R_+-R_-=\tfrac{8\sqrt2}{45}\,\Rea\inn{\Omega(e)+2\Omega(v)}{d\Omega_e(v)}.
\]
By \eqref{eq:sign:Be}, $\sqrt3\,d\Omega_e(v)=(X,Z,Y)$, which on $L_e$ equals $(X^\dagger,Y^\dagger,Z^\dagger)$. Hence
$\inn{\Omega(e)}{d\Omega_e(v)}=-\frac1{3\sqrt3}\tr X=0$.
With $d\Omega_e(v)$ in the first slot, the inner product takes the adjoint again in each block, leaving $X_j/\sqrt3$.
Since $3N(v)=-\sum_j\tr(\Omega_j(v)X_j)$ by Proposition~\ref{prop:cubic},
\[
  \inn{d\Omega_e(v)}{\Omega(v)}=\tfrac1{\sqrt3}\sum_j\tr\bigl(X_j\Omega_j(v)\bigr)=-\sqrt3\,N(v),
\]
which is real because $N(v)=\det\Theta(v)$. Therefore
\begin{equation}\label{eq:triangle:difference}
  F_e(v)=\tfrac{135}{16}(R_--R_+)=3\sqrt6\,N(v)=3\sqrt6\,\lambda_0\lambda_1\lambda_2=\sqrt6\sum_s\lambda_s^3
  =\sqrt6\,\Tr\bigl(\Theta(v)^3\bigr),
\end{equation}
using $\sum_s\lambda_s^3=3\lambda_0\lambda_1\lambda_2$ when $\sum_s\lambda_s=0$. This proves (a) and the formula in
(b).

Projecting $3\sqrt6\,\Theta(v)^2$ onto the traceless subspace subtracts its scalar part.
At a unit vector the gradient of $F_e$ within that space is therefore $3\sqrt6\bigl(\Theta(v)^2-\frac13\unit\bigr)$, of
squared norm $54\sum_s(\lambda_s^2-\frac13)^2=9$, in agreement with Cartan's gradient equation at radius one~\cite[p.~336, $(1')$]{Cartan1939}.

The identification with Cartan's cubic holds coefficient by coefficient. In trace-orthonormal coordinates with diagonal $(2t_1,-t_1-\sqrt3\,t_2,-t_1+\sqrt3\,t_2)/\sqrt6$ and off-diagonal
entries $(x_0,x_1,x_2)=(o_3,o_1,o_2)/\sqrt2$ in \eqref{eq:triangle:Theta}, with real $t_1,t_2$ and octonions
$o_1,o_2,o_3$, Freudenthal's determinant formula turns $3\sqrt6\det$ into
\[
  t_1^3-3t_1t_2^2+\tfrac32t_1\bigl(n(o_1)+n(o_2)-2n(o_3)\bigr)+\tfrac{3\sqrt3}2t_2\bigl(n(o_1)-n(o_2)\bigr)
  +3\sqrt3\,\Rea(o_1o_2o_3),
\]
the cubic of
Cartan~\cite[p.~341, (16)--(17)]{Cartan1939}, as restated by Cecil and Ryan~\cite[(20)]{CecilRyan2026}. Since $R_\pm\ge0$, $|F_e|\le1$, and
$\pm\operatorname{diag}(2,-1,-1)/\sqrt6$ gives $\pm1$.

For (c), the trace form of the Albert algebra is associative, so $\Tr\bigl((x\circ y)\circ z\bigr)$ is a
symmetric trilinear form. On traceless arguments its diagonal is $\Tr(x^3)=F_e(x)/\sqrt6$ by
\eqref{eq:triangle:difference}, so there it equals $C_e$ by polarization. For traceless $x,y$, $\Tr\bigl(\unit\circ(x\circ y)\bigr)=\Tr(x\circ y)$. Since $\Theta$
is an isometry for $\Rea\inn{\cdot}{\cdot}$ and the trace form, these are the defining conditions of $x\circ y$ in
(c) with $\Theta(\unit_e)=\unit$, and the conditions determine $x\circ y$ because $\unit_e$ and $L_e$ span $A_e$. So
$\Theta$ is an isomorphism of $A_e$ onto $H_3(\Oct)$. For a general maximizer, $\mathcal U$ maps $A_e$ onto $A_a$,
preserves $\Rea\inn{\cdot}{\cdot}$, sends $\unit_e$ to $\unit_a$ and $C_e$ to $C_a$, and is therefore an isomorphism of
the two products.
\end{proof}

At every maximizer the two probabilities in a real direction sum to the probability $16/135$ of a reversed
state, and their difference $R_--R_+$ divided by that probability is Cartan's cubic, the Cartan--M\"unzner polynomial of degree three in the terminology of Cecil and Ryan~\cite[after Thm.~2.3]{CecilRyan2026}. Remark~\ref{rem:A3:product} gives the product of Theorem~\ref{thm:maximum}(c) in one formula from the projector $\Pi_\Omega$. The construction of a Jordan product from a cubic
form, a base point and the trace form is due to Springer~\cite[\S2, Props.~1--2]{Springer1962} and
McCrimmon~\cite[\S\S1--2, Thm.~1]{McCrimmon1969}, and is reviewed by Borsten, Dahanayake, Duff, Ebrahim and
Rubens~\cite[\S9.3, (9.6)--(9.10)]{BDDER2009}. Miyashita uses the conjugation of the complexified Albert algebra in
the Hermitian inner product that defines compact $E_6$~\cite[\S\S2.1--2.2]{Miyashita2024}.

Expanding $r(\cos\theta\,a+\sin\theta\,v)$ for unit
$v\in L_a$, the term in $\cos^2\theta\sin^2\theta$ vanishes by $\Delta(a,v)=0$, the term in
$\cos^3\theta\sin\theta$ by maximality, and the sum of $R_\pm$ in (a) and their signed difference in (b) fix the rest:
$r=\frac25\bigl(\frac13\cos^4\theta+\frac14\sin^4\theta-\frac{\sqrt2}3\cos\theta\sin^3\theta\,F_a(v)\bigr)$.

\subsection*{All the unitary symmetries}

The test was built to be invariant under the unknown local frames, which act by unitaries preserving $N$. Its full
symmetry group is larger.

\leannote{route}{\leandecl{Measure.rDet_map_unit_iff_exists_phase}, \leandecl{Maximum.phase_intersection}. At $e$ Lean recovers the adjugate from the projector.}
\begin{theorem}\label{thm:symmetry}
A unitary $\mathcal U$ of $H$ satisfies $r(\mathcal Ux)=r(x)$ for all unit $x$ if and only if $\mathcal U=\zeta g$ with $|\zeta|=1$ and
$g$ in compact $E_6$. The two factors share exactly the scalars $\zeta$ with $\zeta^3=1$.
\end{theorem}

\begin{proof}
One direction is \eqref{eq:triangle:invariance}. Conversely, let $\mathcal U$ preserve $r$. Then $\mathcal Ue$ is a unit maximizer,
so $\mathcal Ue=\zeta ge$ by Theorem~\ref{thm:plane}(c), and $\mathcal U'=(\zeta g)^{-1}\mathcal U$ preserves $r$ and fixes $e$. It preserves
orthogonality to $e$, the probabilities $R_\pm$ and the excess $\Delta$ at $e$, hence it maps $L_e$ onto itself, preserves
$F_e$ and $\Rea\inn{\cdot}{\cdot}$, and therefore preserves the product of Theorem~\ref{thm:maximum}(c) on
$A_e=\R\unit_e\oplus L_e$, which is $J$ because $\unit_e$ and $L_e$ lie in $J$ and both spaces have real dimension $27$. So $\mathcal U'$ maps $J$ to $J$, and $\Theta\mathcal U'\Theta^{-1}$ is an automorphism of $H_3(\Oct)$,
an element of $F_4$. Automorphisms preserve the generic characteristic polynomial, hence the
determinant~\cite[Prop.~2.8.2 and Thm.~3.7.1]{Yokota2009}, and since $\mathcal U'$ is complex linear and preserves $J$, it is the complex
linear extension of its restriction and preserves $N$. Thus $\mathcal U'\in E_6$ and $\mathcal U=\zeta g\,\mathcal U'$. Finally $\zeta I$
preserves $N$ exactly when $\zeta^3=1$, since $N(\zeta x)=\zeta^3N(x)$.
\end{proof}

The stabilizer of the identity element in compact $E_6$ is $F_4$, as Yokota shows~\cite[Thm.~3.7.1]{Yokota2009}. The antiunitary map $\tau$ also preserves $r$, since $\Omega_0(\tau x)=\Omega_0(x)^\dagger$, $\Omega_1(\tau x)=\Omega_2(x)^\dagger$ and $\Omega_2(\tau x)=\Omega_1(x)^\dagger$. If an antiunitary map $\mathcal A$ preserves $r$, then $\mathcal A\tau$ is a unitary preserving $r$, so the antiunitary maps preserving $r$ are the maps $\zeta g\tau$ with $\zeta$ and $g$ as in Theorem~\ref{thm:symmetry}.

\needspace{8\baselineskip}
 \section{Recovering the reference states}\label{sec:preparations}

Among states annihilated by the qutrit test, negating the first block gives the maximum $16/135$ exactly for reference states up to phase (Theorem~\ref{thm:recovery}).
Reflecting along a unit maximizer gives the same bound with a different set of equality cases (Theorem~\ref{thm:reflection}).

Let $p=(I,I,I)/3$ and $p'=(-I,I,I)/3$ as before, and let $e=(I,0,0)/\sqrt3$ be the state supported on the first alternative. For a unit vector $a$ write
\begin{equation}\label{eq:prep:reflection}
  s_a(c)=c-2\inn{a}{c}\,a
\end{equation}
for the reflection along $a$, which reverses the component of $c$ along $a$ and fixes the hyperplane orthogonal to $a$. Since $\inn{e}{p}=1/\sqrt3$,
\[
  s_e(p)=\tfrac13(I,I,I)-\tfrac23(I,0,0)=p' .
\]
Thus at $p$ negating the first block agrees with reflecting along $e$, a unit maximizer of $r$. On other states annihilated by the test the two maps can differ.

The test for four qubit blocks singled out by the multiplicativity of the octonion norm is $\Pi_{10}$ of Section~\ref{sec:square}, with detection probability $r_{10}$, and Proposition~\ref{prop:octonions} writes a state in this space as a pair $(u,v)$ of complexified octonions. Choose a basis $\varepsilon_0=1,\varepsilon_1,\dots,\varepsilon_7$ of the real octonions with $\nu(\varepsilon_k)=1$ for the octonion norm $\nu$, a quadratic form, orthonormal for the half polar form $b(s,t)=\tfrac12\bigl(\nu(s+t)-\nu(s)-\nu(t)\bigr)$, and write $u=\sum_k u_k\varepsilon_k$. Then $\nu(u)=\sum_k u_k^2$, and since $\|s\|^2=2\nu(s)$ on real octonions, $\|u\|^2=2\sum_k|u_k|^2$.

The pair $(u,v)=(1,0)/\sqrt2$, with $1=(I,0)$ the identity element of $\Oct_\C$, is the state $(A,B,C,D)=(I,0,0,0)/\sqrt2$ supported on the first alternative. The reference state $(I,I,I,I)/\sqrt8$ has inner product of squared modulus $1/4$ with it. Reflection along this direction changes the sign of the first block, giving detection probability $1/8$ by Theorem~\ref{thm:power}. A general reference state $(V_1,\dots,V_4)/\sqrt8$ has inner product of squared modulus $|\tr V_1|^2/16$ with $(I,0,0,0)/\sqrt2$, which can be zero, as for $\bigl(\operatorname{diag}(i,-i),\operatorname{diag}(-i,i),I,I\bigr)/\sqrt8$, and the reflection changes the sign of its first block only when $V_1=\pm I$. To reflect along the direction of the actual first block, put $a=(V_1,0,0,0)/\sqrt2$. This is again a unit maximizer of $r_{10}$, because the frame change $x_\ell\mapsto U_\ell x_\ell U_{\ell+1}^\dagger$ with $U_1=V_1$ and the other $U_\ell=I$ sends $(I,0,0,0)$ to $(V_1,0,0,0)$, multiplies $P$ and $R$ by special unitary matrices on both sides and fixes $\rho_1,\rho_2$. For that state the squared modulus of the inner product with $a$ is $1/4$, and the reflection along $a$ changes the sign of its first block.

The unitaries preserving $r_{10}$ act transitively on its unit maximizers, so the reflection in Proposition~\ref{prop:square-reflection} can be computed at a single one.
The ten quadratic forms for four qubit blocks are the classical pure-spinor quadrics: compact $\Spin(10)$ acts by unitaries on the sixteen complex amplitudes in a half-spin representation, and on the span of the ten forms in its vector representation. Chaput and Maubon write the quadrics in exactly the form $(\nu(u),uv,\nu(v))$~\cite[Prop.~5.3]{ChaputMaubon2019}, and Landsberg and Manivel~\cite[\S3.3]{LandsbergManivel2003} and Krasnov~\cite[\S4.3, (101)--(103)]{Krasnov2022} give them up to octonion conjugation of one factor of the product.

The action can be taken from Bryant~\cite[\S4]{Bryant2020}, who realizes compact $\Spin(10)$ by unitaries of $\C\otimes\Oct^2=\Oct_\C\oplus\Oct_\C$ using only the identity element, the product and the octonion norm; his construction therefore applies to the doubling \eqref{eq:square:doubling} without change, with his pair $(x_1+ix_2,\,y_1+iy_2)$ taken to be $(u,v)$ and $x_1,x_2,y_1,y_2$ real octonions. His invariant Hermitian form $|x_1|^2+|x_2|^2+|y_1|^2+|y_2|^2$, with $|s|^2=\nu(s)$ on real octonions, is then $\tfrac12\|x\|^2$, and his invariant quartic
\[
    \Psi=|x_1\wedge x_2|^2+|y_1\wedge y_2|^2-2\,b(x_1,x_2)\,b(y_1,y_2)+2\,b(x_1y_1,x_2y_2),
\]
where $|s\wedge t|^2=|s|^2|t|^2-b(s,t)^2$,
satisfies
\begin{equation}\label{eq:prep:quartic}
  r_{10}(x)=\tfrac18\|x\|^4-2\Psi(x).
\end{equation}
To compare the quartics, use $2r_{10}(x)=|\nu(u)|^2+|\nu(v)|^2+\|uv\|^2$ from \eqref{eq:square:r10}. The octonion norm gives $\nu(u)=|x_1|^2-|x_2|^2+2i\,b(x_1,x_2)$, so $|\nu(u)|^2=(|x_1|^2+|x_2|^2)^2-4|x_1\wedge x_2|^2$, and likewise for $v$.

For the product, $\|s\|^2=2|s|^2$ on real octonions, so
$\tfrac12\|uv\|^2=|x_1y_1-x_2y_2|^2+|x_1y_2+x_2y_1|^2$.
Polarizing $\nu(st)=\nu(s)\nu(t)$ in both factors gives
$b(st,s't')+b(st',s't)=2b(s,s')b(t,t')$, which turns this into
$(|x_1|^2+|x_2|^2)(|y_1|^2+|y_2|^2)+4b(x_1,x_2)b(y_1,y_2)-4b(x_1y_1,x_2y_2)$.

Since Bryant's unitaries preserve $\Psi$, \eqref{eq:prep:quartic} shows that they preserve $r_{10}$, and so do phases. (Comparing the coefficients of $\bar z_i\bar z_jz_kz_l$ in orthonormal coordinates $z_i$, as in the proof of Theorem~\ref{thm:compression}(c), the induced action on the symmetric square commutes with $\Pi_{10}$.) On the unit half-spinors, here the states with four qubit blocks, the action of $\Spin(10)$ has cohomogeneity one, its generic orbits being hypersurfaces of the unit sphere, and Bryant's representatives of the orbits are, in the present normalization,
\begin{equation}\label{eq:prep:bryant}
  (u,v)=\bigl((\cos\theta+iw\sin\theta)/\sqrt2,\ 0\bigr),\qquad 0\le\theta\le\pi/4,
\end{equation}
for one fixed $w$ in the sphere $S^6$ of imaginary octonions with $\nu(w)=1$. On this representative $\nu(u)=\tfrac12\cos2\theta$ and $\nu(v)=0=uv$, so $r_{10}=\cos^2(2\theta)/8$ and $\Psi=\sin^2(2\theta)/16$.
Thus $r_{10}\le1/8$ on unit vectors, with equality exactly at the unit zeros of $\Psi$, where $\theta=0$.
They form the $\Spin(10)$-orbit of $(1,0)/\sqrt2$, Bryant's $\mathcal M$ rescaled by $1/\sqrt2$, with stabilizer $\Spin(7)$.
Since $\Pi_8\le\Pi_{10}$, the bound $1/8$ holds on all states for both projectors. Part (iii) below treats every optimal test, assuming it annihilates the state before the reversal.

\leannote{route}{(i), (ii) \leandecl{SquarePhase.square_reflection_at_maximum}, \leandecl{SquarePhase.reflectionEquality_isValid}. (iii) \leandecl{LinkSign.reverseSquareLink_detectionProbability},\newline \leandecl{LinkSign.diagonalSquareState_sharp}. Explicit unitaries replace Bryant's orbit representatives.}
\begin{proposition}\label{prop:square-reflection}
Let $a$ be a unit maximizer of $r_{10}$, let $c$ be a unit vector annihilated by $\Pi_{10}$, and put $t=|\inn{a}{c}|^2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A unitary preserving $r_{10}$ sends $a$ to $(1,0)/\sqrt2$. Applying the same unitary to $c$ preserves $t$, the property $r_{10}(c)=0$ and the value $r_{10}(s_a(c))$.
\item In coordinates with $a=(1,0)/\sqrt2$ and $c=(u,v)$,
\[
  r_{10}\bigl(s_a(c)\bigr)=t\,\|v\|^2\ \le\ t(1-2t)\ \le\ \tfrac18 .
\]
The reflected state has detection probability $1/8$ if and only if $t=1/4$ and, up to a phase,
\[
  (u,v)=\frac{(1+iw,\ z-iwz)}{\sqrt8},\qquad w\in S^6,\quad z\in S^7,
\]
with $S^7$ the sphere of real octonions $z$ with $\nu(z)=1$. The annihilated states nearest to $a$, at $t=1/2$, are annihilated also after the reflection.
\item For four qubit blocks let $E$ be any optimal two-copy test and $x$ a state with zero detection probability under $E$. Reversing the sign of one block of $x$ gives detection probability at most $1/8$ under $E$. The value $1/8$ is attained, for instance, on reversing the sign of the first block of $x=(M,M,\adj M,\adj M)/(2\|M\|_F)$ for every nonzero real diagonal $M$.
\end{enumerate}
\end{proposition}

In the coordinates of (ii) the reflection replaces $u$ by minus its octonion conjugate, so the two quadratic forms $\nu(u),\nu(v)$ still vanish and only the product $uv$ can change. For (iii), an optimal test differs from $\Pi_8$ only in the determinant differences, which negating a block leaves unchanged.

\begin{proof}
(i) By \eqref{eq:prep:bryant} and the invariance of $r_{10}$, some unitary $g$ preserving $r_{10}$ and a phase $\zeta$ give $\zeta ga=(1,0)/\sqrt2$, and $\zeta g$ preserves $r_{10}$. It preserves inner products, so $t$ is unchanged, and $\zeta g\,s_a(c)=s_{\zeta ga}(\zeta gc)$.

(ii) The basis vectors $\varepsilon_k$ have squared Hilbert norm $2$, so $\inn{a}{c}=2u_0/\sqrt2=\sqrt2\,u_0$ and $t=2|u_0|^2$. The vanishing of the ten quadratic forms means $\nu(u)=\nu(v)=0$ and $uv=0$ by Proposition~\ref{prop:octonions}. From $\nu(u)=0$, $\sum_{k\ge1}u_k^2=-u_0^2$, so
\begin{equation}\label{eq:prep:overlap}
  \sum_{k\ge1}|u_k|^2\ge|u_0|^2,\qquad \|u\|^2\ge 4|u_0|^2=2t,\qquad \|v\|^2=1-\|u\|^2\le 1-2t .
\end{equation}
In particular $t\le1/2$. The reflection replaces $u$ by $u-2u_0=-\bar u$, where the bar is octonion conjugation, and leaves $v$ alone. Conjugation preserves $\nu$, so both quadratic forms still vanish, while the product becomes $(u-2u_0)v=-2u_0v$. By the formula for $r_{10}$ in Proposition~\ref{prop:octonions},
\[
  r_{10}\bigl(s_a(c)\bigr)=\tfrac12\,\|2u_0v\|^2=t\,\|v\|^2\le t(1-2t)=\tfrac18-2\bigl(t-\tfrac14\bigr)^2 .
\]
At $t=1/2$ the bound \eqref{eq:prep:overlap} gives $v=0$, so the reflected state is annihilated.

The reflected state has probability $1/8$ only if equality holds throughout this chain, that is, $t=1/4$ and equality holds in \eqref{eq:prep:overlap}. Multiply $c$ by a phase so that $u_0>0$; then $u_0=1/\sqrt8$. Equality in the first inequality of \eqref{eq:prep:overlap} means that the nonzero numbers $u_k^2$, $k\ge1$, have the argument of $-u_0^2$, so every $u_k$ with $k\ge1$ is purely imaginary. Hence $u=(1+iw)/\sqrt8$ with $w$ a purely imaginary octonion in $\Oct$, and $\nu(u)=0$ gives $\nu(w)=1$.

Write $v=v_1+iv_2$ with $v_1,v_2$ real. The real and imaginary parts of $(1+iw)v=0$ are $v_1=wv_2$ and $v_2=-wv_1$, and the second follows from the first since $w(wv_2)=w^2v_2=-v_2$ by alternativity. With $z=\sqrt8\,v_1$ this gives $v=(z-iwz)/\sqrt8$, and $\|v\|^2=1/2$ gives $\nu(z)=1$ because $\nu(wz)=\nu(w)\nu(z)$. Conversely, for such $w$ and $z$ the vector $wz$ is orthogonal to $z$, since $b(wz,z)=\nu(z)\,b(w,1)=0$, so $\nu(v)=0$, and $(1+iw)(z-iwz)=z+w(wz)=0$. These states are therefore annihilated, they have $t=1/4$ and $\|v\|^2=1/2$, and they attain $1/8$.

(iii) By Theorem~\ref{thm:optimal}, $\Pi_8\le E\le\Pi_{11}$. A unit vector $y$ in the range of $\Pi_8$ has $\inn{y}{Ey}=1$ with $E\le1$, so $Ey=y$. Hence $E=\Pi_8+E'$ with $0\le E'\le\Pi_{11}-\Pi_8$. The range of $\Pi_{11}-\Pi_8$ is spanned by the vectors representing the three determinant differences, and $E'=(\Pi_{11}-\Pi_8)E'(\Pi_{11}-\Pi_8)$ because $E'$ vanishes on the kernel of $\Pi_{11}-\Pi_8$, so the contribution of $E'$ at a state depends only on the values $\rho_0,\rho_1,\rho_2$ there. Negating a $2\times2$ block preserves its determinant and hence all three values. At $x$ the probability under $E$ vanishes, so the contribution of $E'$ is zero at $x$ and remains zero after the reversal. After the reversal the probability is therefore its $\Pi_8$ part, which is at most $r_{10}\le1/8$.

For the example, $M\adj M=(\det M)I$ and $\adj(\adj M)=M$ show that $P=R=0$ and that all determinant differences vanish at $x$, so every optimal test annihilates $x$. For the numerator before division by $2\|M\|_F$, negating the first block gives $P=-2M^2$ and $R=2M\adj M=2(\det M)I$, and the determinant differences remain zero. The representing vector of each of the eight entries of $P$ and $R$ has squared norm two, so the probability is
\[
  \frac{4\|M^2\|_F^2+4\cdot2(\det M)^2}{2\cdot16\,\|M\|_F^4}=\frac18 ,
\]
since $\|M^2\|_F^2+2(\det M)^2=\|M\|_F^4$ for real diagonal $M$.
\end{proof}

Among states annihilated by $\Pi_{10}$, the reflection along $(I,0,0,0)/\sqrt2$ can reach $1/8$ only at $t=1/4$, which the reference states with first unscaled block $\pm I$ attain, as does every reference state when the reflection is taken along the direction of its first block. The equality family of (ii), of larger dimension than these reference states, is not made only of reference states. The annihilated rays nearest to $a$ have the representatives $c=(1+iw,0)/2$ with $w\in S^6$, chosen with $\inn{a}{c}>0$. Each lies in the orbit of the representative \eqref{eq:prep:bryant} at $\theta=\pi/4$ for one fixed $w$, and this orbit consists of the unit pure spinors. In Bryant's description of the orbits of unit half-spinors, this orbit is, up to the same rescaling, his $\mathcal M^*$, at spherical distance $\pi/4$ from the orbit $\mathcal M$ of the maximizers, and his normal six-sphere sits at $\mathcal M$~\cite[\S4]{Bryant2020}. Part (iii) is stated in the original block coordinates because the unitary of part (i) can mix the four matrix summands.

For three qutrit blocks, given a unit maximizer $a$ of $r$, Theorem~\ref{thm:maximum} gives the real Albert algebra $A_a=\R\unit_a\oplus L_a$ with identity element $\unit_a=\sqrt3\,a$. Its idempotents of trace one, the primitive idempotents, are unit vectors, and their rays form the \emph{compact Cayley plane of $a$}; since $A_e=J$, for $a=e$ it is the compact Cayley plane of Section~\ref{sec:triangle}. At $a=e$ the algebra consists of all triples $(X,Y,Y^\dagger)$ with $X$ Hermitian, the fixed vectors of the antiunitary involution $\tau(X,Y,Z)=(X^\dagger,Z^\dagger,Y^\dagger)$ of Theorem~\ref{thm:excess-max}.

\leannote{formal}{\leandecl{Recovery.triangle_reflection}, \leandecl{Recovery.triangle_reflection_primitive}.}
\begin{theorem}\label{thm:reflection}
Let $a$ be a unit maximizer of $r$ and $c$ a unit zero of $r$, and put $t=|\inn{a}{c}|^2$. Then $t\le1/3$ and
\[
  r\bigl(s_a(c)\bigr)=\tfrac8{15}\,t(1-t)\ \le\ \tfrac{16}{135},
\]
with equality if and only if the ray of $c$ lies in the compact Cayley plane of $a$.
\end{theorem}

Send $a$ to $e$ and choose the phase of $c$ so that $\inn{e}{c}\ge0$. The zero condition at $c$ gives $\inn{\tau w}{w}=2t$ for the part $w$ of $c$ orthogonal to $e$. The Cauchy--Schwarz inequality then bounds $t$, and equality forces $w$, hence $c$, to be fixed by $\tau$.

\begin{proof}
By Theorem~\ref{thm:plane} the unit maximizers of $r$ form the orbit of $e$ under compact $E_6$ and phases, which preserve $r$ by Theorem~\ref{thm:symmetry}. A unitary $g$ of this kind with $ga=e$ satisfies $g\,s_a(c)=s_e(gc)$ and preserves $t$. It also preserves the excess of Proposition~\ref{prop:excess}. The space $L_a$ and the cubic $F_a$ of Theorem~\ref{thm:maximum} are defined by the inner product, the maximizer $a$ and the probabilities at $a$, $v$ and their two superpositions as $v$ ranges over the unit vectors perpendicular to $a$. Thus $g$ maps $L_a$ onto $L_e$ with $F_e(gv)=F_a(v)$. Hence it maps $A_a$ to $A_e$ and the compact Cayley plane of $a$ to that of $e$. So assume $a=e$.

Multiply $c$ by a phase to make $\inn{e}{c}\ge0$, so $\inn{e}{c}=\sqrt t$, and write $c=\sqrt t\,e+w$ with $w=(X,Y,Z)\perp e$, so $\tr X=0$. Since $\Omega$ is quadratic and $\Omega(c)=0$,
\[
  \Omega\bigl(s_e(c)\bigr)=\Omega(w-\sqrt t\,e)=\Omega(w+\sqrt t\,e)-2\sqrt t\,d\Omega_e(w)=-2\sqrt t\,d\Omega_e(w).
\]
For $3\times3$ matrices $\adj(sI+X)=s^2I+s\bigl((\tr X)I-X\bigr)+\adj X$, so $\sqrt3\,d\Omega_e(w)=(X,Z,Y)$ and $\|d\Omega_e(w)\|^2=\|w\|^2/3=(1-t)/3$. Therefore
\[
  r\bigl(s_e(c)\bigr)=\tfrac25\cdot4t\cdot\tfrac{1-t}3=\tfrac8{15}\,t(1-t).
\]
The same expansion turns the first block of $\Omega(c)=0$ into $YZ-\tfrac{t}{3}I+\sqrt{t/3}\,X-\adj X=0$. Its trace, with $\tr\adj X=-\tfrac12\tr(X^2)$, gives $\tr(X^2)+2\tr(YZ)=2t$.
The inner product takes adjoints in its first slot, so for $\tau w=(X^\dagger,Z^\dagger,Y^\dagger)$ this reads
\[
  \inn{\tau w}{w}=\tr(X^2+ZY+YZ)=2t .
\]
By the Cauchy--Schwarz inequality $2t\le\|w\|^2=1-t$, so $t\le1/3$. In the language of Theorem~\ref{thm:excess-max}, the excess at $e$ in the direction $w/\|w\|$ is $\tfrac4{135}\bigl(1-2t/(1-t)\bigr)\ge0$. Since $t(1-t)$ increases on $[0,1/3]$, the bound $16/135$ follows, with equality exactly when $t=1/3$.

Since $\inn{\tau w}{w}$ is real and nonnegative, equality in the Cauchy--Schwarz inequality means $\tau w=w$. Then $c=\sqrt t\,e+w$ is fixed by $\tau$, so it lies in $A_e$, with trace $\inn{\sqrt3\,e}{c}=\sqrt{3t}=1$. By Theorem~\ref{thm:plane} it has rank one. Diagonalizing it under compact $F_4$~\cite[Prop.~2.8.2 and Thm.~3.7.1]{Yokota2009} gives $\operatorname{diag}(1,0,0)$, so $c$ is a primitive idempotent. Conversely a primitive idempotent is a real element of rank one, hence a unit zero of $r$ with trace one, so $t=1/3$.
\end{proof}

\begin{figure}[t]\centering
 \begin{tikzpicture}[pf]
  \def\tz{54.7356}
  \def\R{1.35}\def\K{6.5}
\newcommand\QLr[1]{(0.4*(cos(#1)^4/3+sin(#1)^4/4-0.4714045*cos(#1)*sin(#1)^3))}
  \begin{scope}
    \fill[black!9,even odd rule]
      plot[domain=0:360,samples=361,variable=\t] ({(\R+\K*\QLr{\t})*sin(\t)},{(\R+\K*\QLr{\t})*cos(\t)}) -- cycle
      (0,0) circle[radius=\R];
    \draw[line width=0.4pt,black!60]
      plot[domain=0:360,samples=361,variable=\t] ({(\R+\K*\QLr{\t})*sin(\t)},{(\R+\K*\QLr{\t})*cos(\t)}) -- cycle;
    \coordinate (o) at (0,0);
    \coordinate (e) at (0,\R);
    \coordinate (me) at (0,-\R);
    \coordinate (y) at (\R,0);
    \coordinate (c) at ({\R*sin(\tz)},{\R*cos(\tz)});
    \coordinate (cr) at ({\R*sin(\tz)},{-\R*cos(\tz)});
    \coordinate (f) at (0,{\R*cos(\tz)});
    \draw[pf thin] (me)--(e);
    \draw[pf thin] (-\R,0)--(y);
    \draw[pf dash] (f)--(c);
    \draw[pf sight] (o)--(c);
    \draw[pf thin] (0,0.46) arc[start angle=90,end angle={90-\tz},radius=0.46];
    \node[font=\footnotesize] at ({0.62*sin(\tz/2-5)},{0.62*cos(\tz/2-5)}) {$\theta_0$};
    \draw[pf edge] (o) circle[radius=\R];
\draw[pf thin] (e)--(0,{\R+\K*2/15});
    \draw[pf ray] (cr)--({(\R+\K*16/135)*sin(\tz)},{-(\R+\K*16/135)*cos(\tz)});
    \draw[pf move] (c)--(cr);
    \node[pf pt] at (e) {};
    \node[pf pt] at (me) {};
    \node[pf pt] at (y) {};
    \node[pf pt] at (c) {};
    \node[pf apt] at (cr) {};
    \node[pf gpt] at (f) {};
    \node[anchor=south] at (0,{\R+\K*2/15+0.05}) {$e$\quad{\footnotesize$r=\tfrac{2}{15}$}};
    \node[anchor=north] at (0,{-\R-\K*2/15-0.05}) {$-e$};
    \node[anchor=east,font=\footnotesize] at ($(f)+(-0.05,0)$) {$\langle e,p\rangle e$};
    \node[anchor=south west,align=left,inner sep=1pt] at ($(c)+(0.22,0.12)$) {$p$\\{\footnotesize$r=0$}};
    \node[anchor=north west,align=left,inner sep=1pt,text=pfaccent] at ({(\R+\K*16/135)*sin(\tz)+0.12},{-(\R+\K*16/135)*cos(\tz)+0.28}) {$s_e(p)=p'$\\{\footnotesize$r=\tfrac{16}{135}$}};
    \node[anchor=west] at ({\R+\K*0.1+0.08},0) {$y$};
  \end{scope}
  \begin{scope}[xshift=6.2cm,yshift=-1.6cm]
    \def\sx{7.2}\def\sy{21.5}
    \fill[black!9] ({\sx/3},0) rectangle ({\sx*0.5},{\sy*0.1333+0.3});
    \draw[pf dash] (0,{\sy*2/15})--({\sx*0.5},{\sy*2/15});
    \draw[pf dash] (0,{\sy*16/135})--({\sx/3},{\sy*16/135});
    \draw[pf thin,->] (0,0)--({\sx*0.5+0.4},0) node[right] {$t$};
    \draw[pf thin,->] (0,0)--(0,{\sy*0.1333+0.55}) ;
    \node[anchor=south west,inner sep=1pt] at (-0.45,{\sy*0.1333+0.62}) {$r\bigl(s_a(c)\bigr)=\tfrac{8}{15}\,t(1-t),\quad t=|\langle a,c\rangle|^2$};
    \draw[pf edge] plot[domain=0:0.33333,samples=60,variable=\s] ({\sx*\s},{\sy*8/15*\s*(1-\s)});
    \node[pf apt] at ({\sx/3},{\sy*16/135}) {};
    \foreach \x/\l in {0/0,0.33333/{\tfrac13}}{
      \draw[pf thin] ({\sx*\x},0)--({\sx*\x},-0.07);
      \node[anchor=north,font=\footnotesize] at ({\sx*\x},-0.1) {$\l$};}
    \foreach \v/\l in {0/0,0.118519/{\tfrac{16}{135}},0.133333/{\tfrac{2}{15}}}{
      \draw[pf thin] (0,{\sy*\v})--(-0.07,{\sy*\v});}
    \node[anchor=east,font=\footnotesize] at (-0.09,0) {$0$};
    \node[anchor=east,font=\footnotesize] at (-0.09,{\sy*0.118519-0.1}) {$\tfrac{16}{135}$};
    \node[anchor=east,font=\footnotesize] at (-0.09,{\sy*0.133333+0.12}) {$\tfrac{2}{15}$};
    \node[font=\footnotesize,align=center] at ({\sx*0.4167},{\sy*0.062}) {no\\zero\\of $r$};
  \end{scope}
\end{tikzpicture} \par\caption{\QLcapcircle}\label{fig:circle}\end{figure}

The ray of the reference state $p$ lies in the compact Cayley plane of $e$, since $t=|\inn{e}{p}|^2=1/3$, and the reflection $s_e(p)=p'$ of $p$ is the reversed state of Theorem~\ref{thm:power} (Figure~\ref{fig:circle}). The compact Cayley plane of $e$ is sixteen-dimensional, however, and most of its points are not reference states. Among the unit zeros, equality after a change of sign in one block singles out the reference states up to phase.

\leannote{formal}{\leandecl{Recovery.triangle_recovery}, \leandecl{Recovery.closedTriangle_refState}.}
\begin{theorem}\label{thm:recovery}
For every unit zero $c=(X,Y,Z)$ of $r$,
\[
  r(-X,Y,Z)\le\tfrac{16}{135},
\]
with equality if and only if $c=\zeta\,(U,V,(UV)^\dagger)/3$ with $|\zeta|=1$ and $U,V\in\SU(3)$.
\end{theorem}

At a zero of the test the cubic $N$ vanishes. After the reversal its value is $4\delta$, where $\delta$ is the common determinant of the three original blocks. Yokota's diagonal normal form relates $|\delta|$ to the detection probability.

\begin{proof}
The zero conditions are $YZ=\adj X$, $ZX=\adj Y$ and $XY=\adj Z$. Multiplying the first on the left by $X$ gives $XYZ=X\adj X=(\det X)I$, and likewise $YZX=(\det Y)I$ and $ZXY=(\det Z)I$. The three cyclic products have the same trace, so
\begin{equation}\label{eq:prep:delta}
  \det X=\det Y=\det Z=\delta,\qquad XYZ=\delta I,\qquad \tr(XYZ)=3\delta ,
\end{equation}
for singular blocks as well. If $s_1,s_2,s_3$ are the singular values of $X$, the inequality of arithmetic and geometric means gives $\|X\|_F^2=\sum_i s_i^2\ge3(s_1s_2s_3)^{2/3}=3|\delta|^{2/3}$, and the same holds for $Y$ and $Z$. Summing, $1\ge9|\delta|^{2/3}$, so
\begin{equation}\label{eq:prep:deltabound}
  |\delta|\le\tfrac1{27}.
\end{equation}
Equality forces equality in all three means, so every singular value of every block is $1/3$ and $3X$, $3Y$, $3Z$ are unitary. Choose $\zeta$ with $\zeta^3=27\delta$, so $|\zeta|=1$, and put $(U,V,W)=3(X,Y,Z)/\zeta$. Then $\det U=\det V=\det W=1$ and $UVW=27XYZ/\zeta^3=I$ by \eqref{eq:prep:delta}, so $c=\zeta(U,V,(UV)^\dagger)/3$.

Let $c'=(-X,Y,Z)$, a unit vector. By \eqref{eq:prep:delta}, since $\det(-X)=-\det X$ for $3\times3$ matrices,
\[
  N(c')=-\delta+\delta+\delta+\tr(XYZ)=4\delta .
\]
Yokota's diagonal normal form, Theorem~\ref{thm:diagonal}, writes $c'=\eta g(\lambda_0p_0+\lambda_1p_1+\lambda_2p_2)$ with $g$ in compact $E_6$, $|\eta|=1$ and $\lambda_s\ge0$. The unitary $g$ preserves $N$, and $N(\eta x)=\eta^3N(x)$, so by Theorem~\ref{thm:determinant} $|N(c')|=\lambda_0\lambda_1\lambda_2$, and \eqref{eq:triangle:rdiag} gives $r(c')=\tfrac25\sum_{s<s'}\lambda_s^2\lambda_{s'}^2$. Put $\Lambda_s=\lambda_s^2$. Then
\[
  \begin{gathered}
  \Lambda_0+\Lambda_1+\Lambda_2=1,\qquad \Lambda_0\Lambda_1\Lambda_2=16|\delta|^2\le\tfrac{16}{729},\\
  \Sigma_2:=\Lambda_0\Lambda_1+\Lambda_1\Lambda_2+\Lambda_2\Lambda_0=\tfrac52\,r(c').
  \end{gathered}
\]

It remains to show that $\Sigma_2\le8/27$, with equality only when $|\delta|=1/27$. For the reversed state $p'=(p_0-2p_1-2p_2)/3$ the numbers $\Lambda_s$ are $\frac19,\frac49,\frac49$, the case of equality.

Suppose $\Sigma_2\ge8/27$. Since $\sum_s\Lambda_s=1$, the monic cubic with roots $\Lambda_s$ is $u^3-u^2+\Sigma_2u-\Lambda_0\Lambda_1\Lambda_2$.
At $u=1/9$, the smallest squared coefficient in the example, this gives
\[
  \bigl(\tfrac19-\Lambda_0\bigr)\bigl(\tfrac19-\Lambda_1\bigr)\bigl(\tfrac19-\Lambda_2\bigr)
  =\tfrac19\bigl(\Sigma_2-\tfrac8{27}\bigr)+\bigl(\tfrac{16}{729}-\Lambda_0\Lambda_1\Lambda_2\bigr)\ \ge\ 0 .
\]
If all three $\Lambda_s$ exceeded $1/9$, all three factors would be negative and so would their product.
Thus the smallest, say $\Lambda_2$, satisfies $\Lambda_2\le1/9$. The other two have sum $1-\Lambda_2$ and product at most $(1-\Lambda_2)^2/4$, so
\[
  \Sigma_2\le \Lambda_2(1-\Lambda_2)+\tfrac14(1-\Lambda_2)^2=\tfrac14(1-\Lambda_2)(1+3\Lambda_2)\le\tfrac8{27},
\]
because $(1-\Lambda_2)(1+3\Lambda_2)$ increases on $[0,1/3]$ and equals $32/27$ at $\Lambda_2=1/9$. Hence $\Sigma_2\le8/27$ in every case, that is, $r(c')\le16/135$. At equality $\Lambda_2=1/9$ and the other two are equal, so $(\Lambda_0,\Lambda_1,\Lambda_2)$ is $(1,4,4)/9$ up to order. Then $\Lambda_0\Lambda_1\Lambda_2=16/729$, so $|\delta|=1/27$, and by the equality case of \eqref{eq:prep:deltabound} $c$ is a phase times a reference state.

Conversely, for $c=\zeta(U,V,(UV)^\dagger)/3$ the state $(-X,Y,Z)$ is a phase times a reference state with the sign of its first block changed, of probability $16/135$ by Theorem~\ref{thm:power}.
\end{proof}

Equality in $|\delta|\le1/27$ forces equal weights for the three alternatives and maximal entanglement of the pair in each, and Yokota's diagonal normal form converts the bound on $|\delta|$ into the bound on the probability.

\begin{remark}\label{rem:two-operations}
The two maps attain the bound on different sets of states. The state $(\operatorname{diag}(1,0,0),0,0)$ is a primitive idempotent of $A_e$. Its reflection along $e$ is $(\operatorname{diag}(\tfrac13,-\tfrac23,-\tfrac23),0,0)$, of probability $\tfrac25\|\operatorname{diag}(\tfrac49,-\tfrac29,-\tfrac29)\|^2=16/135$, while negating its first block gives $-(\operatorname{diag}(1,0,0),0,0)$, of probability zero. In the other direction the reference state $\bigl(\operatorname{diag}(1,\omega,\omega^2),\operatorname{diag}(1,\omega^2,\omega),I\bigr)/3$ is orthogonal to $e$ since $1+\omega+\omega^2=0$, so the reflection along $e$ fixes it and its probability stays zero, while negating its first block gives $16/135$. A state lies in both sets if and only if its ray is that of $(I,V,V^\dagger)/3$ for some $V\in\SU(3)$. Indeed, a phase times a reference state, $\zeta(U,V,(UV)^\dagger)/3$, has $t=|\tr U|^2/27$, so $t=1/3$ forces $|\tr U|=3$, hence $U=\mu I$ with $\mu^3=1$, and the state equals $\mu\zeta(I,\mu^2V,(\mu^2V)^\dagger)/3$ with $\mu^2V\in\SU(3)$. Conversely $(I,V,V^\dagger)/3$ is a reference state with $t=1/3$.
\end{remark}

A cyclic shift permutes the three components of $\Omega$ and preserves the reference states. Thus Theorem~\ref{thm:recovery} holds for a sign change on any link.
Among the unit zeros of the optimal qutrit test, the sign change attains $16/135$ exactly on the original reference states up to a common phase.
\needspace{14\baselineskip}
 \appendix
\counterwithin{theorem}{subsection}
\section{Notes and further proofs}\label{app:notes}
\subsection{Frames with determinants in an arc}\label{app:notes:tolerance}

Let $\mathcal A$ be an open arc of the unit circle. Call a state with blocks $U_\ell U_{\ell+1}^\dagger/\sqrt{md}$,
where each $U_\ell$ is a unitary $d\times d$ matrix with $\det U_\ell\in\mathcal A$, an \emph{enlarged reference
state}, and a state obtained from it by replacing one block by its negative an \emph{enlarged reversed state}. The
frames at different indices, here taken in $\mathrm U(d)$ instead of $\SU(d)$, are chosen independently.

\leannote{stronger}{\leandecl{Arc.determinantArc_tolerance}, also for limits of enlarged frames.}
\begin{proposition}\label{note:tolerance}
Let $k\ge1$ and let $E$ be a $k$-copy test that annihilates every enlarged reference state. Then $E$ annihilates every
enlarged reversed state, and every reversed state with frames in $\SU(d)$.
\end{proposition}

\begin{proof}
Let $U_0,\dots,U_{m-1}$ be frames with determinants in $\mathcal A$, numbered from zero, and
$V_\ell=U_\ell U_{\ell+1}^\dagger$ with indices modulo $m$.
For $z$ on the unit circle replace each $U_j$ by $z^jU_j$. Since the determinants may vary independently in the open arc $\mathcal A$, all $m$ determinants $z^{jd}\det U_j$ remain admissible for $z$ sufficiently close to $1$.

For $j\le m-2$ the block gains a factor $z^j/z^{j+1}=\bar z$.
The last block pairs frame $m-1$ with frame zero, so it gains $z^{m-1}$.
The global phase $z$ preserves annihilation by $E$ and cancels all phases except $z^m$ on the last block. Put
\[
  y(w)=\bigl(V_0,\dots,V_{m-2},\,wV_{m-1}\bigr)/\sqrt{md}.
\]
As $z$ varies near $1$, $w=z^m$ ranges over an arc about $1$. However short the arc, this gives infinitely many distinct $w$ with $E\,y(w)^{\otimes k}=0$.
Each coordinate of $E\,y(w)^{\otimes k}$ is a polynomial of degree at most $k$ in $w$, so each vanishes identically.
In particular $w=-1$ gives the reversal at the last index, and a cyclic shift of the numbering treats any other index.

For frames in $\SU(d)$, choose a common phase $\lambda$ with $\lambda^d\in\mathcal A$. Multiplying every frame by $\lambda$ puts all determinants in the arc and leaves every block unchanged, including any negated block.
\end{proof}

For frames in $\SU(d)$ two copies already detect a reversal with three qutrit blocks or four qubit blocks (Theorem~\ref{thm:two}).
The qutrit test $\Pi_\Omega$ annihilates every reference state with frames in $\SU(d)$ but fails on some enlarged reference states, so the proposition does not apply to it.

Changing the orientation gives a different comparison. Take four blocks with ordered frame pairs
$(1,2),(2,3),(1,4),(4,3)$, assigning to a pair $(\ell,\ell')$ the block $U_\ell U_{\ell'}^\dagger/\sqrt{4d}$.
The first two blocks and the last two now give the same ordinary product, since both runs start with frame $1$ and end with frame $3$.
Their difference is a matrix of quadratic forms that vanishes for all such preparations, including those built from arbitrary frames in
$\mathrm U(d)$, for every $d$. After changing the sign of any one of the four blocks the matrix equals $\pm2U_1U_3^\dagger/(4d)$,
which is nonzero, although a single entry may vanish. The $d^2$ entries have disjoint sets of monomials. Each entry has $2d$ monomials with orthogonal representing vectors of squared norm $1/2$, so its own representing vector has squared norm $d$. Thus the projector onto their span detects every such reversal on two copies with probability
$1/(4d^2)$.

\subsection{The least number of copies for a sign}\label{app:notes:threshold}

On $k$ copies the quadratic forms are replaced by forms of degree $k$, and the product difference has an analogue comparing minors of
several rows. Let $F$ and $\Xi$ be the products of the two consecutive runs for the index pair $(i,j)$ as in Section~\ref{sec:routes},
with $b$ blocks in the second run. For $1\le c<d$ split the identity as $I=[C,D]$ after column $c$ and put
$J=\{1,\dots,c\}$. The \emph{complementary-minor comparison}, named for Jacobi's identity on complementary minors used below, is
\[
  \Bigl(\routegrade{c}{i}{j}x\Bigr)_{J,J}=\det[FC,D]-\det[C,\Xi D]=\det F_{J,J}-\det\Xi_{J^c,J^c},
\]
where $J^c=\{c+1,\dots,d\}$; for $c=1$ it is the first diagonal entry of $\om{i}{j}x$. By Jacobi's theorem on
complementary minors, in the form surveyed by Brualdi and Schneider~\cite[\S4, (11)--(13)]{BrualdiSchneider1983}, an invertible $\Xi$ satisfies $\det\bigl((\Xi^{-1})_{J,J}\bigr)=\det\Xi_{J^c,J^c}/\det\Xi$, so
the complementary-minor comparison vanishes on reference tuples, where $F=\Xi^{-1}$. Its two terms have
degrees $c(m-b)$ and $(d-c)b$, so it vanishes on reference states when $mc=db$.

\leannote{stronger}{\leandecl{Count.pStar_pos_iff_threshold}, \leandecl{Count.pStar_eq_zero_iff_even}, for $m\ge2$ and $d\ge1$.}
\begin{proposition}\label{note:threshold}
Let $m\ge3$, $d\ge2$, $\gamma=\gcd(m,d)$, $d_0=d/\gamma$ and $m_0=m/\gamma$. Then $p_*^{(k)}(m,d)>0$ if and only if $d$ is odd and
$k\ge d$, or $\gamma>1$, $d_0$ is odd and $k\ge d_0(m-m_0)$. In particular $p_*^{(k)}(m,d)=0$ for every $k$ when $d_0$ is even.
\end{proposition}

The least number of copies is therefore $d$ when $d$ is odd and $\gamma=1$, the smaller of $d$ and $d_0(m-m_0)$ when $d$ is
odd and $\gamma>1$, $d_0(m-m_0)$ when $d$ is even and $d_0$ is odd, and there is none when $d_0$ is even. In the last
case $m_0$ is invertible modulo $d_0$, so some $d$th root of unity $\zeta$ has $\zeta^m=-1$, and $\zeta$ times a
reversed state is a reference state, its unscaled blocks having product $\zeta^m(-I)=I$, as for three qubit blocks. Sufficiency uses the
determinant differences or the complementary-minor comparisons. Necessity splits a form into phase classes and bounds the degree
of a class that is nonzero at a reversed state and vanishes on the reference states, by counting the indices at which one of two multidegrees is
large.

\begin{proof}
By Lemma~\ref{lem:tests}(b), $p_*^{(k)}(m,d)>0$ exactly when some form of degree $k$ vanishing on all reference states is
nonzero at one reversed state, which may be taken to be $q_0=(-I,I,\dots,I)/\sqrt{md}$.

Sufficiency. If $d$ is odd, the form $\det x_1-\det x_2$ has degree $d$, vanishes on reference states, and takes the
value $-2(md)^{-d/2}$ at $q_0$. If $\gamma>1$ and $d_0$ is odd, take $c=d_0$ and $b=m_0$, so that $mc=db$ and $1\le c<d$, and put
block $1$ among the $m-m_0$ factors of $F$. The complementary-minor comparison has degree $d_0(m-m_0)$, vanishes on reference states, and at $q_0$ its unscaled value is $(-1)^{d_0}-1=-2$. A form $f$ of degree $k_0$ with these properties gives one of
every degree $k\ge k_0$, namely $f(x)\inn{q_0}{x}^{k-k_0}$.

Necessity. Let $f$ have degree $k$, vanish on reference states and satisfy $f(q_0)\ne0$.
As in the proof of Theorem~\ref{thm:forms}, group the monomials by their characters under blockwise $d$th roots of unity with product one.
Averaging against the conjugate character shows that each component vanishes on reference states. At least one component $f_\chi$ is
nonzero at $q_0$. A monomial with multidegree $n$ takes at $q_0$ the value $(-1)^{n_1}$ times its value at
$p_0=(I,\dots,I)/\sqrt{md}$, where $f_\chi(p_0)=0$. If all multidegrees of the class had $n_1$ of one parity, $f_\chi(q_0)$
would be $\pm f_\chi(p_0)=0$. So the class contains multidegrees $n,n'$ of total $k$ whose difference $\delta$ has
$\delta_1$ odd. All $\delta_\ell$ are congruent modulo $d$ to a residue $c$ with $0\le c<d$.

If $c=0$, then $d$ divides the odd number $\delta_1$, so $d$ is odd and $|\delta_1|\ge d$, whence $k\ge d$.

If $c\ne0$, the residue may be taken odd: for even $d$ it is odd because $\delta_1$ is, and for odd $d$ exchanging
$n$ and $n'$ replaces $c$ by $d-c$. Write $\delta_\ell=c+dt_\ell$ with $t_\ell\in\mathbb Z$. Since
$\sum_\ell\delta_\ell=0$, the integer $b=-\sum_\ell t_\ell$ satisfies $mc=db$, and $b>0$. Indices with $t_\ell\ge0$ have
$n_\ell\ge c$, and indices with $t_\ell<0$ have $n'_\ell\ge d-c$. If at most $b$ indices have $t_\ell<0$, then $n$ involves at
least $c$ factors at each of at least $m-b$ indices. Otherwise $n'$ involves at least $d-c$ factors at each of more than $b$ indices.
In either case $k\ge c(m-b)=(d-c)b$. From $mc=db$, that is, $m_0c=d_0b$ with $d_0,m_0$ coprime, $c=ud_0$ and $b=um_0$ for an integer
$u$ with $1\le u<\gamma$; in particular $\gamma>1$, and $d_0$ is odd because $c$ is. Then
\[
  k\ \ge\ ud_0(\gamma m_0-um_0)=d_0m_0\,u(\gamma-u)\ \ge\ d_0m_0(\gamma-1)=d_0(m-m_0).
\]
If $d_0$ is even, then $d$ is even and neither condition can hold.
\end{proof}

For six alternatives with a pair of qutrits the two numbers of copies in the proposition are $d=3$ and $d_0(m-m_0)=4$, so the determinant differences need fewer
copies than the complementary-minor comparisons. For three qutrit blocks and for four qubit blocks the second number is $2$,
the case of Section~\ref{sec:loops}.

\subsection{Uniqueness of the relation for four qubit blocks}\label{sec:A2:uniqueness}

This subsection proves the uniqueness clause of Theorem~\ref{thm:relation}. Write $f=(P,R)$ for the eight entries of the product differences, $s(P,R)=\det P-\det R$, and let $G$ be a polynomial of degree at most two in the eleven quadratic forms that vanishes identically on $M_2(\C)^4$. The forms are homogeneous quadratics in $x$, so the parts of $G$ of degrees zero, one and two vanish separately after substitution. The constant part is therefore zero. The eleven forms are linearly independent. By the proof of Proposition~\ref{prop:octonions} the representing vectors of the ten quadratic forms for four qubit blocks, all but $\rho_0$, are orthogonal and nonzero. The representing vector of $\rho_0$ is disjoint from those of the entries of $P$ and $R$. The four block determinants $\det A,\det B,\det C,\det D$ have orthonormal representing vectors, and in this basis $\rho_0,\rho_1,\rho_2$ have the pairwise orthogonal coefficient vectors $(1,-1,1,-1)$, $(1,0,-1,0)$ and $(0,1,0,-1)$. So the linear part is zero too, and $G$ may be taken homogeneous of degree two.

First consider the terms of $G$ in $\rho_0,\rho_1,\rho_2$ alone. Setting $B=D=0$ gives $P=R=0$ and $\rho_2=0$, while $\rho_0=\det A+\det C$ and $\rho_1=\det A-\det C$ take all pairs of values. Hence $G(0;\rho_0,\rho_1,0)=0$ identically. Setting $A=C=0$ gives $f=0$ and $\rho_1=0$ with $\rho_0,\rho_2$ arbitrary, so $G(0;\rho_0,0,\rho_2)=0$. A quadratic in $\rho_0,\rho_1,\rho_2$ that vanishes on both coordinate planes $\rho_1=0$ and $\rho_2=0$ is a multiple $c\,\rho_1\rho_2$. Replacing $G$ by $G+c\,(s(f)-\rho_1\rho_2)$ removes this part.

The three differences $\rho_0,\rho_1,\rho_2$ span the combinations $\sum_i c_i\det X_i$ with $\sum_ic_i=0$, where $X_1,\dots,X_4=A,B,C,D$. What remains of $G$ can therefore be written as
\[
  Q(f)+\sum_{i=1}^4(\det X_i)\,\ell_i(f),
\]
with $Q$ quadratic and $\ell_i$ linear. Put $A=tI$ and $C=0$, and leave $B,D$ free. Then $P=tB$ and $R=-t\adj D$, so $f=t\,(B,-\adj D)$, while $\det A=t^2$ and $\det C=0$. The expression becomes
\[
  t^2\,Q(B,-\adj D)+t^3\,\ell_1(B,-\adj D)+t\bigl(\det B\;\ell_2(B,-\adj D)+\det D\;\ell_4(B,-\adj D)\bigr).
\]
The pair $(B,-\adj D)$ is arbitrary in $M_2(\C)^2$, so the coefficients of $t^2$ and $t^3$ give $Q=0$ and $\ell_1=0$. Cycling the blocks, $(A,B,C,D)\mapsto(B,C,D,A)$, sends $P$ to $R$ and $R$ to $-\adj P$, so it changes $f$ by an invertible linear map and permutes the four determinants. Applying the same argument after cycling once, twice and three times gives $\ell_2=\ell_3=\ell_4=0$. Hence $G$ is a multiple of $s(f)-\rho_1\rho_2$.

\subsection{What the smallest optimal test already determines}\label{sec:A2:least}

The eight entries of the product differences alone determine the span of the ten quadratic forms of Theorem~\ref{thm:relation}.
Write $f\colon M_2(\C)^4\to\C^8$ for any basis of the span of the entries of $P$ and $R$.
Consider the zeros $x$ of $f$ at which $df_x$ is not onto. A change of basis composes $f$ with an invertible linear map, so this set depends only on the smallest optimal test $\Pi_8$.
In the entry basis $f=(P,R)$, the relation \eqref{eq:square:relation} reads $s(f)=\rho_1\rho_2$.

These zeros with $df_x$ not onto are exactly the common zeros of all ten forms. Every quadratic form vanishing on this set lies in their span.

For the first claim, let $f(x)=0$ and expand \eqref{eq:square:relation} at $x+ty$. Since $f(x+ty)=t\,df_x(y)+t^2f(y)$, the coefficient of $t^2$ gives
\[
  s\bigl(df_x(y)\bigr)=\rho_1(x)\rho_2(y)+d\rho_{1,x}(y)\,d\rho_{2,x}(y)+\rho_1(y)\rho_2(x).
\]
If $\rho_1(x)=\rho_2(x)=0$, the right side is a product of two linear forms in $y$, of rank at most two. The form $s$ has rank eight, so the quadratic form $y\mapsto s(df_x(y))$ would have rank eight if $df_x$ were onto; hence $df_x$ is not onto. If $\rho_1(x)\ne0$, restrict $y$ to vary only the blocks $B$ and $D$. Then $\rho_1(y)=0$ and $d\rho_{1,x}(y)=0$, and the identity reads $s(df_x(y))=\rho_1(x)(\det y_B-\det y_D)$, a quadratic form of rank eight on this eight-dimensional space of $y$. So $df_x$ has rank eight there and is onto. Interchanging the odd and even positions treats $\rho_2(x)\ne0$.

For the second claim, the set contains every reference state with four qubit blocks, so by Theorem~\ref{thm:forms} a quadratic form vanishing on it lies in the span of the eleven quadratic forms. The ten vanish on the set by the first claim. The point $(I,0,I,0)$ lies in the set, since $P$, $R$, $\rho_1$ and $\rho_2$ vanish there, and $\rho_0$ takes the value $2$ there. Hence a combination of the eleven that vanishes on the set has no $\rho_0$ component. Projecting onto the representing vectors of the quadratic forms that vanish on these zeros therefore recovers $\Pi_{10}$ from $\Pi_8$.
 \subsection{Zeros obtained by rescaling special linear matrices}\label{app:A3:loops}

Theorem~\ref{thm:plane} describes the zero rays of the qutrit test as the complex Cayley plane, and
Proposition~\ref{prop:octonions} describes the zeros of the ten quadratic forms for four qubit blocks through the two quadratic forms $\nu(u)$, $\nu(v)$ and a
product. Both zero sets contain the reference states. In each the points with invertible blocks are open and dense.
They come from \emph{special linear tuples}, tuples of matrices in $\mathrm{SL}_d(\C)$ with ordered product $I$.
The three qutrit blocks take a common scale, the four qubit blocks independent scales for the odd and even positions.

\leannote{formal}{(a) \leandecl{Density.triangle_omega_eq_zero_iff}, \leandecl{Density.triangle_closed_of_common_det}. (b) \leandecl{SquareClosure.tenZero_iff_of_det_ne_zero}, \leandecl{SquareClosure.normalized_inLoop}.}
\begin{proposition}\label{prop:A3:invertible}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $X,Y,Z\in M_3(\C)$ be invertible. Then $\Omega(X,Y,Z)=0$ if and only if
\[
  XYZ=\delta I,\qquad \det X=\det Y=\det Z=\delta
\]
for some $\delta\neq0$. In that case $\delta^{-1/3}(X,Y,Z)$ is a special linear tuple, for any cube
root.
\item Let $A,B,C,D\in M_2(\C)$ be invertible. Then the ten forms $P=AB-\adj(CD)$, $R=BC-\adj(DA)$,
$\rho_1=\det A-\det C$ and $\rho_2=\det B-\det D$ vanish if and only if
\[
  ABCD=\alpha\beta I,\qquad \det A=\det C=\alpha,\qquad \det B=\det D=\beta
\]
for some $\alpha,\beta\neq0$. In that case $(\alpha^{-1/2}A,\beta^{-1/2}B,\alpha^{-1/2}C,\beta^{-1/2}D)$ is a special
linear tuple.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:return}, each product difference times the product of its second run is the full cyclic product minus a
determinant: $\Omega_0X=YZX-(\det X)I$, $\Omega_1Y=ZXY-(\det Y)I$ and $\Omega_2Z=XYZ-(\det Z)I$. If $\Omega=0$, the
three cyclic products are the scalars $\det X$, $\det Y$, $\det Z$. They are conjugate to each other, for instance
$YZX=X^{-1}(XYZ)X$, so the three scalars are equal to one $\delta$, nonzero since $X$ is invertible. Conversely,
if $XYZ=\delta I$, the conjugate products $YZX$ and $ZXY$ are $\delta I$ as well, and with the three determinants
equal to $\delta$ the right sides vanish; since the products of the second runs are invertible, $\Omega=0$. Multiplying each matrix by
$\delta^{-1/3}$ divides the determinants by $\delta$ and the product by $\delta$.

(b) In the same way $P\,CD=ABCD-\det(CD)I$ and $R\,DA=BCDA-\det(DA)I$. If the ten forms vanish, then
$\det A=\det C=\alpha$ and $\det B=\det D=\beta$, and $P=0$ gives $ABCD=\alpha\beta I$. Conversely these
equations give $P=0$, and $BCDA=A^{-1}(ABCD)A=\alpha\beta I=\det(DA)I$ gives $R=0$. The rescaling makes all
determinants one and the product $I$.
\end{proof}

A common scale for all four blocks would require
$\alpha=\beta$, which is the vanishing of the eleventh form $\rho_0=\det A+\det C-\det B-\det D$.

\leannote{route}{\leandecl{Density.triangle_zero_set_eq_closure}, \leandecl{SquareClosure.closure_rescaledLoopSet}. Explicit perturbations replace the dimension and irreducibility argument.}
\begin{proposition}\label{prop:A3:closure}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The zero set of $r$ in $H$ is the closure of the set of scalar multiples of special linear tuples
$(X,Y,(XY)^{-1})$ with $X,Y\in\mathrm{SL}_3(\C)$.
\item The common zero set of the ten forms in $M_2(\C)^4$ is the closure of the set of
$(sA,tB,sC,tD)$ with $s,t\in\C$, $A,B,C\in\mathrm{SL}_2(\C)$ and $D=(ABC)^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Theorem~\ref{thm:plane}(a) the zero set of $r$ is the affine cone over the complex Cayley plane, an
irreducible variety of dimension $17$, since the complex Cayley plane is a homogeneous space of the connected group
$E_6(\C)$~\cite[\S\S3.1 and 6.2]{LandsbergManivel2003}; see also Iliev and Manivel~\cite[\S2]{IlievManivel2005}. Its points with three invertible
blocks form a Zariski-open subset, nonempty because it contains $p$, hence dense in the Zariski and the Euclidean
topology. By Proposition~\ref{prop:A3:invertible}(a) these points are the nonzero multiples of special
linear tuples.

(b) In the octonion coordinates of Proposition~\ref{prop:octonions} the ten forms are $\nu(u)$, $\nu(v)$ and the
entries of $uv$. These are the classical equations of the pure spinors in exactly the form given by Chaput and
Maubon~\cite[Prop.~5.3]{ChaputMaubon2019}. Landsberg and Manivel~\cite[\S3.3]{LandsbergManivel2003} use $u\bar v$,
which amounts to replacing $v$ by its octonion conjugate, a unitary change of coordinates. Pure spinors are nonzero,
and a nonzero spinor is pure, of rank one in the terms of Chaput and Maubon, exactly when the ten forms vanish on
it; the pure spinors form one orbit of the connected complex algebraic group $\Spin(10,\C)\times\C^\times$~\cite[Prop.~5.4]{ChaputMaubon2019}. The common zero set of the ten forms is therefore the closure of this orbit, an
irreducible variety. It is the affine cone over the spinor variety, which has dimension $10$, so the cone has
dimension $11$. The argument of (a) with Proposition~\ref{prop:A3:invertible}(b) completes the proof.
\end{proof}

The dimensions agree with a direct count. For the triples two special linear matrices are free and the third is
determined, with one scale, $2\cdot8+1=17$. For the quadruples three matrices are free, with two scales, $3\cdot3+2=11$.
By Proposition~\ref{prop:A3:invertible} each invertible point arises from finitely many such choices, through the
choice of roots.

\subsection{The test determines its cubic}\label{app:A3:cubic}

\leannote{route}{\leandecl{Uniqueness.cubic_unique}. Comparison of coefficients replaces the secant argument.}
\begin{proposition}\label{prop:A3:cubic}
Let $K$ be a homogeneous cubic polynomial on $H$ each of whose first partial derivatives is a linear combination,
with constant coefficients, of the $27$ entries of $\Omega(x)$. Then $K=K(\unit)\,N$, where $\unit=(I,0,0)$.
\end{proposition}

\begin{proof}
The first derivatives of $K$ vanish at every vector of rank one, since $\Omega$ vanishes there
(Theorem~\ref{thm:plane}(a)), and by Euler's relation $K$ vanishes there too. Let $x,y$ have rank one. The binary
cubic $f(s,t)=K(sx+ty)$ then vanishes to second order at $(1,0)$ and at $(0,1)$, so its four coefficients vanish
and $K$ vanishes on $x+y$.

If $N(x)=0$, Yokota's diagonal normal form, Theorem~\ref{thm:diagonal}, writes $x=\zeta g\sum_s\lambda_sp_s$ with
$\lambda_0\lambda_1\lambda_2=0$, so $x$ is a sum of at most two vectors $\zeta g\lambda_sp_s$ of rank one, and
$K(x)=0$. Now take $x$ with $t\mapsto N(x+t\unit)$ having three distinct roots. This holds on a dense open set:
the discriminant is a polynomial in $x$, and it is nonzero at $x=\sum_s\lambda_sp_s$ with distinct $\lambda_s$,
where $N(x+t\unit)=\prod_s(\lambda_s+t)$ because $\unit=p_0+p_1+p_2$. The polynomial $K(x+t\unit)$ has degree at most three
and coefficient $K(\unit)$ at $t^3$, and it vanishes at the three roots, while $N(x+t\unit)$ has coefficient
$N(\unit)=1$ at $t^3$. The difference $K(x+t\unit)-K(\unit)N(x+t\unit)$ therefore has degree at most two and three
distinct roots, so it vanishes for all $t$; at $t=0$, $K(x)=K(\unit)N(x)$ on a dense set, hence everywhere.
\end{proof}

\begin{proof}[Second proof]
This proof uses only Proposition~\ref{prop:cubic}. Here $K$ and its coefficients are complex. By
\eqref{eq:triangle:dN} the derivative of $N$ in the $(a,b)$ entry of $X_j$ is $-(\Omega_j)_{ba}$, so the entries of
$\Omega$ span the same space as the first partial derivatives of $N$, and there is a complex linear map $L$ on $H$,
independent of $x$, with $dK_x(w)=dN_x(Lw)$ for all $x,w\in H$. Let $T$ and $T_K$ be the symmetric trilinear forms with
$T(x,x,x)=N(x)$ and $T_K(x,x,x)=K(x)$. Then $T(x,x,Lw)=T_K(x,x,w)$, and polarizing in $x$ shows that $T(u,v,Lw)$ is
symmetric in $u,v,w$. Write $L_{ki}$ for the block of $L$ from summand $i$ to summand $k$.

Take $u,w$ supported in summand $i$, $v$ in a summand $j\ne i$, and let $k$ be the third index. The determinants contribute
nothing to $T(u,v,Lw)$, and the mixed term involves only $L_{ki}w$, so the blocks $L_{ii}$ and $L_{ji}$ contribute
nothing. With $M=L_{ki}$, $T(u,v,Lw)$ equals $-\frac16\tr(uvM(w))$ or $-\frac16\tr(vuM(w))$, according to the cyclic
order of $(i,j,k)$. In the first case cyclicity writes the trace as $\tr(vM(w)u)$, and in the second $v$ is already first.
Exchanging $u$ and $w$ and using the nondegenerate trace pairing in $v$ gives $M(w)u=M(u)w$ or
$uM(w)=wM(u)$. At $u=I$, $M$ is left or right multiplication by $C=M(I)$, and then $C[w,u]=0$ or $[u,w]C=0$ for all
$u,w$. Since $[E_{aa},E_{ab}]=E_{ab}$ for $a\ne b$, $CE_{ab}=0$ kills column $a$ of $C$ (respectively $E_{ab}C=0$
kills row $b$), so $C=0$. The two choices of $j$ reach both $k\ne i$, so every off-diagonal block of $L$ vanishes.

Write $L_s=L_{ss}$. For $X,Y,Z$ supported in summands $0,1,2$, respectively, only the mixed term contributes, and symmetry gives
$\tr(L_0(X)YZ)=\tr(XL_1(Y)Z)=\tr(XYL_2(Z))$, hence $L_0(X)Y=XL_1(Y)$ and $L_1(Y)Z=YL_2(Z)$. Setting all but one
variable equal to $I$ gives $L_0(X)=XC$, $L_1(Y)=CY=YC$ and $L_2(Z)=CZ$, with $C=L_0(I)=L_1(I)=L_2(I)$. So $C$ is
central, $C=\lambda I$ and $L=\lambda\,\mathrm{id}$. Then $dK=\lambda\,dN$, so $K-\lambda N$ vanishes by Euler's
relation, and $\lambda=K(\unit)$ because $N(\unit)=1$.
\end{proof}

\subsection{The product from the projector}\label{app:A3:product}

Theorem~\ref{thm:maximum} obtains the multiplication table of the Albert algebra from detection probabilities. Given
the optimal test $\Pi_\Omega$, one formula gives the product.

\begin{remark}\label{rem:A3:product}
Let $a$ be a unit maximizer of $r$, $\unit_a=\sqrt3\,a$, $x\odot z=\frac12(x\otimes z+z\otimes x)$, and let
$\circ$ be the complex bilinear extension of the product of Theorem~\ref{thm:maximum}(c) to $H$. Then for all
$w,x,z\in H$
\[
  \inn{w}{x\circ z}=\inn{\unit_a\odot w}{(1-5\Pi_\Omega)(x\odot z)}.
\]
Both sides are conjugate linear in $w$ and symmetric bilinear in $x,z$. If $\mathcal U$ is a phase times a symmetry
in $E_6$ sending $e$ to $a$, then $\mathcal U\otimes\mathcal U$ commutes with $\Pi_\Omega$ on the symmetric square
(the paragraph before Corollary~\ref{cor:compression-everywhere}), and $\mathcal U$ takes the product at $e$ to the product at $a$
(Theorem~\ref{thm:maximum}(c)). So it suffices to take $a=e$, $z=x$ and $w,x\in J$, with the Jordan adjugate $x^\#$ and
the trace $\Tr$ pulled back to $J$ through $\Theta$.

\needspace{5\baselineskip}
By Proposition~\ref{prop:cubic} and
the orthogonality of the $27$ representing vectors, each of squared norm $5/2$ (Theorem~\ref{thm:power}),
$\inn{y\otimes y}{\Pi_\Omega(x\otimes x)}=\frac25\inn{\Omega(y)}{\Omega(x)}$. The Jordan adjugate differs from $\Omega$ by a
sign and a permutation of blocks, as stated after Theorem~\ref{thm:determinant}, so
$\inn{\Omega(y)}{\Omega(x)}=\inn{y^\#}{x^\#}$.
For $y=\unit+tw$ with real $t$, the linear term of $y^\#$ is $t\bigl((\Tr w)\unit-w\bigr)$, while that of $y\otimes y$ is $2t\,\unit\odot w$.
Comparing coefficients gives $5\inn{\unit\odot w}{\Pi_\Omega(x\odot x)}=(\Tr w)\Tr(x^\#)-\inn{w}{x^\#}$. The identity
term contributes $(\Tr x)\inn{w}{x}$. With $\Tr(x^\#)=\frac12\bigl((\Tr x)^2-\Tr(x^2)\bigr)$ and the Jordan adjugate identity
$x^\#=x^2-(\Tr x)x+\Tr(x^\#)\unit$ the difference is $\inn{w}{x^2}$.
\end{remark}
  \section{Formalization}\label{app:formalization}

The accompanying Lean development at commit \texttt{81731d98337f} proves the numbered statements of this paper in the
models described below, with Remarks~\ref{rem:converse} and~\ref{rem:curvature} proved in part. It uses Lean~4.36.0~\cite{deMouraUllrich2021} and Mathlib~\cite{Mathlib2020} at the tag \texttt{v4.36.0}, with all
dependencies fixed in \path{lake-manifest.json}, and \texttt{lake build} checks every proof. The separate file
\path{src/EntangledLoops/Challenge.lean} imports only Mathlib and states eighteen selected theorems for independent comparison. The file
\path{docs/PAPER-COVERAGE.tsv} lists the declarations for every numbered item by label, including the definitions,
the remarks and the observation of Appendix~\ref{sec:A2:least}.

\paragraph{Margin notes.} Each note names the principal declarations for the adjacent statement, with the prefix
\texttt{QuantumLoops} omitted. ``Formalized'' means that the Lean statement is the printed one, clause by clause.
``Details in Lean'' adds that the printed proof summarizes computations. ``Different route'' means that the formal
proof departs from the printed one at the step named, ``stronger'' that Lean proves more, as the note says, and ``in
part'' that the note names what is proved.

\paragraph{Models.} A $k$-copy test is an operator on $H^{\otimes k}$ between $0$ and the projector onto
$\operatorname{Sym}^kH$, which is a test in the sense of Definition~\ref{def:routes:test} extended by zero. For
three qutrit blocks Lean uses $q=-\Omega$, the ordered coefficients of the differential of $N$ in the trace pairing; the Jordan adjugate is
$(q_0,q_2,q_1)$. The complex Cayley plane is represented by the rays of the elements of rank one in $H$ with the
cubic $N$, the compact Cayley plane by the idempotents of trace one in the real Albert algebra, compact $E_6$ by the
unitaries of $H$ preserving $N$, and Cartan's isoparametric cubic by $\sqrt6$ times the trace of the Jordan cube. Theorems~\ref{thm:compression} and~\ref{thm:determinant} are proved for every admissible choice of $h$ and $\psi$, and the statements on rank one for one such choice.

\paragraph{Different routes.} Lean proves Yokota's diagonal normal form, quoted as Theorem~\ref{thm:diagonal}, by maximizing on an
orbit. It replaces Hurwitz's theorem in Theorem~\ref{thm:compression} by an explicit triality isometry, Bryant's
orbit representatives in Proposition~\ref{prop:square-reflection} by explicit unitaries, the Haar average in
Theorem~\ref{thm:forms} by showing that the variation of each block is additive and vanishes, and the irreducibility argument of
Proposition~\ref{prop:A3:closure} by explicit perturbations.

\paragraph{Not formalized.} The identifications of these models with the varieties and groups of the literature are
cited, and the reading of Remark~\ref{rem:curvature} as a sectional curvature and the comparisons with Bryant's quartic
and Cartan's coordinates are not formalized. The minimum of $\Rea\tr\Gamma$ after Proposition~\ref{prop:wilson}, the
antiunitary symmetries after Theorem~\ref{thm:symmetry} and the projector probability for the alternative orientation after
Proposition~\ref{note:tolerance} are derived here by hand.

\paragraph{Code from other developments.} The development builds on earlier AI-generated work of the author under
the Apache License~2.0: cartan-cubic-planes version~1.0.2, whose Lean sources are those of the registered version~1.0.0 (PALOMAR-2026-11-27-000073), and, through it,
albert-sequential-measurements version~2.0.0 (PALOMAR-2026-11-27-000005). Both PALOMAR numbers are entries of Palomar, a registry of Lean packages. It reproduces the octonion and
Hermitian-matrix definitions of the former and adapts its first Tits coordinates and its comparison of the two models
of the Albert algebra. Through these imports it compiles four modules of Tau Ceti by the Tau Ceti contributors
(finite indices, octonions, the Albert algebra and its determinant), under the Apache License~2.0. No other code is
copied.

\Needspace{9\baselineskip}

\Needspace{18\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{3}{24 December 2026} Figure~\ref{fig:loops} shows the frames on both loops. Theorem~\ref{thm:B} specifies the tangent chart.
Section~\ref{sec:intro:known} now cites McCrimmon's Theorem~6 for the first Tits construction and corrects the classification reference to Jordan, von Neumann and Wigner, \S22.
Lemma~\ref{lem:tests}(a) credits Lovitz and Lowe for the complementary acceptance test and Wu and coauthors for the three-qubit detection projector. The discussion of~\eqref{eq:triangle:graph} credits Roos for the chart and tangent quartic.

\PFversion{2}{18 December 2026} Added a second proof of Proposition~\ref{prop:A3:cubic}
and definitions at the start of Section~\ref{sec:routes}. The introduction and
Section~\ref{sec:triangle} give the qutrit test in the notation of Baez and Pumpl\"un,
whose Proposition~12 is cited for the group action. Revised the abstract, terminology
and references. The original statements and proofs are mathematically unchanged.

\PFversion{1}{17 December 2026} First public version.
\par\endgroup
\end{document}